\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype}
\usepackage[authoryear,round]{natbib}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=3pt}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/homotopy-and-categories-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\Vect}{\operatorname{Vect}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\LL}{\mathbb L}
\newcommand{\N}{\mathcal N}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\one}{\mathbf 1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Grothendieck's linearization conjecture\\for weak test categories\thanks{AI-produced. The results were found,
proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro mode) and by Claude Opus~5.5 (Anthropic) at effort max, which also
checked them before posting; see the section `Method and records' for who proved, wrote and checked what. No human has checked this text.
To the extent that any rights exist in it, they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every weak test category $A$ and every commutative ring $k$, derived
colimit identifies presheaves of $k$-modules on $A$, localized at homology
isomorphisms, with the connective derived $\infty$-category of $k$.
This proves Grothendieck's linearization conjecture for test categories
and, as he suggested, weak test categories; Hubert established it for
$k=\mathbf Z$ under a strong Whitehead condition. For an abelian
category with scalar adjoints, enough projectives and an acyclic interval,
normalized on every scalar module, the comparison is an equivalence when
countable coproducts are exact, the interval is multiplicative, the
category is locally presentable, or certain colimits of chains of acyclic
cones are acyclic. Normalization on the tensor unit alone, as in
Grothendieck's list of hypotheses, is insufficient: there is a symmetric
monoidal counterexample over every field.
The mathematics and text were AI-produced and checked by GPT-6 Astra
(OpenAI), ChatGPT Pro mode, on 18, 21 and 27 November and 1 December 2026,
and Claude Opus~5.5 (Anthropic), effort max, on 1 and 5 December 2026;
Claude Fable~5.2 (Anthropic), effort max, rewrote the abstract, the opening
and the closing remarks on 5 December 2026;
no human has checked them.
\end{abstract}
\tableofcontents

\section{The question and the results}

Let $A$ be a small category and $k$ a commutative ring. The homology of
$A$ with coefficients in a presheaf $X$ of $k$-modules is
$\LL\operatorname{colim}_{A^{\mathrm{op}}}X$, and a map of presheaves is a
homology isomorphism if it induces an isomorphism on it. In chapter VII
of \emph{Pursuing Stacks}, \emph{Linearization of homotopy types},
Grothendieck conjectures that for a test category $A$ the presheaves of
$k$-modules on $A$, localized at the homology isomorphisms, form the
connective derived category $D_{\ge0}(k)$, and he suggests that weak test
categories may suffice \citep{Grothendieck}. Hubert proved this for
$k=\mathbf Z$ and the test categories satisfying a strong Whitehead
condition \citep[Theorem 5.14, pp.~19--20]{Hubert}. Leaves appended to
the same chapter put the question axiomatically: for an abelian category
with scalar adjoints to and from $k$-modules and an interval that makes each
object acyclic, is the localization at the maps inverted by the derived
scalar functor equivalent to $D_{\ge0}(k)$? These pages are scans
45--49, numbered 44--48 on the manuscript, of Montpellier cote 134-8;
the archive catalogue places this cote with chapter VII. The appended
handwritten leaves are undated; the chapter date does not date each
addition.

The main results are the following. Theorem~\ref{thm-lin-test} proves the
conjecture for every weak test category and every commutative ring, as an
equivalence of $\infty$-categories, and more generally under each of three
conditions on a small category with the $k$-homology of a point.
Corollary~\ref{cor-lin-groups} gives the same for modules over a class of
acyclic groups, and Corollary~\ref{cor-lin-raw-test} shows that on the
categories of Theorem~\ref{thm-lin-test} every projective integrator has
an ordinary right adjoint whose counit is a quasi-isomorphism. In the
axiomatic setting, with normalization on every scalar module,
Theorem~\ref{thm-lin-positive} proves the equivalence when countable
coproducts are exact, or when every object embeds in a class of acyclic
objects closed under countable products, as it does when the interval is
multiplicative. Theorem~\ref{thm-lin-chains} and
Corollary~\ref{cor-lin-chains} prove it, without a tensor product, under a
condition on colimits of chains of acyclic cones, which holds in every
locally presentable category. Theorem~\ref{thm-lin-counterexample} shows
that the list of hypotheses on scan 48, which normalizes on the unit
alone, does not suffice: over every field there is a symmetric monoidal
counterexample. With no condition on infinite sums or products,
Theorem~\ref{thm-lin-bounded-all-rings} and
Corollary~\ref{cor-lin-finite-projective-sources} give full faithfulness
on bounded targets and on sources with a bounded projective scalar image,
and the equivalence is equivalent to fullness.

This section states every result with its hypotheses. For a reader short
of time, the proofs are in the following places.
Theorems~\ref{thm-lin-positive} and~\ref{thm-lin-test} and
Corollaries~\ref{cor-lin-literal} and~\ref{cor-lin-groups} are proved in
Section~\ref{sec-lin-positive} (from page~\pageref{sec-lin-positive}), the
statements on $\infty$-categories in Section~\ref{sec-lin-coherent}
(page~\pageref{sec-lin-coherent}), and Theorem~\ref{thm-lin-chains} with
Corollary~\ref{cor-lin-chains} in Section~\ref{sec-lin-chains}
(page~\pageref{sec-lin-chains}). Corollary~\ref{cor-lin-raw-test} is proved
in Sections~\ref{sec-lin-raw} and~\ref{sec-lin-raw-ranges}
(from page~\pageref{sec-lin-raw}), and the counterexample in
Sections~\ref{sec-lin-two-component} to~\ref{sec-lin-counterexample}
(from page~\pageref{sec-lin-two-component}). The results that need no
infinite hypothesis are in Sections~\ref{sec-lin-finite}
and~\ref{sec-lin-infinite} (from page~\pageref{sec-lin-finite}).

Let $k$ be a commutative ring. The setting consists of a complete and
cocomplete $k$-linear abelian category $\M$ with enough projectives,
an exact scalar functor
\[
 \kappa:\operatorname{Mod}(k)\longrightarrow\M,
 \qquad \varphi\dashv\kappa\dashv\psi,
\]
where both adjunctions are $k$-linear, and a symmetric, associative,
unital, $k$-bilinear tensor product.
Scalar compatibility means that $\kappa$ is strong monoidal: the
coherent structural maps
\[
 \kappa V\otimes\kappa W\simeq\kappa(V\otimes_k W),
 \qquad \kappa k\simeq\one,
\]
are isomorphisms. This condition concerns tensor products of scalar
objects. We do not assume that $\kappa(V)\otimes X$ is the scalar
copower $V\odot X$ for an arbitrary object $X$, and we assume no
exactness of the tensor product. The functor $\kappa$ is the scalar
copower functor $V\mapsto V\odot\one$ of the unit: both are left
adjoint to $\psi=\Hom_\M(\one,-)$.
Scan 47 displays the scalar asphericity condition
\begin{equation}\label{eq-lin-scalar-normalization}
 \LL\varphi(\kappa V)\longrightarrow V[0]
 \quad\text{is an isomorphism for every $k$-module $V$.}
\end{equation}
The list of hypotheses (a)--(d) on scan 48 records under (c) only the
canonical counit on the unit,
\begin{equation}\label{eq-lin-unit-normalization}
 \LL\varphi(\kappa k)\longrightarrow k[0]
 \quad\text{is an isomorphism.}
\end{equation}
Hypothesis (d), the interval condition, asks for a monomorphism
$\alpha:\one\to J$, the interval, such that, for every $X\in\M$, the map
\begin{equation}\label{eq-lin-interval}
 X\simeq\one\otimes X\xrightarrow{\alpha\otimes1}J\otimes X
 \quad\text{is monic},\qquad
 \LL\varphi(J\otimes X)=0.
\end{equation}
Here $\LL\varphi(X)$ means $\LL\varphi(X[0])$, computed by a
projective resolution of the object $X$; we also write $F(X)$ for
this derived scalar object, and we call $X$ \emph{acyclic} when
$F(X)=0$. Homological grading is used:
the differential lowers degree. The category $D_{\ge0}(k)$ consists
of complexes with homology in nonnegative degrees, with
quasi-isomorphisms inverted. Write
\[
 W=\{f\in\operatorname{Mor}(\M):\LL\varphi(f)
                  \text{ is an isomorphism}\}.
\]
Put $\mathcal C=\M[W^{-1}]$.
Grothendieck explicitly marks as a question the assertion
(scan 49) that, under (a)--(d),
\begin{equation}\label{eq-lin-question}
 \M[W^{-1}]\longrightarrow D_{\ge0}(k)
 \quad\text{is an equivalence.}
\end{equation}
Localizations without an $\infty$ subscript are ordinary categorical
localizations. We specify the full $\infty$-categorical comparison
separately. One may fix a larger universe for these constructions. When we speak of
\emph{the scalar and interval hypotheses} we mean everything above
except the two normalizations, which are always named.

\begin{remark}\label{rem-lin-suspension-hypothesis}
Universal monicity of $X\to J\otimes X$ defines the suspension as
$\operatorname{coker}(X\to J\otimes X)$. Identifying this with
$(\operatorname{coker}\alpha)\otimes X$ additionally requires right
exactness of tensoring. We make that additional assumption only where
the quotient tensor is used, in Theorem~\ref{thm-lin-essential-surjectivity}
and in the last assertion of Corollary~\ref{cor-lin-chains}.
Thus the interval hypothesis alone is not being strengthened to a
tensor-exactness hypothesis.
\end{remark}

\subsection*{Test categories}

Let $A$ be a small category. The homology of $A$ with coefficients in a
presheaf $X$ of $k$-modules on $A$ is
$\LL\operatorname{colim}_{A^{\mathrm{op}}}X\in D_{\ge0}(k)$; a map of
presheaves is a homology isomorphism if it induces an isomorphism in
homology. Grothendieck defines this localization in cote 134-8,
scans 005--006 (site pages 4--5, typescript pp.~558--559), equations
(3), (6)--(8), and conjectures the equivalence for test categories,
explicitly suggesting that weak test categories may suffice.
He treats equality with underlying-set weak equivalences as a separate
question, and retains the homology localization when these classes
differ \citep[typescript p.~559, equations (8)--(10)]{Grothendieck}.
\citet[\S1.6]{HubertThesis} recalls Grothendieck's conjecture
that the localization at the homology isomorphisms is $D_{\ge0}(\mathbf Z)$
whenever the presheaves of sets on $A$ model homotopy types, and calls a category
for which it is so \emph{homologically pseudo-test}
\citep[Definition 2.13]{Hubert}.

Let $A/a$ be the category of objects over $a$. A presheaf of sets $Y$ on
$A$ has a category of elements $A/Y$, and the functor $Y\mapsto A/Y$ to
small categories has the right adjoint
\[
 i_A^*(C)=\bigl(b\mapsto\Hom_{\mathsf{Cat}}(A/b,C)\bigr).
\]
Write $W_\infty$ for functors inducing weak homotopy equivalences of
nerves, and $W_A$ for presheaf maps whose category-of-elements maps
belong to $W_\infty$.
\begin{definition}\label{def-lin-weak-test}
A small category $A$ is a \emph{weak test category} when $i_A^*$ sends
$W_\infty$ into $W_A$, every unit $Y\to i_A^*(A/Y)$ belongs to $W_A$,
and every counit $A/i_A^*(C)\to C$ belongs to $W_\infty$.
This is the convention of \citet[1.9]{Hubert}. Every test category is
a weak test category.
\end{definition}

An object $a$ of $A$ also denotes the representable presheaf
$A(-,a)$ when it occurs as an argument of a presheaf construction.

\begin{theorem}\label{thm-lin-test}
Let $k$ be a commutative ring and $A$ a small category whose nerve has
the $k$-homology of a point. Suppose that one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item for every object $a$ of $A$ the nerve of the category of elements of
$i_A^*(D_a)$ has the $k$-homology of a point, where $D_a$ is $A/a$ with a
new initial object;
\item there are a presheaf of sets $I$ on $A$ and two sections $e_0,e_1$ of
$I$ with $e_0(a)\ne e_1(a)$ for every object $a$, such that for every
object $a$ the nerve of the category of elements of $I\times a$ has the
$k$-homology of a point;
\item for every family $(V_a)$ of $k$-modules, indexed by the objects of
$A$, the presheaf whose value at $b$ is
$\prod_a\operatorname{Map}(A(a,b),V_a)$ has zero homology.
\end{enumerate}
Then
\[
 X\longmapsto\LL\operatorname{colim}_{A^{\mathrm{op}}}X,\qquad
 \operatorname{Fun}(A^{\mathrm{op}},\operatorname{Mod}k)
   [\{\text{homology isomorphisms}\}^{-1}]\longrightarrow D_{\ge0}(k),
\]
is an equivalence, and the same comparison is an equivalence of
$\infty$-categories. In particular this holds for every weak test category
$A$ and every $k$: every weak test category is homologically pseudo-test.
\end{theorem}

Over a field the presheaves in (c) are, up to direct summands, the
injective presheaves.

Hubert's theorem \citep[Theorem 5.14, pp.~19--20]{Hubert} is the case, for
$k=\mathbf Z$, of the test categories satisfying the strong Whitehead
condition, in which homology isomorphisms are the maps which are weak
equivalences of the underlying presheaves of sets; there he also has a
model structure. He proves it for further categories, among them the category of
injections between the finite ordinals, a weak test category which is
not a test category, and the category of cubes without connections
\citep[Example 2.16]{Hubert}, \citep[introduction]{HubertThesis}.
His thesis also gives a test category which is homologically test but
does not satisfy the Whitehead equality
\citep[Remark 4.4.10, p.~147]{HubertThesis}.
Examples of test
categories are listed in \citet[1.1.30]{HubertThesis}; by \citet[Examples 1.5.9(d), pp.~48--49]{Maltsiniotis}, every small
full subcategory of $\mathsf{Cat}$ which is closed under finite products, does not contain
the empty category, and contains a category with at least two objects, is one.

\subsection*{A specified inverse}

The same hypotheses settle the inverse functor proposed by
Grothendieck: a chosen projective integrator works without replacing
its ordinary right adjoint by a derived construction.

\begin{corollary}[Integrators on weak test categories]
\label{cor-lin-raw-test}
Let $k$ and $A$ satisfy any of the three alternatives of
Theorem~\ref{thm-lin-test}. Regard its scalar colimit functor as
$D\otimes_{k[A]}-$, where $D$ is the constant left $k[A]$-module $k$.
For every projective resolution $B_\bullet\to D$ in left
$k[A]$-modules, put
\[
 (G_B C)(a)=\Hom_{\Ch_{\ge0}(k)}(B_\bullet(a),C).
\]
The ordinary
adjunction
\[
 B_\bullet\otimes_{k[A]}-\ :\
 \operatorname{Fun}(A^{\mathrm{op}},\operatorname{Mod}k)
 \ \rightleftarrows\ \Ch_{\ge0}(k):G_B
\]
has quasi-isomorphic counit on every target, and induces inverse
equivalences after localization at homology isomorphisms.
In particular this holds over every commutative ring for every weak
test category, and for the group categories of
Corollary~\ref{cor-lin-groups}.
\end{corollary}

The ordinary counit is a stronger assertion than the existence of
some inverse to the localization comparison. Theorem~\ref{thm-lin-raw-criterion}
reduces it to acyclicity on the images of projective disk complexes.
We prove it in several further ranges: finite pure-injective
coresolution bounds, finite projective scalar morphism modules,
and finite components of an auxiliary realization.
Corollary~\ref{cor-lin-raw-ordinary-presheaves} applies to any ordinary
presheaf category over any ring that has unit normalization and a full
pointwise acyclic interval. Its proof descends the scalar data along
a pure extension from a countable subring and uses the countable
case of the Gruson--Jensen theorem
\citep[Corollary~7.44 and Theorem~7.47]{JensenLenzing}.

\subsection*{The positive theorem}

\begin{definition}\label{def-lin-contractible}
An object $A\in\M$ is \emph{contractible} if the monomorphism
$\alpha\otimes1_A:A\to J\otimes A$ splits.
\end{definition}

A contractible object is acyclic, being a direct summand of
$J\otimes A$.

\begin{theorem}\label{thm-lin-positive}
Let $k$ be any commutative ring, and assume the scalar and interval
hypotheses and \eqref{eq-lin-scalar-normalization}. Suppose that one of the
following holds:
\begin{enumerate}[label=(\roman*)]
\item countable coproducts in $\M$ are exact;
\item there is a class $\mathcal K$ of acyclic objects of $\M$, containing
zero and closed under countable products, such that every object of $\M$
embeds in an object of $\mathcal K$.
\end{enumerate}
Then $F:\mathcal C\to D_{\ge0}(k)$ is an equivalence. Under (i),
it also induces an equivalence of $\infty$-categories.
Condition (ii) holds in each of the following cases:
\begin{enumerate}[label=(\alph*)]
\item the monomorphism $\alpha\otimes1_J:J\to J\otimes J$ splits, that
is, there is a map $\mu:J\otimes J\to J$ with
$\mu(\alpha\otimes1_J)=1_J$;
\item $\M$ has enough injectives;
\item every countable product of acyclic objects is acyclic.
\end{enumerate}
\end{theorem}

In (a) no hypothesis on infinite sums, on exactness of the tensor
product or on the ring $k$ is made. In (b) coproducts in $\M$ are exact, by the dual of the
remark that enough projectives make products exact, so (i) holds as well. An interval of scan 45,
$e_0,e_1:\one\rightrightarrows J_0$ with $p:J_0\to\one$ and
$pe_0=pe_1=1$, gives $J=\ker p$ and $\alpha=e_1-e_0$; if it has a
multiplication $m:J_0\otimes J_0\to J_0$ with $m(e_1\otimes x)=x$ and
$m(e_0\otimes x)=e_0p(x)$, as for the intervals of simplicial sets and
of test categories with a multiplicative interval, then
$\mu=(1-e_0p)m|_{J\otimes J}$ satisfies $\mu(\alpha\otimes1_J)=1_J$.

\begin{corollary}\label{cor-lin-literal}
Assume the scalar and interval hypotheses, \eqref{eq-lin-unit-normalization},
and that all small coproducts in $\M$ are exact. Then
\eqref{eq-lin-scalar-normalization} holds and \eqref{eq-lin-question} is an
equivalence. In particular, the statement of scan 49 holds whenever $\M$
is a Grothendieck category, as in the corollary on the same page, where $\M$
is the category of $k$-linear presheaves on a small $k$-linear category.
\end{corollary}

\subsection*{Higher homotopies}

The comparison can retain the mapping spaces as well as their sets
of components. The following theorem needs no tensor product and
no functorial choice of acyclic embeddings.

\begin{theorem}\label{thm-lin-coherent}
Let $k$ be a commutative ring, let $\M$ be a $k$-linear abelian
category with enough projectives and countable coproducts, and let
$\varphi:\M\rightleftarrows\operatorname{Mod}(k):\kappa$
be an additive adjunction with $\kappa$ exact. Put
$F(X)=\LL\varphi(X[0])$ and let $W$ be the arrows inverted by $F$.
Assume that every $X\in\M$ has a monomorphism to an object $A_X$
with $F(A_X)=0$, that $F$ preserves countable coproducts, and that
$F(\kappa Q)\to Q[0]$ is an equivalence for every free $k$-module
$Q$. Then $F$ induces an equivalence of $\infty$-categories
\[
 N(\M)[W^{-1}]_\infty\xrightarrow{\ \simeq\ }
       \mathcal D_{\ge0}(k).
\]
Here the right-hand side is the connective derived
$\infty$-category, and the left-hand side is the localization
of the nerve with its full mapping spaces.
\end{theorem}

Under the scalar and interval hypotheses, exact countable
coproducts and all-scalar normalization satisfy these assumptions.
Exact small coproducts and unit normalization also suffice
(Corollary~\ref{cor-lin-coherent-ab4}). Thus the presheaf and group
conclusions include all higher homotopies. The proof in
Section~\ref{sec-lin-coherent} uses the universal property of
connective derived categories from
\citet[Theorem~1.3.3.8]{LurieHA}, together with localization of
categories of cofibrant objects
\citep[Theorem~2.6]{RamziSosniloWinges}.

\subsection*{Chains of acyclic cones}

The conditions on infinite sums and products in
Theorem~\ref{thm-lin-positive} can be replaced by a condition on
colimits of chains, and the tensor product is then not needed. A
\emph{cone functor} on $\M$ is a functor $I:\M\to\M$ with $I(0)=0$ and
a natural monomorphism $\iota_X:X\to IX$; the interval gives the cone
functor $J\otimes-$, with $\iota=\alpha\otimes1$. For a limit ordinal
$\lambda$, a \emph{chain of length $\lambda$} is a functor
$X:\lambda\to\M$.

\begin{theorem}\label{thm-lin-chains}
Let $k$ be a commutative ring, let $\M$ be an abelian category with
enough projectives, and let
$\varphi:\M\rightleftarrows\operatorname{Mod}(k):\kappa$ be an
adjunction with $\kappa$ exact which satisfies
\eqref{eq-lin-scalar-normalization}. Let $I$ be a cone functor on $\M$.
Suppose that there is a limit ordinal $\lambda$ such that $\M$ has
colimits of chains of every limit length $\beta\le\lambda$ and
$\operatorname{colim}_{\beta<\lambda}IX_\beta$ is acyclic for every
chain $X$ of length $\lambda$. Then $F:\mathcal C\to D_{\ge0}(k)$ is an
equivalence, and it induces an equivalence of $\infty$-categories
$N(\M)[W^{-1}]_\infty\simeq\mathcal D_{\ge0}(k)$.
\end{theorem}

For constant chains the hypothesis says that every cone $IX$ is
acyclic.

\begin{corollary}\label{cor-lin-chains}
Let $\M$ and $\varphi\dashv\kappa$ be as in
Theorem~\ref{thm-lin-chains}, let $\M$ be cocomplete, and let $I$ be a
cone functor whose values are acyclic. The conclusion of
Theorem~\ref{thm-lin-chains} holds in each of the following cases:
\begin{enumerate}[label=(\roman*)]
\item $I$ commutes with colimits of chains of some limit length;
\item $\M$ is locally presentable.
\end{enumerate}
Under the scalar and interval hypotheses and
\eqref{eq-lin-scalar-normalization}, case (i) holds for $I=J\otimes-$
when $J\otimes-$ commutes with colimits of sequences, in particular
when the tensor product is right exact and $Q\otimes-$ preserves
countable coproducts, where $Q=\coker\alpha$.
\end{corollary}

The last case contains the additional tensor hypotheses of
Theorem~\ref{thm-lin-essential-surjectivity} below, under which that
theorem gives essential surjectivity over a field. It also applies to
the category of Theorem~\ref{thm-lin-main}. Exactness of colimits of
sequences, a third condition of the same kind, makes countable
coproducts exact, so that it is already covered by
Theorem~\ref{thm-lin-positive}(i). The proofs are in
Section~\ref{sec-lin-chains}.

\subsection*{The literal statement}

\begin{theorem}\label{thm-lin-counterexample}
For every field $k$ there is a complete and cocomplete $k$-linear
abelian category $\M$ with exact products and enough projectives,
adjunctions $\varphi\dashv\kappa\dashv\psi$ with $\kappa$ exact, fully
faithful and strong monoidal, a symmetric monoidal $k$-bilinear product which
preserves all colimits in each variable, and a monomorphism
$\alpha:\one\to J$ satisfying \eqref{eq-lin-interval}, such that
\eqref{eq-lin-unit-normalization} holds and the functor
\eqref{eq-lin-question} is not full. Precisely, for $V$ an
infinite-dimensional vector space there is an object $X$ with
$F(X)\simeq k[3]$ and
\[
 \Hom_{\mathcal C}(X,\kappa V)=0,\qquad
 \Hom_{D(k)}(FX,F(\kappa V))=V^{**}/V\ne0.
\]
\end{theorem}

Thus hypotheses (a)--(d) of scan 48 do not imply \eqref{eq-lin-question}.
The failure is the normalization: if \eqref{eq-lin-question} is an
equivalence, then \eqref{eq-lin-scalar-normalization} holds
(Remark~\ref{rem-lin-necessary}).

\subsection*{Groups}

\begin{corollary}\label{cor-lin-groups}
Let $k$ be a commutative ring and $G$ a group with $H_n(G;k)=0$ for
$n>0$. Suppose that for every finitely generated subgroup $K$ of $G$
there is an element $t$ of $G$ which commutes with the elements of $K$
and satisfies $t^m\notin K$ for all $m\ne0$. On right $k[G]$-modules,
derived coinvariants induce an equivalence
\[
 X\longmapsto X\otimes^{\LL}_{k[G]}k,\qquad
 (\operatorname{Mod}\! -\! k[G])
   [\{\text{homology isomorphisms}\}^{-1}]\longrightarrow D_{\ge0}(k),
\]
where homology is group homology with the indicated coefficients.
The comparison is also an equivalence of $\infty$-categories.
\end{corollary}

In particular every connective complex of $k$-modules is isomorphic, in
$D(k)$, to the derived coinvariants of a $k[G]$-module. The hypotheses are satisfied, for every $k$, by the
group of homeomorphisms of $\mathbb R^d$ with compact support, $d\ge1$,
whose acyclicity is Mather's theorem
\citep[Theorem 1.5 and Remark 1.9(i), pp.~84--86]{SankaranVaradarajan}
\citep[Theorem 3.4 and Example 3.12(1), pp.~209--212]{FournierFacioLohMoraschini}:
the elements of $K$ have their supports in one
compact set, and $t$ can be any element of infinite order whose support is
disjoint from it. They are satisfied by the restricted direct product (the direct product with finite support) of countably many copies of
an acyclic group which has an element of infinite order. When a group $G$ is considered
as a category with one object, the category of elements of a presheaf of
sets is a groupoid, so that presheaves of sets on $G$ only model disjoint unions of
Eilenberg--MacLane spaces of degree one. The category of reflexive globes is another category for which the statement on
abelian presheaves holds and the one on presheaves of sets does not
\citep[1.6.4]{HubertThesis}.

\subsection*{The general comparison range}

The next two results isolate the part of the linearization question
that follows from the stated axioms without any condition on infinite
sums or products. They apply over an arbitrary commutative coefficient
ring.

\begin{theorem}\label{thm-lin-bounded-all-rings}
Let $k$ be any commutative ring, and assume the scalar and interval
hypotheses, including \eqref{eq-lin-scalar-normalization}. If $Y\in\M$ has
$H_n(FY)=0$ for all sufficiently large $n$, then for every $X\in\M$
the canonical comparison
\[
 \Hom_{\mathcal C}(X,Y)\longrightarrow\Hom_{D(k)}(FX,FY)
\]
is bijective. The full subcategory of $\mathcal C$ on objects with
bounded scalar homology is equivalent to $D^b(k)_{\ge0}$.
No hypothesis on infinite sums, tensor exactness, or the homological
dimension of $k$ is required.
\end{theorem}

The source comparison has a different hypothesis: a bounded projective
representative for the scalar image, rather than bounded homology alone.

\begin{corollary}\label{cor-lin-finite-projective-sources}
Under the hypotheses of Theorem~\ref{thm-lin-bounded-all-rings}, suppose
$FX$ is isomorphic in $D(k)$ to a bounded complex of projective
$k$-modules; no finite-generation assumption is made. Then for every
$Y\in\mathcal C$ the comparison
\[
 \Hom_{\mathcal C}(X,Y)\longrightarrow\Hom_{D(k)}(FX,FY)
\]
is bijective. A sufficient condition is that $FX$ have bounded homology
and every nonzero $H_n(FX)$ have finite projective dimension.
In particular, over a commutative ring of finite global dimension,
a possible failure of fullness requires both scalar images to have
unbounded homology.
\end{corollary}

\subsection*{Fullness}

Under the same hypotheses, including \eqref{eq-lin-scalar-normalization}, we
prove
\[
 F:\mathcal C\longrightarrow D_{\ge0}(k)
 \quad\text{is an equivalence if and only if it is full}.
\]
Propositions~\ref{prop-lin-fullness-faithfulness} and
\ref{prop-lin-fullness-general} prove that fullness implies faithfulness
and essential surjectivity over every commutative ring.
Fullness means that every derived scalar morphism between images of
native objects is represented by a finite zigzag in $\M$, whose
backward arrows belong to $W$. Propositions~\ref{prop-lin-intrinsic-coproducts} and
\ref{prop-lin-intrinsic-products} give equivalent existence questions:
$\mathcal C$ admits countable coproducts if and only if it admits
countable products, and either condition is equivalent to the desired
equivalence. Every product or coproduct that exists in $\mathcal C$
is automatically preserved by $F$.

\subsection*{An elementary field case and an additional tensor hypothesis}

The following field assertion is a special case of
Theorem~\ref{thm-lin-bounded-all-rings}. Its elementary proof uses
scalar extension classes and finite sums, without the finite
triangulated stabilization used for arbitrary rings.

\begin{theorem}\label{thm-lin-bounded-targets}
Let $k$ be a field and assume the scalar and interval hypotheses
above, including \eqref{eq-lin-scalar-normalization}. If $Y\in\M$
has $L_n\varphi(Y)=0$ for all sufficiently large $n$, then for every
$X\in\M$ the comparison
\[
 \Hom_{\M[W^{-1}]}(X,Y)
 \longrightarrow
 \Hom_{D_{\ge0}(k)}(\LL\varphi X,\LL\varphi Y)
\]
is a bijection. Consequently the full subcategory of $\M[W^{-1}]$
on the objects with bounded scalar homology is equivalent to
$D^b(k)_{\ge0}$.
\end{theorem}

Additional tensor hypotheses give a separate realization theorem in
the unbounded range.

\begin{theorem}\label{thm-lin-essential-surjectivity}
Let $k$ be a field and let $\M,\varphi,\kappa,\otimes,\alpha:
\one\to J$ satisfy the scalar and interval hypotheses above, including
\eqref{eq-lin-scalar-normalization}. Assume additionally that the tensor
is right exact in each variable and that $Q\otimes-$ preserves
countable coproducts, where $Q=\coker\alpha$. Then every object of
$D_{\ge0}(k)$ is isomorphic to $\LL\varphi(X)$ for some $X\in\M$.
More explicitly, for any sequence of vector spaces $(V_n)_{n\ge0}$,
\[
 \LL\varphi\!\left(\bigoplus_{n\ge0}
        Q^{\otimes n}\otimes\kappa V_n\right)
       \simeq\bigoplus_{n\ge0}V_n[n].
\]
Here $Q^{\otimes0}=\one$ and $[n]$ shifts homology up by $n$.
\end{theorem}

Corollary~\ref{cor-lin-hereditary} extends this realization theorem to
commutative hereditary rings, including $\mathbf Z$, with the same
additional tensor hypotheses. Under these hypotheses
Corollary~\ref{cor-lin-chains} gives the full equivalence over every
commutative ring; the two results add an explicit realization.

\subsection*{Native infinite operations}

The following example satisfies the hypotheses, with the stronger
normalization, and Theorem~\ref{thm-lin-positive} applies to it by case (a),
as does Corollary~\ref{cor-lin-chains}.
Its derived scalar functor fails to preserve countable native sums
and products. So condition (i) of Theorem~\ref{thm-lin-positive} is not
necessary, and acyclic objects need not be closed under products even
when a class $\mathcal K$ as in (ii) exists.

\begin{theorem}\label{thm-lin-main}
For every field $k$ there is a complete and cocomplete $k$-linear
abelian symmetric monoidal category $\M$ with enough projectives,
and adjunctions $\varphi\dashv\kappa\dashv\psi$ with exact
$\kappa$, satisfying \eqref{eq-lin-scalar-normalization} and
\eqref{eq-lin-interval}, with the
following properties.
\begin{enumerate}[label=(\roman*)]
\item The tensor product preserves all colimits in each variable.
Both $J\otimes-$ and $(J/\one)\otimes-$ are exact.
\item For a countable family $(X_s)$, the canonical comparison
\[
 \bigoplus_s L_2\varphi(X_s)
       \longrightarrow L_2\varphi\!\left(\bigoplus_sX_s\right)
\]
is $0\to E(k^{(\mathbb N)})$, where
$E(V)=V^{**}/\operatorname{ev}_V(V)$, and its target is nonzero.
\item The class $W$ is not closed under countable coproducts.
\item The functor in \eqref{eq-lin-question} is an equivalence.
\end{enumerate}
\end{theorem}

Proposition~\ref{prop-lin-products} proves the corresponding product
failure, even for a family of acyclic projective objects.
The two-component category underlying the construction also explains
why normalization on the scalar unit cannot be silently strengthened
to normalization on every scalar module.

\begin{theorem}\label{thm-lin-double-dual}
Let $k$ be a field and $E(V)=V^{**}/V$. Define $\N$ to have objects
\[
 (X_0,X_1,b:X_0\to X_1,a:E(X_1)\to X_0),
 \qquad ba=0,\quad aE(b)=0,
\]
and the structure-preserving pairs of linear maps as morphisms.
Then $\N$ is complete and cocomplete abelian with enough
projectives. Its exact fully faithful scalar functor
$\kappa_{\N}V=(V,0,0,0)$ has adjoints
\[
 \varphi_{\N}X=\coker a,
 \qquad \psi_{\N}X=\ker b.
\]
For every vector space $V$ and $r\ge0$,
\begin{equation}\label{eq-lin-scalar-homology}
 L_{2r}\varphi_{\N}(\kappa_{\N}V)=E^r(V),
 \qquad L_{2r+1}\varphi_{\N}(\kappa_{\N}V)=0.
\end{equation}
The counit is an isomorphism for $V=k$ and fails for
$V=k^{(\mathbb N)}$. Countable coproducts in $\N$ are not exact.
\end{theorem}

\subsection*{Relation to earlier work}

\citet[Theorem 5.14, pp.~19--20]{Hubert} proves a
homotopical Dold--Kan equivalence for abelian presheaves on a test
category satisfying the strong Whitehead condition, with a model
structure whose weak equivalences are those of the underlying
set-valued presheaves. Theorem~\ref{thm-lin-test} concerns the homology
isomorphisms, on every weak test category; it gives no model structure, and
Hubert's results are not used. His thesis already exhibits
$\Delta/N(G_{\mathrm{refl}})$ as a homologically test, non-Whitehead
test category, where $G_{\mathrm{refl}}$ is the category of reflexive
globes \citep[Remark 4.4.10, p.~147; \S\S5.5.17--5.5.19,
pp.~177--178]{HubertThesis}. Thus linearization beyond strong
Whitehead examples was already known. The conclusion here covers every
weak test category and every commutative coefficient ring.
Carcac\'ia-Campos \citep[\S\S5.2, 5.4--5.5]{Carcacia} attaches to every weak test category a monoid
whose actions represent all homotopy types. When the original category has
more than one object, that particular monoid is not a weak test category.
The same paper separately gives one-object strict test categories,
including the full transformation monoid of an infinite set and a monoid
of primitive recursive functions; Theorem~\ref{thm-lin-test} applies to those
examples. Guetta's groupoidal comparison
\citep[Theorems 7.3 and 7.11]{Guetta} proves that weak test categories
also model homotopy types by groupoid-valued presheaves, and identifies
the groupoidal and ordinary test conditions. Its coefficient category
and weak equivalences differ from the abelian homology localization here. For a category that only models homotopy types in the weaker, pseudo-test
sense, the conjecture remains open here (Remark~\ref{rem-lin-pseudo}).
We use standard facts about projective resolutions, Yoneda extensions,
and products in derived categories, with exact references beside their
applications. For the projective construction, see \citet[Section 13.19, especially
Lemmas 13.19.3--4 and 13.19.8]{Stacks}. The constructions in this paper
are presented with their check records in \href{\workbenchurl}{the workbench}.

\section*{Proof overview}

\emph{The positive theorem} (Section~\ref{sec-lin-positive}). The adjunction
$\LL\varphi\dashv\kappa$ extends to connective complexes, where its
counit is invertible, so $D_{\ge0}(k)$ is a localization of
$D_{\ge0}(\M)$. It remains to replace complexes by objects. Let
$\mathcal K$ be as in (ii). We represent a connective complex $C$ by a
complex $T$, unbounded in both directions, all of whose terms are in
$\mathcal K$: the Postnikov tower of $C$ is followed by a tower of
degreewise split epimorphisms between complexes with terms in
$\mathcal K$, and its limit has terms which are countable products
of objects of $\mathcal K$. The object $R=\ker(T_0\to T_{-1})$ maps to
$C$ in the derived category, and the remaining part of $T$ consists of acyclic terms,
so this map is inverted by $\LL\varphi$. Applied to a homotopy fiber
product, this gives fullness, and the general criterion gives the
equivalence. When countable coproducts are exact, they
become coproducts in the localization, and the coproduct criterion applies.
The tensor product enters only through the functor $X\mapsto J\otimes X$, and
any additive functor $I$ with a natural monomorphism $X\to IX$ and $IX$
acyclic does as well; for presheaves on a weak test category there is an
explicit exact one, and for modules over a group as in
Corollary~\ref{cor-lin-groups} the coinduced modules give one.

\emph{The general range} (Sections~\ref{sec-lin-finite} and \ref{sec-lin-infinite}).
Pushouts of
interval embeddings turn Yoneda extensions into localization morphisms.
The scalar adjunction identifies the extension groups with the required
derived morphism groups. Naturality and the canonical interval extension
show that these maps are inverse for every suspended scalar target.
Over a field, a finite sum of such targets represents every bounded
connective scalar complex, giving the elementary special case.
For arbitrary coefficient rings, acyclic epimorphisms allow finite
desuspension, and a quotient by maps through acyclic objects gives the
fraction criterion needed to prove that suspension is fully faithful.
Finite cofiber triangles then pass to the category obtained by formally
inverting suspension. The target comparison property is closed under
finite triangles, so the full Postnikov connecting classes lift and
realize every bounded target. On the source side, comparison from
projective scalar stalks and their suspensions is also closed under
finite triangles. If $F$ is full, the
inclusions and projections of an ordinary sum of suspended scalars
give a genuine retract after applying $F$. A shift on repeated
scalar modules, extended by the identity on the complement, has any
chosen zero-differential connective complex as its cofiber.
Fullness lifts this endomorphism. The cycle--boundary exact sequence
then expresses an arbitrary connective complex as one cone between
two such zero-differential complexes. A separate finite cone argument
proves faithfulness from fullness. The intrinsic coproduct and product
criteria use finite truncations and one telescope or fiber triangle;
the five-term Hom sequences retain their kernel and cokernel terms.

\emph{The higher comparison} (Section~\ref{sec-lin-coherent}).
Acyclic monomorphisms give a category of cofibrant objects. Countable
coproduct compatibility provides geometric realizations in its
$\infty$-localization. The universal property of the connective derived
category extends the comparison from projective objects. A comma
category records the augmentation coherently; conservativity then
identifies its value on degree-zero objects with the localization
functor. This gives an inverse on the full mapping spaces.

\emph{Chains of cones} (Section~\ref{sec-lin-chains}). A connective
complex $X$ is replaced by an object $R(X)$ with a natural zigzag
$R(X)[0]\leftarrow\mathbb B(X)\to X$ of maps inverted by $F$. A
transfinite sequence of cokernels attaches cones to the terms of $X$,
and the hypothesis on chains makes the attached terms acyclic. Thus
$\mathcal C$ is the localization of connective complexes at the maps
inverted by $F$, which is $D_{\ge0}(k)$ because the normalization makes
$\kappa$ fully faithful on derived categories.

\emph{The specified integrator} (Sections~\ref{sec-lin-raw} and
\ref{sec-lin-raw-ranges}). Both adjoints of a projective ringoid
integrator are exact as functors into abelian categories. Its ordinary
counit is therefore tested on projective chain objects, which split
into a projective stalk and a degreewise locally finite product of
disks. The right adjoint turns the disks into products of coinduced
modules. Objectwise split acyclic embeddings make these products
retracts of acyclic objects, proving the weak-test assertion for every
integrator. Pure embeddings require a different argument: finite
pure-injective coresolutions, finite scalar morphism modules, or a
degreewise finite projective resolution supply three distinct ranges.
In the last range, Benson and Goodearl's periodic-flat theorem turns
a pure acyclic dual complex of projectives into a contractible one.
The disk formulation also allows an auxiliary realization to compute
the same derived functor: its finite components or preservation of
coproducts can supply the needed vanishing even when the chosen
integrator has infinitely generated terms. Pure scalar descent
settles ordinary presheaves over arbitrary rings. The boundary
examples distinguish failure of a coefficient test from failure of
the ordinary counit itself. An infinite Koszul complex gives the
injective countertest; a sum-to-product cone built from Aoki's Boolean
rings gives the pure-injective countertest. A weighted star separates
the interval hypotheses from flat-module embeddings and countable
scalar forms.

\emph{The examples} (Sections~\ref{sec-lin-two-component}--\ref{sec-lin-counterexample}).
The exact functor $E(V)=V^{**}/V$ vanishes on finite-dimensional
scalars and detects infinite-dimensional ones. Installing it as one
arrow in a two-component square-zero diagram gives alternating free
resolutions whose even scalar homology is $V,E(V),E^2(V),\ldots$.
Adjoining a scalar component makes scalar objects projective and
supplies a tensor by a finite star-shaped pushout. Passing to
nonnegative chain complexes supplies the interval as the contractible
cone of the identity. For the counterexample one uses three components
instead of two: then there is room for a symmetric tensor product with
unit $\kappa k$ itself, given on free objects and extended by right
exactness; it uses only the natural map
$E(V)\otimes U\to E(V\otimes U)$, never a map in the other direction.

\emph{The additional tensor hypotheses} of
Theorem~\ref{thm-lin-essential-surjectivity} make the interval quotient
compute suspension. A sum of successive suspensions
has a tail whose entire scalar homology lies above any specified finite
degree, so each degree is computed by a finite initial sum.

\section{The first possible coproduct defect}\label{sec-lin-low-degree}

Before using an acyclic enlargement, we isolate a restriction on how
derived scalar functors can fail to preserve coproducts. This restriction
needs substantially fewer hypotheses than the linearization theorem.

\begin{proposition}\label{prop-lin-low-degree-sums}
Let $\M$ be a $k$-linear abelian category with enough projectives and
small coproducts, and let
$\varphi:\M\rightleftarrows\operatorname{Mod}(k):\kappa$
be an additive adjunction, with $\varphi$ the left adjoint. For any
small family $(X_i)_{i\in S}$ the canonical map
\[
 b_n:\bigoplus_{i\in S}L_n\varphi(X_i)
       \longrightarrow L_n\varphi\left(\bigoplus_{i\in S}X_i\right)
\]
is injective for every $n\ge0$, and is an isomorphism for $n=0,1$.
If $C_n=\coker b_n$ and $I$ is an injective $k$-module, there is a
natural exact sequence
\[
 0\longrightarrow\Hom_k(C_n,I)
 \longrightarrow\Ext^n_{\M}\left(\bigoplus_iX_i,\kappa I\right)
 \longrightarrow\prod_i\Ext^n_{\M}(X_i,\kappa I)
 \longrightarrow0.
\]
Thus the cone of the derived coproduct comparison has zero homology
in degrees zero and one. No exactness of $\kappa$ or of coproducts
in $\M$ is assumed.
\end{proposition}

\begin{proof}
Write $\mu_i:X_i\to\bigoplus_jX_j$ and
$p_i:\bigoplus_jX_j\to X_i$ for the inclusions and coordinate
projections. Additivity gives
$L_n\varphi(p_j)L_n\varphi(\mu_i)=\delta_{ij}$.
An element of the source of $b_n$ has finite support, so these
identities detect each coordinate and prove injectivity. Since
$\varphi$ is a left adjoint, $b_0$ is an isomorphism.

For a projective resolution $P_\bullet\to X$, adjunction and
injectivity of $I$ give natural identifications
\[
 \Ext^n_{\M}(X,\kappa I)
 =H^n\Hom_k(\varphi P_\bullet,I)
 =\Hom_k(L_n\varphi(X),I).
\]
This calculation does not require $\varphi P_j$ to be projective.
Dualizing the already proved short exact sequence defining $C_n$
proves the displayed exact sequence. In an abelian category with
coproducts the restriction map
\[
 \Ext^1_{\M}\left(\bigoplus_iX_i,Y\right)
       \longrightarrow\prod_i\Ext^1_{\M}(X_i,Y)
\]
is injective. Indeed, if an extension of $\bigoplus_iX_i$ by
$Y$ splits after restriction to every $X_i$, its chosen splittings
assemble by the coproduct property into a section of the original
epimorphism. Thus its class is zero. This is the AB3 argument in
\citet[Proposition~3.11(b), and the paragraph following
Theorem~3.13]{ArgudinMonroy}, which we have stated here without
an exact-coproduct assumption.
Applying it with $Y=\kappa I$, where $I$ is an injective cogenerator,
gives $\Hom_k(C_1,I)=0$, hence $C_1=0$.
Finally, coproducts of scalar modules are exact. The long exact
homology sequence of the derived comparison cone, together with
injectivity of every $b_n$, identifies its homology with $C_n$.
\end{proof}

\begin{corollary}\label{cor-lin-low-degree-scalars}
In Proposition~\ref{prop-lin-low-degree-sums}, suppose in addition
that $\kappa$ is exact and preserves small coproducts, and that
the canonical map $\LL\varphi(\kappa k)\to k[0]$ is an
isomorphism. Then, for every $k$-module $U$,
\[
 \varphi\kappa U\xrightarrow{\sim}U,
 \qquad L_1\varphi(\kappa U)=0.
\]
For every pair $U,V$, applying $\kappa$ induces an isomorphism
\[
 \Ext^1_k(U,V)\xrightarrow{\sim}
       \Ext^1_{\M}(\kappa U,\kappa V).
\]
Consequently, a failure of scalar normalization under the unit
hypothesis can first occur only in degree two.
\end{corollary}

\begin{proof}
For a free module $Q$, coproduct preservation and
Proposition~\ref{prop-lin-low-degree-sums} give
$\varphi\kappa Q\simeq Q$ and $L_1\varphi(\kappa Q)=0$.
Both $\varphi\kappa$ and the identity are right exact, so a free
presentation identifies their canonical comparison on every module.
Choose an exact sequence $0\to K\to Q\to U\to0$ with $Q$ free.
Exactness of $\kappa$ and the long exact derived sequence place
$L_1\varphi(\kappa U)$ between the zero module
$L_1\varphi(\kappa Q)$ and the injective map
$\varphi\kappa K\to\varphi\kappa Q$, identified with $K\to Q$.
This proves its vanishing.

Applying $\varphi$ to an extension of $\kappa U$ by $\kappa V$
therefore gives an extension of $U$ by $V$. Applying $\kappa$
back gives the original extension: the adjunction unit maps the
original middle object to $\kappa\varphi$ of that object, and the
maps on its subobject and quotient are isomorphisms. The short
five lemma makes the middle map an isomorphism as well.
Conversely, the counit $\varphi\kappa\simeq\id$ identifies the
other composite with the identity on scalar extensions. These
constructions respect Baer sums and prove the assertion.
\end{proof}

\begin{remark}\label{rem-lin-degree-two-sharpness}
The degree-two bound is sharp for additive scalar adjunctions.
In the two-component category of Section~\ref{sec-lin-two-component},
$L_2\varphi(\kappa V)=V^{**}/V$ over a field. For a countably
infinite free $V=\bigoplus_{\mathbb N}k$, the comparison $b_2$
has zero source and nonzero target. The symmetric monoidal
counterexample of Theorem~\ref{thm-lin-counterexample} uses the
three-component construction and has its first scalar defect in
degree three.
\end{remark}

\section{Finite scalar targets and the bounded theorem}\label{sec-lin-finite}

This section proves Theorem~\ref{thm-lin-bounded-all-rings}, its field special
case Theorem~\ref{thm-lin-bounded-targets}, and
Corollary~\ref{cor-lin-finite-projective-sources}. Put
$I X=J\otimes X$ and $S X=\coker(\alpha\otimes1_X)$.
Only the additive functor $I$, the natural monomorphism
$\alpha_X:X\to I X$, and the vanishing $\LL\varphi(I X)=0$
are used. In particular, right exactness of the tensor is unnecessary.
Write $F=\LL\varphi$ and $\mathcal C=\M[W^{-1}]$.
The short exact sequence
\begin{equation}\label{eq-lin-abstract-suspension}
 0\longrightarrow X\xrightarrow{\alpha_X}I X
       \longrightarrow S X\longrightarrow0
\end{equation}
gives a natural isomorphism $F(SX)\simeq F(X)[1]$.
It follows that $S$ preserves $W$ and induces an endofunctor of
$\mathcal C$.

\subsection{Finite roofs and conservativity}

Every morphism of $\mathcal C$ has a representative
\begin{equation}\label{eq-lin-left-roof}
 X\longrightarrow Z\xleftarrow{s}Y,
 \qquad s\text{ a monomorphism in }W.
\end{equation}
Here we need only existence of such representatives, and make no
assertion about a strict equality criterion for fractions in $\M$.
To see existence, factor any $w:A\to B$ in $W$ as
\[
 A\xrightarrow{(w,\alpha_A)}B\oplus I A
       \xrightarrow{p}B.
\]
Both maps belong to $W$, and the first is monic. The ordinary
section $h:B\to B\oplus I A$ of $p$ is also a monomorphism in
$W$, and becomes $p^{-1}$ after localization. Thus
$w^{-1}=(w,\alpha_A)^{-1}h$ uses only an inverted weak
monomorphism. A pushout of a monomorphism in $W$ is again such
a monomorphism: its cokernel is unchanged, and that cokernel is
$F$-acyclic by the derived exact sequence. Pushouts therefore combine
any finite string of the resulting arrows into
\eqref{eq-lin-left-roof}.

Consequently $F:\mathcal C\to D_{\ge0}(k)$ is conservative.
If the image of \eqref{eq-lin-left-roof} is an isomorphism, its forward
arrow also belongs to $W$, so both arrows of the representative
are invertible in $\mathcal C$.

The additive structure and finite biproducts descend to
$\mathcal C$. Indeed the finite-sum bifunctor preserves $W$ in
each variable. It therefore descends, together with its natural
injections, projections, diagonal, codiagonal, zero maps, and
negation. Their usual identities establish the biproduct universal
property and the additive laws in $\mathcal C$.

\subsection{Extension classes give morphisms}

For a short exact sequence
$e:0\to A\to B\to D\to0$, form the pushout
$T=B\sqcup_A I A$. Its canonical epimorphism $p:T\to D$ has
kernel $I A$, hence lies in $W$. There is a map $q:T\to S A$
which is zero on $B$ and is the quotient map on $I A$. Define
\begin{equation}\label{eq-lin-extension-boundary}
 \delta(e)=(-q)p^{-1}:D\longrightarrow S A
 \quad\text{in }\mathcal C.
\end{equation}
This is natural for a morphism of short exact sequences, including
maps on both endpoints. After applying $F$ and identifying
$F(SA)$ with $F(A)[1]$, it is the usual connecting morphism.
For the sign, use the exact sequence
$0\to A\xrightarrow{(i,-\alpha_A)}B\oplus I A\to T\to0$.
Projection to $B$ compares it with $e$; projection to $I A$
compares it with \eqref{eq-lin-abstract-suspension} through $-1_A$.
These two comparisons give exactly the minus sign in
\eqref{eq-lin-extension-boundary}.

For the particular sequence
$e_A:0\to A\to I A\to S A\to0$, the difference of the two
maps $I A\to I A\sqcup_A I A$ kills $\alpha_A$, so induces
$j:S A\to T$. Directly, $pj=1$ and $qj=-1$. Since $p$ lies
in $W$, its inverse in $\mathcal C$ is $j$, and therefore
\begin{equation}\label{eq-lin-universal-boundary}
                 \delta(e_A)=1_{S A}.
\end{equation}

Split an exact Yoneda $n$-extension of $X$ by $A$ at its
intermediate image objects. Compose the $n$ maps
\eqref{eq-lin-extension-boundary}, applying the necessary successive
powers of $S$. This defines natural maps
\begin{equation}\label{eq-lin-yoneda-realization}
 \theta_X:\Ext^n_\M(X,A)
             \longrightarrow\Hom_{\mathcal C}(X,S^n A).
\end{equation}
A morphism of $n$-extensions induces maps on every intermediate
image, so naturality of the short-extension boundary proves that
equivalent extensions have the same image. Pullback on the last
endpoint proves contravariant naturality in $X$; the construction
also respects the other endpoint and splicing. For $n=0$ it is the
ordinary localization map on morphisms. We use the usual
identification of Yoneda extensions with derived $\Ext$, proved in
the Stacks Project, Lemma 13.27.5, and the splicing description
following Lemma 13.27.6 \citep{StacksExt}.

Let $u_n\in\Ext^n_\M(S^n A,A)$ be obtained by splicing the
$n$ sequences \eqref{eq-lin-abstract-suspension} for
$A,SA,\ldots,S^{n-1}A$. Equation~\eqref{eq-lin-universal-boundary}
gives
\begin{equation}\label{eq-lin-universal-extension}
                 \theta_{S^n A}(u_n)=1_{S^n A}.
\end{equation}

\subsection{The comparison into a suspended scalar}

\begin{lemma}\label{lem-lin-scalar-targets}
Let $k$ be any commutative ring and retain the scalar and interval
hypotheses, including \eqref{eq-lin-scalar-normalization}. For every
$X\in\M$, every $k$-module $V$, and every $n\ge0$, the canonical
comparison is a bijection
\[
 \Hom_{\mathcal C}(X,S^n\kappa V)
       \xrightarrow{\ \sim\ }
 \Hom_{D(k)}(F X,V[n]).
\]
No hypothesis on infinite sums or tensor exactness is needed.
\end{lemma}

\begin{proof}
Exactness of $\kappa$ implies that $\varphi$ takes projectives to
projective $k$-modules: for a projective $P$, the functor
$\Hom_k(\varphi P,-)=\Hom_\M(P,\kappa(-))$ is exact.
If $P_\bullet\to X$ is a projective resolution, the adjunction
therefore identifies the complexes computing both sides of
\begin{equation}\label{eq-lin-scalar-ext}
 \Ext^n_\M(X,\kappa V)
       \simeq\Hom_{D(k)}(F X,V[n]).
\end{equation}
In particular the contravariant functor
$H(X)=\Ext^n_\M(X,\kappa V)$ sends $W$ to bijections and
extends to $\mathcal C$. The natural transformation $\theta$
of \eqref{eq-lin-yoneda-realization} extends as well, since both its
source and target invert $W$.

Under \eqref{eq-lin-scalar-ext}, applying $F$ to $\theta_X(e)$
recovers $e$: both are the composite of the connecting morphisms
of its short exact sequences. Thus the comparison composed with
$\theta_X$ is the identity on $H(X)$.
For the other composite, put $A=\kappa V$. The class $u_n$
corresponds under \eqref{eq-lin-scalar-ext} to the natural isomorphism
$F(S^n\kappa V)\simeq V[n]$. Both composites are natural in
$X\in\mathcal C$. The Yoneda lemma says that the endomorphism
of $\Hom_{\mathcal C}(-,S^n\kappa V)$ is determined by its
value on $1_{S^n\kappa V}$. That value is $\theta(u_n)$, which
is the identity by \eqref{eq-lin-universal-extension}. The two maps
are therefore inverse. For $n=0$ the same argument uses the
identity extension class.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-lin-bounded-targets}]
Choose $d$ such that $H_nF(Y)=0$ for $n>d$ and set
$V_n=H_nF(Y)$ for $0\le n\le d$. A complex of vector spaces
splits into its homology spaces and contractible disks, so choose
an isomorphism
\[
 F(Y)\simeq\bigoplus_{n=0}^d V_n[n].
\]
Set $R=\bigoplus_{n=0}^d S^n\kappa V_n$. Its $F$-image is the
right side. Lemma~\ref{lem-lin-scalar-targets} and finite biproducts
give a bijection from $\Hom_{\mathcal C}(X,R)$ to
$\Hom_{D(k)}(F X,F R)$ for every $X$. In particular, the chosen
isomorphism $F Y\to F R$ lifts to $r:Y\to R$ in $\mathcal C$.
Conservativity makes $r$ invertible. Composing with $r$ now proves
the desired comparison into $Y$. Every bounded connective scalar
complex is represented by one of these finite sums, which proves
the equivalence of the stated full subcategory with
$D^b(k)_{\ge0}$.
\end{proof}

\subsection{Projective sources and arbitrary targets}

The finite argument also controls a class of sources against
unbounded targets.

\begin{proposition}\label{prop-lin-projective-sources}
Under the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, let $P$
be projective in $\M$. For every $Y\in\M$ the comparison
\[
 \Hom_{\mathcal C}(P,Y)\longrightarrow\Hom_{D(k)}(F P,F Y)
\]
is bijective. The same holds with source $\kappa V$ if $V$ is
a projective $k$-module. In particular, over a field it holds for
every scalar source $\kappa V$, without a bound on $F Y$.
\end{proposition}

\begin{proof}
The unit $\eta_P:P\to\kappa\varphi P$ is in $W$:
$F P=\varphi P[0]$, and the scalar counit identifies $F\eta_P$
with the identity. The same holds for every projective in $\M$.
Since $\varphi P$ is a projective $k$-module,
\[
 \Hom_{D(k)}(F P,F Y)=\Hom_k(\varphi P,\varphi Y).
\]
Choose a projective epimorphism $q:Q\to Y$. Right exactness of
$\varphi$ makes $\varphi q$ epic. A prescribed map
$\varphi P\to\varphi Y$ lifts to $g:\varphi P\to\varphi Q$.
The morphism
\[
 q\,\eta_Q^{-1}\,\kappa(g)\,\eta_P:P\longrightarrow Y
\]
in $\mathcal C$ proves surjectivity.

For injectivity, let $h$ have zero derived image and choose a roof
$P\xrightarrow{u}E\xleftarrow{s}Y$ as in
\eqref{eq-lin-left-roof}. Choose a projective epimorphism $q:Q\to E$.
Projectivity of $P$ gives $v:P\to Q$ with $qv=u$. Let
$i:K\to Q$ be its kernel. The sequence
$\varphi K\to\varphi Q\to\varphi E\to0$ is exact.
Because $\varphi q\,\varphi v=0$ and $\varphi P$ is
projective, $\varphi v$ lifts to $a:\varphi P\to\varphi K$.
Surjectivity already proved supplies $b:P\to K$ in $\mathcal C$
with this derived image. The map $v-ib:P\to Q$ has zero
$F$-image. Comparison into $Q$ is injective, since
$Q\simeq\kappa\varphi Q$ and
Lemma~\ref{lem-lin-scalar-targets} applies. Hence $v=ib$, giving
$u=qib=0$ and $h=0$.

Finally, for projective $V$ choose a projective epimorphism
$Q\to\kappa V$. The surjection $\varphi Q\to V$ splits.
Thus $\kappa V$ is a retract in $\mathcal C$ of
$\kappa\varphi Q\simeq Q$. Passing to this retract in both Hom
functors proves the last assertion. This does not assert that
$\kappa V$ is projective in the original abelian category.
\end{proof}

\subsection{Suspended scalar sources}

\begin{proposition}\label{prop-lin-suspended-sources}
Under the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, let $V$ be
a projective $k$-module. For every $n\ge0$ and every $Y\in\M$, the
comparison
\[
 \Hom_{\mathcal C}(S^n\kappa V,Y)
 \longrightarrow \Hom_{D(k)}(V[n],FY)
\]
is bijective. Consequently, over a field the comparison is
bijective for every bounded-homology source and every target.
\end{proposition}

\begin{proof}
For an ordinary morphism $f:A\to B$, put
\[
 C(f)=\coker\bigl((f,-\alpha_A):A\longrightarrow B\oplus IA\bigr).
\]
There is an exact sequence $0\to B\to C(f)\to SA\to0$.
An ordinary commuting square induces a map of these sequences.
If both its endpoint maps belong to $W$, so does the resulting
map between the $C(f)$, by the derived exact sequence. If $f$ is
monic, the canonical map $C(f)\to\coker f$ has kernel $IA$ and
belongs to $W$. These observations use only finite constructions.

We first prove surjectivity by induction on $n$. The case $n=0$ is
Proposition~\ref{prop-lin-projective-sources}. For $n>0$, choose an
exact sequence
\[
 0\longrightarrow K\xrightarrow{i}P\xrightarrow{p}Y
 \longrightarrow0
\]
with $P$ projective. Since $V$ is projective, the desired derived
map is a homomorphism $v:V\to H_nFY$. The connecting homomorphism
embeds $H_nFY$ into $H_{n-1}FK$, since $FP=\varphi P[0]$.
By induction the composite is realized by a morphism
\[
 a:A=S^{n-1}\kappa V\longrightarrow K
 \quad\text{in }\mathcal C.
\]
Its composite with $i$ has zero derived image. We construct a map
$g:SA\to Y$ satisfying $\delta g=Sa$, where
$\delta:Y\to SK$ is the boundary in \eqref{eq-lin-extension-boundary}.
This identity will give the prescribed map on degree-$n$ homology.

Choose a representative $a=s^{-1}u$, with $u:A\to E$ and a
weak monomorphism $s:K\to E$. Form $P'=P\amalg_K E$.
The map $P\to P'$ is in $W$, so $FP'$ is concentrated in degree
zero. All-scalar normalization therefore makes the adjunction
unit $\eta:P'\to\kappa\varphi P'$ a weak equivalence.
Write $r:E\to\kappa\varphi P'$ for its composite with the
pushout map. The composite $ru:A\to\kappa\varphi P'$ has zero
derived image, hence zero image under $\varphi$. By the scalar
adjunction it is the zero morphism in $\M$ itself.

There is a commuting square from $i:K\to P$ to
$r:E\to\kappa\varphi P'$ whose vertical maps lie in $W$.
It gives a weak equivalence
\[
 c:C(i)\longrightarrow C(r).
\]
Let $b:C(i)\to Y$ be the canonical weak equivalence. Because
$ru=0$, the map $Iu:IA\to IE$ induces
$h:SA\to C(r)$: its restriction to $\alpha_A(A)$ is zero in
the displayed cokernel defining $C(r)$. Put
\[
 g=-bc^{-1}h:SA\longrightarrow Y\quad\text{in }\mathcal C.
\]
To check the sign and boundary, let $q_i:C(i)\to SK$ and
$q_r:C(r)\to SE$ be the quotient maps. They satisfy
$q_rc=(Ss)q_i$ and $q_rh=Su$. Formula~\eqref{eq-lin-extension-boundary}
gives $\delta=-q_ib^{-1}$, and consequently
\[
 \delta g=q_ic^{-1}h=(Ss)^{-1}Su=Sa.
\]
After applying $F$, the connecting map is injective in degree
$n$. The last identity therefore proves that $Fg$ is the given
map $V[n]\to FY$. This proves surjectivity for every $n$.

For injectivity, let $z:S^n\kappa V\to Y$ have zero derived
image, and choose a representative
\[
 S^n\kappa V\xrightarrow{u}E\xleftarrow{s}Y,
 \qquad s\in W.
\]
Put $B=S^n\kappa V$. The triangle
$FB\xrightarrow{Fu}FE\to F(C(u))\to FB[1]$ splits, since
$Fu=0$. Hence there is a map $t:FB[1]\to F(C(u))$ for which
\[
 (Fj,t):FE\oplus FB[1]\longrightarrow F(C(u))
\]
is an isomorphism, where $j:E\to C(u)$ is the canonical map.
Surjectivity just proved at $n+1$ lifts $t$ to
$\widetilde t:SB\to C(u)$ in $\mathcal C$.
Conservativity of $F$ makes
$(j,\widetilde t):E\oplus SB\to C(u)$ an isomorphism in
$\mathcal C$. In particular $j$ has a left inverse.
The relation defining $C(u)$ says that $ju$ factors through
$IB$, which is zero in $\mathcal C$. Thus $ju=0$, and the left
inverse of $j$ gives $u=0$ and then $z=0$. Additivity proves
injectivity of the comparison.

Over a field, every bounded-homology source is isomorphic in
$\mathcal C$ to a finite sum of suspended scalar objects, by
Theorem~\ref{thm-lin-bounded-targets}. Apply the first assertion to
each of the finitely many summands.
\end{proof}

\subsection{Acyclic epimorphisms and desuspension}

There is also a finite construction in the opposite direction to the
interval monomorphism. It applies to objects with vanishing zeroth
homology and does not assert the existence of an inverse to suspension
on morphism sets.

\begin{proposition}\label{prop-lin-desuspension}
Under the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, let $Y$ satisfy
$\varphi Y=H_0FY=0$. There is a short exact sequence in $\M$
\[
 0\longrightarrow K'\longrightarrow A\longrightarrow Y
   \longrightarrow0
 \qquad\text{with }FA=0.
\]
Consequently $Y\simeq SK'$ in $\mathcal C$. More generally, if
$H_iFY=0$ for $0\le i<n$, then $Y\simeq S^nY_n$ for some
$Y_n\in\M$. Every map $f:X\to Y$ for which $\varphi f$ is
surjective factors in $\M$ as a weak monomorphism followed by an
epimorphism.
\end{proposition}

\begin{proof}
Choose a projective epimorphism $p:P\to Y$ with kernel $K$, and
put $V=\varphi P$. The module $V$ is projective. The unit
$\eta_P:P\to\kappa V$ is weak, and its restriction
$r:K\to\kappa V$ induces the surjection
$\varphi K\to V$, because $\varphi Y=0$. Choose a section of
that surjection. Proposition~\ref{prop-lin-projective-sources} lifts it
to $a:\kappa V\to K$ in $\mathcal C$, with $ra=1$.
Represent $a$ by a left roof
\[
 \kappa V\xrightarrow{u}E\xleftarrow{t}K,
 \qquad t\text{ a weak monomorphism}.
\]
The scalar adjunction and the isomorphism $\varphi t$ give a unique
ordinary morphism $r_E:E\to\kappa V$ satisfying $r_Et=r$.
Since $r_Eu=1$ in the localization, the scalar adjunction, or
Lemma~\ref{lem-lin-scalar-targets} in degree zero, shows that this
identity already holds in $\M$. Thus
$E=\kappa V\oplus K'$ for $K'=\ker r_E$.

Form the pushout $P'=P\amalg_K E$. Its maps $P\to P'$ and
$E\to P'$ are monomorphisms; the first is weak. The maps
$\eta_P$ and $r_E$ induce $r_P:P'\to\kappa V$, which is weak
by two out of three. Its section is the composite
$\kappa V\xrightarrow{u}E\to P'$. Therefore
$P'=\kappa V\oplus A$, where $A=\ker r_P$ and $FA=0$.
In these decompositions the inclusion $E\to P'$ is the identity
on $\kappa V$ and a monomorphism $K'\to A$ on the other
summand. Taking its cokernel, which is $Y$, gives the asserted
short exact sequence.

To compare $Y$ with $SK'$, form $B=A\amalg_{K'}IK'$.
There are epimorphisms $B\to Y$ and $B\to SK'$ with kernels
$IK'$ and $A$, respectively. Both kernels are $F$-acyclic, so
both epimorphisms are weak. The derived short exact sequence gives
$FK'\simeq FY[-1]$. Repeating this finite construction proves the
assertion about $n$ successive suspensions.

Finally, for the given $f$ use the ordinary cone
$C(f)=\coker((f,-\alpha_X):X\to Y\oplus IX)$.
Its zeroth scalar homology is $\coker(\varphi f)=0$.
Choose an acyclic epimorphism $A_f\to C(f)$ by the first part,
and pull it back along $Y\oplus IX\to C(f)$. The resulting
object $E_f$ fits into $0\to X\to E_f\to A_f\to0$ and
maps epimorphically to $Y\oplus IX$. Hence $X\to E_f$ is a
weak monomorphism, and $E_f\to Y$ is an epimorphism whose
composite with it is $f$.
\end{proof}

\subsection{Suspension is full}

\begin{proposition}\label{prop-lin-suspension-full}
Under the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, the functor
$S:\mathcal C\to\mathcal C$ is full. This holds over every
commutative coefficient ring, for arbitrary objects of $\mathcal C$,
without any boundedness hypothesis on their scalar homology.
\end{proposition}

\begin{proof}
We first record an extension calculation. For an exact sequence
\[
            e:\quad0\longrightarrow L\longrightarrow B
                       \longrightarrow SX\longrightarrow0,
\]
there are a weak monomorphism $i:L\to P$ and an ordinary map
$g:X\to P$ such that
\[
                         \delta(e)=(Si)^{-1}Sg
             \quad\text{in }\operatorname{Hom}_{\mathcal C}(SX,SL).
\]
Indeed, pull the extension back along $IX\to SX$, giving
$P=IX\times_{SX}B$ and an exact sequence
$0\to L\xrightarrow{i}P\to IX\to0$. Since $F(IX)=0$,
the monomorphism $i$ belongs to $W$. Push $e$ out along $i$.
Its restriction to $IX$ is the pushout of the last exact sequence
along its own kernel inclusion $L\to P$, and therefore splits.
Explicitly, this pushout has middle object
$(P\oplus P)/\operatorname{im}(i,-i)$; the difference of
the two inclusions $P\to P\amalg_LP$ factors through $IX$ and
provides a section of the projection onto $IX$.

Choose the resulting lift $IX\to B\amalg_LP$ of $IX\to SX$.
Its restriction to $X$ lands in the kernel $P$, giving $g:X\to P$.
The pushed-out extension is the pushout of
$0\to X\to IX\to SX\to0$ along $g$. Its boundary is therefore
$Sg$, since the canonical interval boundary is the identity.
Naturality of the boundary under the coefficient map $i$ gives
$Si\,\delta(e)=Sg$, proving the assertion. This calculation uses
only pullbacks, pushouts and the previously fixed boundary sign.

Now let $h:SX\to SY$ be an arbitrary arrow of $\mathcal C$.
Represent it by a left roof
\[
                 SX\xrightarrow{u}E\xleftarrow{s}SY,
                    \qquad s\text{ a weak monomorphism}.
\]
Its target $E$ has $\varphi E=0$, because $FE\simeq F(SY)$ is
one-connective. Proposition~\ref{prop-lin-desuspension} gives an exact
sequence
\[
             e_E:\quad0\longrightarrow L\longrightarrow A
                         \longrightarrow E\longrightarrow0,
                     \qquad FA=0.
\]
Its boundary $\delta_E:E\to SL$ is invertible in $\mathcal C$.
For completeness, the boundary construction uses
$A\amalg_LIL\to E$ with kernel $IL$ and
$A\amalg_LIL\to SL$ with kernel $A$; both arrows belong to $W$.

Pull $e_E$ back along $u$ and along $s$. Applying the extension
calculation separately to these two pullbacks yields arrows
$a:X\to L$ and $b:Y\to L$ in $\mathcal C$ satisfying
\[
                      Sa=\delta_Eu,\qquad
                      Sb=\delta_Es.
\]
For example, the first arrow is $i^{-1}g$ in the notation above.
The arrow $Sb$ is invertible. Hence $F(b)[1]$ is invertible in
$D(k)$, and so is $F(b)$. Conservativity of $F$ makes $b$
invertible in $\mathcal C$. It follows that
\[
                  S(b^{-1}a)=(\delta_Es)^{-1}(\delta_Eu)
                            =s^{-1}u=h.
\]
Thus every arrow between suspensions is a suspension of an arrow.
The next proposition proves uniqueness of the desuspension.
\end{proof}

\subsection{Faithfulness of suspension}

\begin{proposition}\label{prop-lin-suspension-faithful}
Under the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, suspension
$S:\mathcal C\to\mathcal C$ is faithful. Consequently it is fully
faithful, and its essential image is the full subcategory on objects
$Y$ with $H_0(FY)=0$.
\end{proposition}

\begin{proof}
We first establish an equality criterion for the localization.
Let $\mathcal Z$ be the full subcategory of $F$-acyclic objects and
let $\mathcal H=\mathcal M/[\mathcal Z]$ be the additive quotient
by maps factoring through such objects. These maps form an ideal,
since $\mathcal Z$ is closed under finite sums. Denote by $T$ the
images of weak monomorphisms in $\mathcal H$.

The class $T$ admits a left calculus of fractions. Closure under
composition is immediate, and ordinary pushouts give the left Ore
squares. For cancellation, take a weak monomorphism $s:A\to B$
and a map $h:B\to Y$ with $hs=0$ in $\mathcal H$. Thus $hs=ba$
for maps $a:A\to Z$, $b:Z\to Y$ with $FZ=0$. The pushout
$P=B\amalg_A Z$ is an extension of $\operatorname{coker}s$ by $Z$.
Both are acyclic, so $P$ is acyclic. The induced map $P\to Y$
shows that $h=0$ in $\mathcal H$. In particular cancellation holds
without a further denominator. This verifies all three axioms of
\citet[Definition 4.27.1]{StacksFractions}.

There is a canonical identification
$\mathcal C=\mathcal H[T^{-1}]$. Indeed, every functor inverting
$W$ identifies maps whose difference factors through an acyclic
object $Z$: the sections $(1,0),(1,a):X\to X\oplus Z$ of the weak
projection become equal, and composing them with $(f,b)$ identifies
$f$ and $f+ba$. Conversely, the graph factorization of a weak map
is a weak monomorphism followed by a projection whose inverse
already exists modulo maps through the acyclic interval object.
The two universal properties give the identification. The standard
fraction equality criterion, \citet[Lemma 4.27.6]{StacksFractions},
therefore says that an ordinary map $h:X\to Y$ is zero in
$\mathcal C$ exactly when there are a weak monomorphism $j:Y\to Z$
and a factorization
\[
                    jh=vu,\qquad X\xrightarrow{u}A
                          \xrightarrow{v}Z,\qquad FA=0.
\]

Now let $f:X\to Y$ be an ordinary map with $Sf=0$ in $\mathcal C$.
Apply this criterion to obtain
\[
       j:SY\hookrightarrow Z\text{ weak},\qquad
       u:SX\to A,\quad v:A\to Z,\quad FA=0,\quad jSf=vu.
\]
Since $FZ\simeq F(SY)$, one has $\varphi Z=0$.
Proposition~\ref{prop-lin-desuspension} supplies an acyclic object $B$
and an epimorphism $e:B\to Z$. Form the exact sequence
\[
 0\longrightarrow R\longrightarrow IY\oplus A\oplus B
   \xrightarrow{\,j q_Y-v-e\,}Z\longrightarrow0,
       \qquad q_Y:IY\twoheadrightarrow SY.
\]
The map $i:Y\to R$ with components $(\alpha_Y,0,0)$ is monic
and weak. To see weakness, compare this sequence with
$0\to Y\to IY\to SY\to0$ using $j$ on the quotients.
The middle terms are acyclic and the quotient comparison is weak,
so the kernel comparison is weak by the derived exact triangles.

Naturality of the quotient maps and $jSf=vu$ show that
\[
          (If,u q_X,0):IX\longrightarrow IY\oplus A\oplus B
\]
lands in $R$. Its restriction along $\alpha_X$ is $if$.
Thus $if$ factors through the acyclic object $IX$ and is zero
in $\mathcal C$. Since $i$ is weak, $f=0$ in $\mathcal C$.

For an arbitrary arrow $a=s^{-1}f$ of $\mathcal C$, the equality
$Sa=0$ implies $Sf=0$, because $Ss$ is invertible. The ordinary-map
case gives $a=0$. Additivity proves faithfulness on every Hom group.
Proposition~\ref{prop-lin-suspension-full} gives fullness, and
Proposition~\ref{prop-lin-desuspension} identifies the essential image.
\end{proof}

\subsection{Bounded targets over an arbitrary ring}

\begin{proof}[Proof of Theorem~\ref{thm-lin-bounded-all-rings}]
We first give the finite triangulated construction needed for this
extension. Equip $\M$ with monomorphisms as cofibrations and $W$ as
weak equivalences. These satisfy the four axioms of a pointed
cofibration category in \citet[Definition 1.1]{Schwede2013}.
The only verifications beyond the abelian axioms are that a pushout
of a weak monomorphism is weak, because its cokernel is acyclic,
and that every map factors as
\[
 X\xrightarrow{(f,\alpha_X)}Y\oplus IX\longrightarrow Y.
\]
The first map is monic and the second is weak. The gluing assertion
for two pushout squares follows by comparing their cokernel short
exact sequences and then their pushout short exact sequences under $F$.
All these operations are finite.

We use the finite triangle construction in the proof of
\citet[Theorem A.12, pp.~909--911]{Schwede2013}, with
\citet[pp.~1--3]{SchwedeCorrection}. We spell out why its hypotheses
and its cited fraction inputs hold here. Proposition~\ref{prop-lin-suspension-faithful}
gives left roofs and equality after a weak monomorphism modulo a map
through an acyclic object. This last relation is exactly the cylinder
homotopy relation required in that proof. In one direction, a cylinder
projection has a section and an acyclic kernel, through which the
difference of its endpoints factors. Conversely, if $g-f=ba$ through
an acyclic $A$, the object
\[
 X\oplus A\oplus IX,
 \qquad i_0=(1,0,0),\quad i_1=(1,a,\alpha_X)
\]
is a cylinder: its projection to $X$ is weak and
$(i_0,i_1):X\oplus X\to X\oplus A\oplus IX$ is monic.
The map $(f,b,0)$ gives the homotopy. Finite biproducts have already
descended to $\mathcal C$. The two collapse identities in
\citet[Proposition A.6]{Schwede2013} therefore make the collapse
involution $-1$ in this additive category, providing the sign in
rotation without assuming that suspension is essentially surjective.
The corrected triangle-existence axiom uses the displayed graph
factorization of a left-roof numerator. The remaining completion
and octahedron arguments use the finite pushouts and gluing just
verified. Thus the right-triangle axioms hold in $\mathcal C$.
The chosen cones are $X\to IX$; Proposition~1 of
\citet{SchwedeCorrection}, applied to $If$ and the identity of $IY$,
identifies their suspension functor with our $S$.

There is a sign convention to specify. Schwede's connecting map for
$0\to A\to B\to D\to0$ is $qp^{-1}$ in the notation of
\eqref{eq-lin-extension-boundary}; ours is $-qp^{-1}$.
Transport his triangle structure along $-1:S\to S$. Then its
connecting maps are exactly \eqref{eq-lin-extension-boundary}.
With the natural identification $F(SA)\simeq F(A)[1]$ from
\eqref{eq-lin-abstract-suspension}, these triangles become the usual
short-exact-sequence triangles in $D(k)$. This follows from
$0\to A\xrightarrow{(\alpha_A,-i)}IA\oplus B\to IA\amalg_A B\to0$:
projection onto $IA$ gives the connecting map, and removing $IA$
changes the first map from $-F(i)$ to $F(i)$ and introduces the
specified minus sign. No underived exactness of $\varphi$ is asserted.

Now invert suspension formally. Objects of the resulting additive
category $\mathcal T$ are written $X[-a]$, $a\ge0$, and
\[
 \Hom_{\mathcal T}(X[-a],Y[-b])
 =\varinjlim_{r\ge\max(a,b)}
       \Hom_{\mathcal C}(S^{r-a}X,S^{r-b}Y).
\]
Propositions~\ref{prop-lin-suspension-full} and~\ref{prop-lin-suspension-faithful}
make every transition bijective, so $\mathcal C\to\mathcal T$ is
fully faithful. A triangle in $\mathcal T$ is distinguished when,
after a sufficiently large common positive shift, it is one of the
right triangles above, with the usual sign on the last arrow of a
shifted triangle. Three rotations give compatibility with increasing
the shift. Every finite diagram and its finitely many equations can
be represented at one common suspension level. The right-triangle
axioms there therefore give all the triangulated axioms in
$\mathcal T$; inverse rotation follows from positive rotation and
invertibility of the shift. This construction is finite at each
use and imposes no infinite completion.

The derived comparison extends to an exact functor
$F^{\mathrm{st}}:\mathcal T\to D(k)$ by
$F^{\mathrm{st}}(X[-a])=F(X)[-a]$. It is conservative: represent a
map at a common suspension level and use conservativity of $F$
in $\mathcal C$. Moreover, an object of $\mathcal T$ has connective
image precisely when it is isomorphic to an object of $\mathcal C$.
Indeed, if $F(X)[-a]$ is connective, the first $a$ homology groups
of $FX$ vanish. Proposition~\ref{prop-lin-desuspension} gives
$X\simeq S^aY$ in $\mathcal C$, hence $X[-a]\simeq Y$ in
$\mathcal T$.

For every module $V$, every integer $n$, and every $X[-a]\in\mathcal T$,
choose $r\ge a$ with $r+n\ge0$. Lemma~\ref{lem-lin-scalar-targets} gives
\begin{align*}
 \Hom_{\mathcal T}(X[-a],\kappa V[n])
 &\cong\Hom_{\mathcal C}(S^{r-a}X,S^{r+n}\kappa V)\\
 &\cong\Hom_{D(k)}(FX[r-a],V[r+n])\\
 &\cong\Hom_{D(k)}(FX[-a],V[n]).
\end{align*}
These identifications are compatible with further suspension.
Let $\mathcal R$ consist of the targets $B\in\mathcal T$ for which
the comparison is bijective from every object of $\mathcal T$
to every shift of $B$. The scalar objects belong to $\mathcal R$.
The long exact Hom sequences and the five lemma show that
$\mathcal R$ is closed under shifts, isomorphisms, and finite
triangles; the Hom exactness is the standard argument of
\citet[Lemma 13.4.2]{StacksHomTriangles}.

Every bounded scalar complex has a representative in $\mathcal R$.
This follows by induction through its finite Postnikov filtration.
For the step, use the truncation triangle
\[
 H_d(K)[d]\longrightarrow\tau_{\le d}K
 \longrightarrow\tau_{\le d-1}K
 \xrightarrow{c}H_d(K)[d+1].
\]
A representative of the lower truncation is already available.
The target of $c$ is a shifted scalar object, so the displayed Hom
comparison lifts $c$. Its shifted cone realizes $\tau_{\le d}K$
and belongs to $\mathcal R$. This lifts the full derived connecting
class and does not require a splitting of $K$ into its homology.
For connective $K$, the preceding finite desuspension puts its
representative in $\mathcal C$.

Finally let $Y\in\mathcal C$ have bounded $FY$. Choose $B\in\mathcal R$
with $F^{\mathrm{st}}B\simeq FY$. The comparison into $B$ lifts this
isomorphism to $Y\to B$ in $\mathcal T$. Conservativity makes it an
isomorphism, so $Y$ belongs to $\mathcal R$. Full faithfulness of
$\mathcal C\to\mathcal T$ proves the asserted comparison for every
source $X$. The finite realization just constructed proves essential
surjectivity onto $D^b(k)_{\ge0}$.

One may equivalently localize the full subcategory of $\M$ on objects
with bounded $F$-homology. Its localization is the full bounded
subcategory of $\mathcal C$: every weak denominator from a bounded
object has bounded target, and the fraction equality criterion uses
only a further such denominator and an acyclic factor. Thus both
roofs and their equality tests stay in that subcategory.
\end{proof}

\subsection{Sources of finite projective amplitude}

\begin{proof}[Proof of Corollary~\ref{cor-lin-finite-projective-sources}]
Use the finite triangulated stabilization $\mathcal T$ and its exact
comparison $F^{\mathrm{st}}$ from the proof of
Theorem~\ref{thm-lin-bounded-all-rings}. Let $\mathcal P$ consist of the
objects $A$ for which comparison from every shift of $A$ to every
object of $\mathcal T$ is bijective. The Hom exact sequences and
the five lemma show that $\mathcal P$ is closed under shifts,
isomorphisms and finite triangles.

For a projective $k$-module $P$, Proposition~\ref{prop-lin-suspended-sources}
puts $\kappa P$ in $\mathcal P$. Indeed, shift an arbitrary source
$\kappa P[n]$ and target $Y[-a]$ together until both lie in
$\mathcal C$, and apply that proposition.

Theorem~\ref{thm-lin-bounded-all-rings}, after finite shifts, identifies
the full subcategory $\mathcal T_b$ on objects with bounded scalar
homology with $D^b(k)$, by an exact equivalence. A bounded complex
of projective modules is obtained from its finitely many projective
stalks by its finite sequence of brutal truncation triangles.
Transport this construction through that equivalence. Its
representative belongs to $\mathcal P$. If $FX$ is such a complex,
then $X$ is isomorphic to this representative inside
$\mathcal T_b$, and hence also belongs to $\mathcal P$.
Full faithfulness of $\mathcal C\to\mathcal T$ gives the comparison.

For the stated sufficient condition, a module of finite projective
dimension belongs to the finite triangulated subcategory generated
by projective stalks, using a finite projective resolution and its
short exact sequences of syzygies. The finite Postnikov filtration
of $FX$ then puts $FX$ in this same subcategory. This finite construction
gives a bounded projective representative: derived maps between bounded
complexes of projectives are represented by chain maps, and their
finite cones are again bounded complexes of projectives. This is
the elementary projective-complex fact in
\citet[Lemmas 13.19.4 and 13.19.8]{Stacks}.
When $k$ has finite global dimension, every bounded scalar complex
satisfies the sufficient condition. Combine this source assertion
with the all-ring bounded-target theorem.
\end{proof}

\section{Infinite sums and a fullness criterion}\label{sec-lin-infinite}

This section first proves Theorem~\ref{thm-lin-essential-surjectivity} by
controlling tails of increasing connectivity, then reduces the general
question to fullness. Neither argument assumes that the derived scalar
functor preserves all coproducts.

\begin{lemma}\label{lem-lin-weighted-sums}
Let $k$ be a commutative ring, and suppose that the interval hypotheses
hold in a $k$-linear abelian category $\M$ with enough projectives
and countable coproducts. Assume that the tensor is right exact in
each variable and that $Q\otimes-$ preserves countable coproducts,
where $Q=\coker(\one\to J)$. Put $F(X)=\LL\varphi(X[0])$.
For every sequence $(Y_n)_{n\ge0}$ in $\M$, the canonical map
\begin{equation}\label{eq-lin-weighted-sums}
 \bigoplus_{n\ge0}F(Q^{\otimes n}\otimes Y_n)
   \longrightarrow F\!\left(\bigoplus_{n\ge0}
                         Q^{\otimes n}\otimes Y_n\right)
\end{equation}
is an isomorphism in $D_{\ge0}(k)$. If every $f_n:Y_n\to Z_n$
belongs to $W$, then
$\bigoplus_{n\ge0}(1_{Q^{\otimes n}}\otimes f_n)$ also belongs to $W$.
\end{lemma}

\begin{proof}
Right exactness of tensoring the sequence
$\one\xrightarrow\alpha J\to Q\to0$ with $X$, together with
the interval's monomorphism condition, gives the short exact sequence
\[
 0\longrightarrow X\longrightarrow J\otimes X
                   \longrightarrow Q\otimes X\longrightarrow0.
\]
Applying the derived functor and using $F(J\otimes X)=0$ gives
a natural isomorphism
\begin{equation}\label{eq-lin-Q-shift}
             F(Q\otimes X)\simeq F(X)[1].
\end{equation}
Iteration gives $F(Q^{\otimes r}\otimes X)\simeq F(X)[r]$.
In particular it has zero homology below degree $r$, since $F(X)$
is connective.

Set $X=\bigoplus_{n\ge0}Q^{\otimes n}\otimes Y_n$ and fix
$d\ge0$. Splitting the index set gives the finite direct-sum
decomposition
\[
 X=\left(\bigoplus_{n=0}^{d}Q^{\otimes n}\otimes Y_n\right)
              \oplus T_d,
 \qquad
 T_d=\bigoplus_{n>d}Q^{\otimes n}\otimes Y_n.
\]
Preservation of countable coproducts by $Q\otimes-$, iterated
$d+1$ times, identifies
\[
 T_d\simeq Q^{\otimes(d+1)}\otimes
       \left(\bigoplus_{n>d}Q^{\otimes(n-d-1)}\otimes Y_n\right).
\]
Equation~\eqref{eq-lin-Q-shift} therefore makes $F(T_d)$
$(d+1)$-connective. Additivity of $F$ now shows that the map from
the finite initial sum to $F(X)$ is an isomorphism on degree-$d$
homology. The terms with $n>d$ on the left of
\eqref{eq-lin-weighted-sums} also have zero degree-$d$ homology.
The canonical comparison is consequently an isomorphism on every
homology group, proving the first assertion.

For the final assertion, naturality of \eqref{eq-lin-Q-shift} shows
that each $F(Q^{\otimes n}\otimes f_n)$ is an isomorphism.
The comparison just proved, applied to its source and target
families, identifies the derived image of their coproduct with
the coproduct of these isomorphisms. It is therefore an isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-lin-essential-surjectivity}]
Apply Lemma~\ref{lem-lin-weighted-sums} with $Y_n=\kappa V_n$.
The scalar normalization and \eqref{eq-lin-Q-shift} identify its
left side with $\bigoplus_{n\ge0}V_n[n]$, proving the formula.

For completeness, let $C$ be a connective complex of vector
spaces. Write $Z_n=\ker(d:C_n\to C_{n-1})$ and
$B_n=\operatorname{im}(d:C_{n+1}\to C_n)$. Choose a complement
$H_n$ to $B_n$ in $Z_n$ and a complement $T_n$ to $Z_n$ in $C_n$.
The differential identifies $T_n$ with $B_{n-1}$, and all other
components of the differential vanish. Thus $C$ is the direct sum
of the zero-differential complex with terms $H_n$ and contractible
disks. Its image in the derived category is
$\bigoplus_{n\ge0}H_n(C)[n]$. Taking $V_n=H_n(C)$ in the
displayed construction proves essential surjectivity.
The induced localization functor has the same objects in its
essential image, so it is essentially surjective as well.
\end{proof}

\begin{corollary}\label{cor-lin-hereditary}
The conclusions of Theorems~\ref{thm-lin-bounded-targets} and
\ref{thm-lin-essential-surjectivity} remain valid with a commutative
hereditary ring in place of a field, retaining their other
hypotheses. In particular this includes $k=\mathbf Z$.
\end{corollary}

\begin{proof}
Here hereditary means that every submodule of a projective
$k$-module is projective. A bounded-below scalar complex has a
bounded-below projective representative $P_\bullet$. Its cycles
$Z_n$ and boundaries $B_n$ are projective. Splitting
$0\to Z_n\to P_n\to B_{n-1}\to0$ identifies $P_\bullet$
with the direct sum of the two-term complexes
$[B_n\hookrightarrow Z_n]$, placed in degrees $n+1,n$.
Each is a projective resolution of $H_n(P)$ shifted by $n$.
Thus in $D_{\ge0}(k)$ one has
$P\simeq\bigoplus_{n\ge0}H_n(P)[n]$; exactness of sums of
$k$-modules justifies the quasi-isomorphism. This is the familiar
hereditary splitting described by \citet[Section 1.6,
author manuscript pp.~7--8]{Krause}. His examples include
abelian groups.

The scalar-target lemma already holds over every commutative ring.
Replacing the field splitting in the bounded-target proof by the
splitting just established gives its conclusion over $k$.
The same replacement in the proof of essential surjectivity, using
Lemma~\ref{lem-lin-weighted-sums}, gives the second assertion.
\end{proof}

\subsection{A criterion using fullness alone}

Without the additional tensor hypotheses, there is a useful
conditional reduction of the whole comparison problem. The realization
step requires only countable coproducts in $\M$, not their
compatibility with $F$; faithfulness then follows by a finite argument.

\begin{proposition}\label{prop-lin-fullness-realization}
Assume the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, countable
coproducts in $\M$, and a commutative hereditary scalar ring $k$.
If $F:\mathcal C\to D_{\ge0}(k)$ is full, then it is essentially
surjective. More precisely, for each $K\in D_{\ge0}(k)$ there
is an object $X\in\M$ such that surjectivity of
\[
 \operatorname{End}_{\mathcal C}(X)
    \longrightarrow\operatorname{End}_{D(k)}(FX)
\]
alone implies that $K$ is isomorphic to $FZ$ for some $Z\in\M$.
This includes every field and $k=\mathbf Z$.
\end{proposition}

\begin{proof}
Put $V_n=H_nK$ and $U_n=V_n^{(\mathbb N)}$, and form the
ordinary coproduct
\[
 X=\bigoplus_{n\ge0}S^n\kappa U_n
 \qquad\text{in }\M.
\]
The inclusion of the $n$-th summand has an ordinary retraction:
use its identity on that summand and zero on every other summand.
After applying $H_nF$, this exhibits $U_n$ as a split summand of
$H_nFX$. Choose a complement $E_n$, so
$H_nFX=U_n\oplus E_n$. No assertion about all of $H_nFX$ being
computed by the coproduct is needed.

The hereditary decomposition used in
Corollary~\ref{cor-lin-hereditary} identifies $FX$ with
$\bigoplus_n(U_n\oplus E_n)[n]$ in $D(k)$. On each $U_n$
take the right shift of its countably many copies of $V_n$, and
on $E_n$ take the identity. These endomorphisms define an
endomorphism $u:FX\to FX$ which is injective on every homology
module and has cokernel $V_n$ in degree $n$. Its cofiber is
therefore isomorphic to $\bigoplus_nV_n[n]\simeq K$.

By the assumed surjectivity, lift $u$ to an endomorphism of $X$
in $\mathcal C$. Represent it by a finite left roof
$X\xrightarrow{g}Y\xleftarrow{s}X$, with $s\in W$.
The ordinary cone $C(g)$ constructed in
Proposition~\ref{prop-lin-suspended-sources} has scalar image the
cofiber of $Fg$. Since $Fg=(Fs)u$ and $Fs$ is an isomorphism,
that cofiber is isomorphic to the cofiber of $u$, hence to $K$.
Set $Z=C(g)$.
\end{proof}

\begin{proposition}\label{prop-lin-fullness-faithfulness}
Under the hypotheses of Lemma~\ref{lem-lin-scalar-targets}, over any
commutative scalar ring, fullness of
$F:\mathcal C\to D_{\ge0}(k)$ implies faithfulness.
Consequently, if $\M$ has countable coproducts and $k$ is
hereditary, $F$ is an equivalence if and only if it is full.
\end{proposition}

\begin{proof}
Let $h:X\to Y$ have zero image under $F$ and represent it by
$X\xrightarrow{u}E\xleftarrow{s}Y$, with $s\in W$.
Then $Fu=0$. Write $j:E\to C(u)$ for the ordinary cone map.
Its derived triangle splits, so there is a map
$v:F(SX)\to F(C(u))$ such that $(Fj,v)$ is an isomorphism.
Fullness lifts $v$ to $t:SX\to C(u)$ in $\mathcal C$.
Conservativity makes $(j,t):E\oplus SX\to C(u)$ an isomorphism,
so $j$ has a left inverse. The relation defining $C(u)$ makes
$ju$ factor through $IX$, which is zero in $\mathcal C$.
Thus $u=0$ and $h=0$. Additivity proves faithfulness.
The final assertion follows from
Proposition~\ref{prop-lin-fullness-realization}.
\end{proof}

\subsection{Fullness suffices over every coefficient ring}

\begin{proposition}\label{prop-lin-fullness-general}
Assume the hypotheses of Lemma~\ref{lem-lin-scalar-targets} and countable
coproducts in $\M$, over any commutative ring $k$. If
$F:\mathcal C\to D_{\ge0}(k)$ is full, it is essentially surjective.
Consequently it is an equivalence if and only if it is full.
\end{proposition}

\begin{proof}
For every family of modules $V_n$, $n\ge0$, the zero-differential
complex $\bigoplus_n V_n[n]$ represents both the coproduct and the
product of these stalks in $D(k)$, as in \citet[Remark 19.13.5]{StacksInjective}. Here is the product verification. Choose injective
resolutions $V_n[n]\to Q_n$. Each $Q_n$ is K-injective, meaning
that its Hom complex from an acyclic complex is acyclic. The Hom
complex into their product is the product of those Hom complexes,
so exactness of products of abelian groups makes that product
K-injective as well. Since products of modules are exact, the natural
map from the zero-differential stalk complex to $\prod_n Q_n$ is a
quasi-isomorphism. The product therefore represents the displayed
stalk complex. Exact sums of modules give the coproduct assertion.
This argument takes place wholly in $D(k)$.

Put $U_n=V_n^{(\mathbb N)}$ and form
$A=\bigoplus_n S^n\kappa U_n$ in $\M$. Its inclusions and projections
satisfy $p_ni_m=\delta_{nm}$. Applying $F$ and the scalar normalization,
the derived coproduct and product universal properties assemble them
into
\[
       T=\bigoplus_n U_n[n]\xrightarrow{i}FA
          \xrightarrow{p}T,\qquad pi=1_T.
\]
The identity is checked by every source inclusion and target
projection; no assertion about $F$ preserving an infinite operation
in $\M$ is involved. Thus $FA\simeq T\oplus E$ in $D(k)$.
On each $U_n$ take the right shift, whose kernel is zero and whose
cokernel is $V_n$. On $E$ take the identity. This endomorphism of
$FA$ has cofiber $\bigoplus_nV_n[n]$. Fullness lifts it to an
endomorphism of $A$ in $\mathcal C$. A finite left roof and the
ordinary interval cone realize its cofiber. Hence every
zero-differential connective scalar complex is realized, over any
coefficient ring.

Now represent an arbitrary $K\in D_{\ge0}(k)$ by a complex $P$
concentrated in nonnegative homological degrees. Set
$Z_n=\ker(d:P_n\to P_{n-1})$ and
$B_n=\operatorname{im}(d:P_{n+1}\to P_n)$, with $P_{-1}=0$.
Regard $Z=\bigoplus_nZ_n[n]$ and $B=\bigoplus_nB_n[n]$ as
zero-differential complexes. The cycle inclusions and the
quotient maps give a short exact sequence of complexes
\[
                 0\longrightarrow Z\longrightarrow P
                   \longrightarrow B[1]\longrightarrow0.
\]
The differential on the quotient is zero because every boundary
is a cycle. Its connecting morphism is $\delta:B[1]\to Z[1]$.
Set $g=-\delta[-1]:B\to Z$ in $D(k)$. Rotating the triangle
backwards gives $B\xrightarrow{g}Z\to P\to B[1]$, so the
cofiber of $g$ is $P\simeq K$.

Both $B$ and $Z$ have representatives in $\M$ by the first part.
Fullness lifts $g$ between those representatives. A finite left
roof and an ordinary interval cone therefore realize $K$.
The already proved implication from fullness to faithfulness
finishes the equivalence criterion.
\end{proof}

\subsection{Coproducts in the localization}

\begin{proposition}\label{prop-lin-intrinsic-coproducts}
Under all the hypotheses of Theorem~\ref{thm-lin-bounded-all-rings}, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $F:\mathcal C\to D_{\ge0}(k)$ is an equivalence;
\item $\mathcal C$ admits countable coproducts;
\item every countable family $(X_n)$ for which each $FX_n$ has a
bounded complex of projective modules as a representative admits a
coproduct in $\mathcal C$; the projective ranks may be arbitrary.
\end{enumerate}
Moreover, $F$ preserves every coproduct that exists in $\mathcal C$.
The coproducts in these assertions are characterized by their
universal property in the localization; they need not be the images
of coproducts in $\mathcal M$.
\end{proposition}

\begin{proof}
First let $A$ be a coproduct in $\mathcal C$ of a family $(X_i)$.
Choose an injective cogenerator $E$ of $k$-modules, for instance
$E=\Hom_{\mathbf Z}(k,\mathbf Q/\mathbf Z)$; see
\citet[Lemmas 15.56.6--8]{StacksCoproducts}. The natural comparison
$c:\bigoplus_i FX_i\to FA$ induces the isomorphisms
\begin{align*}
 \Hom_{D(k)}(FA,E[n])
 &\cong\Hom_{\mathcal C}(A,S^n\kappa E)\\
 &\cong\prod_i\Hom_{\mathcal C}(X_i,S^n\kappa E)\\
 &\cong\Hom_{D(k)}\!\left(\bigoplus_i FX_i,E[n]\right),
 \qquad n\ge0.
\end{align*}
Here the scalar-target comparison is used, and each displayed map
is precomposition with the coproduct inclusions. Injectivity gives
$\Hom_{D(k)}(K,E[n])\cong\Hom_k(H_nK,E)$ for a connective $K$.
Since $E$ cogenerates, $H_n(c)$ is an isomorphism for every $n$.
Thus $c$ is an isomorphism. This proves the final assertion without
assuming that any other coproducts exist.

Assume (iii). If $A=\coprod_n X_n$ for a family as in (iii),
the coproduct $B=\coprod_n SX_n$ also exists. The natural map
$B\to SA$ has derived image the standard isomorphism
$\bigoplus_n FX_n[1]\simeq(\bigoplus_n FX_n)[1]$.
Conservativity makes it an isomorphism in $\mathcal C$.
Consequently $SA$ is the coproduct of the $SX_n$.

Let $P_\bullet$ be a complex of projective $k$-modules concentrated in nonnegative degrees.
Its finite brutal truncations $P_{\le n}$ are bounded projective
complexes, with inclusions $P_{\le n}\to P_{\le n+1}$. By
Theorem~\ref{thm-lin-bounded-all-rings}, choose representatives
$X_n\in\mathcal C$. The bounded comparison lifts the transition
maps and their compositions uniquely. Form $A=\coprod_n X_n$ and
let $u:A\to A$ have restriction $\iota_n-\iota_{n+1}f_n$ to $X_n$.
Take a cone triangle
\[
              A\xrightarrow{u}A\longrightarrow Z\longrightarrow SA.
\]
The cone is an object of $\mathcal C$, by the finite cone construction.
After applying $F$, this is the mapping telescope triangle of the
$P_{\le n}$. Hence $FZ\simeq P_\bullet$. Explicitly, the termwise
sequence
\[
 0\longrightarrow\bigoplus_n P_{\le n}
 \xrightarrow{1-\mathrm{shift}}\bigoplus_n P_{\le n}
 \longrightarrow P_\bullet\longrightarrow0
\]
is exact, and its cone represents $P_\bullet$; this is also
\citet[Lemmas 13.33.5--7]{StacksCoproducts}. Every connective scalar
complex has such a projective representative, so $F$ is essentially
surjective.

For every $Y\in\mathcal C$, Corollary~\ref{cor-lin-finite-projective-sources}
and the coproduct universal property give comparison isomorphisms
for the sources $A$ and $SA$: they are the products of the
comparison isomorphisms for $X_n$ and $SX_n$, respectively.
Apply the two contravariant Hom exact sequences to the telescope
triangle and its image under $F$. In the five-term segment
\[
 \Hom(SA,Y)\longrightarrow\Hom(SA,Y)
 \longrightarrow\Hom(Z,Y)\longrightarrow\Hom(A,Y)
 \longrightarrow\Hom(A,Y),
\]
all four outer comparison maps are isomorphisms. The five lemma
gives the comparison isomorphism for $\Hom(Z,Y)$. This argument
retains the kernel and cokernel terms of the telescope sequence;
it does not discard a possible derived inverse-limit term.

Finally, given any $X\in\mathcal C$, apply the construction to a
projective representative of $FX$. The just proved comparison
from its telescope $Z$ to $X$ lifts the isomorphism $FZ\simeq FX$.
Conservativity makes $Z\to X$ an isomorphism. Thus comparison is
bijective for every source and target. Together with essential
surjectivity this proves (i). The implications (i)$\Rightarrow$(ii)
and (ii)$\Rightarrow$(iii) are immediate.
\end{proof}

\subsection{A dual criterion using products in the localization}

\begin{proposition}\label{prop-lin-intrinsic-products}
Under all the hypotheses of Theorem~\ref{thm-lin-bounded-all-rings},
the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $F:\mathcal C\to D_{\ge0}(k)$ is an equivalence;
\item $\mathcal C$ admits countable products;
\item every countable family $(Y_n)$ for which each $FY_n$ has bounded
homology admits a product in $\mathcal C$.
\end{enumerate}
There need be no common bound on the homology degrees in (iii).
Moreover, $F$ preserves every set-indexed product that exists in
$\mathcal C$. No assertion is made that products formed in $\mathcal M$
have this universal property after localization.
\end{proposition}

\begin{proof}
We use the established finite triangulated stabilization
$\mathcal C\subset\mathcal T$, the conservative exact extension
$F^{\mathrm{st}}:\mathcal T\to D(k)$, and the identification of
$\mathcal C$ with the objects of $\mathcal T$ having connective scalar
image. We also use comparison from $S^n\kappa k$ to every target and
comparison from every source into a bounded-homology target.
These are finite results; no infinite limit in $\mathcal T$ is assumed.

Products of connective scalar complexes are computed termwise and have
product homology, because products of modules are exact. For the
universal property within $D_{\ge0}(k)$, one can represent a test source
by a projective complex concentrated in nonnegative degrees. Its Hom
complex into a product is the product of its Hom complexes into the
factors, and exactness of products of abelian groups commutes with
zeroth homology. This verifies the universal property, without finite
rank assumptions on the projective terms. The countable form in the
whole derived category is also \citet[Lemma~13.34.2]{StacksProducts}.

Suppose $A=\prod_iY_i$ exists in $\mathcal C$, and let
$c:FA\to\prod_iFY_i$ be the scalar comparison induced by its projections.
For every $n\ge0$, naturality and the product universal property give
\begin{align*}
 H_n(FA)&\cong\operatorname{Hom}_{\mathcal C}(S^n\kappa k,A)\\
 &\cong\prod_i\operatorname{Hom}_{\mathcal C}(S^n\kappa k,Y_i)\\
 &\cong\prod_iH_n(FY_i).
\end{align*}
This is $H_n(c)$, not merely an abstract isomorphism. Hence $c$ is an
isomorphism. The argument applies to every set-indexed product that
exists, proving the final assertion.

Assume (iii). Let $K\in D_{\ge0}(k)$ and choose a complex $P$ concentrated
in nonnegative homological degrees representing it. Put
$K_n=\tau_{\le n}P$, using the good homological truncation: its degree
$n$ term is $P_n/\operatorname{im}d_{n+1}$, its lower terms are those
of $P$, and its terms above $n$ are zero. There are chain maps
$r_n:K_{n+1}\to K_n$. They are surjective in every degree, and in each
fixed degree the inverse system is eventually constant with value the
corresponding term of $P$.

By the bounded equivalence, choose $Y_n\in\mathcal C$ and specified
isomorphisms $FY_n\simeq K_n$. The bounded-target comparison lifts
$r_n$ uniquely to $t_n:Y_{n+1}\to Y_n$. Condition (iii) supplies
$A=\prod_{n\ge0}Y_n$. Define $v:A\to A$ by its components
\[
             \operatorname{pr}_n v
              =\operatorname{pr}_n-t_n\operatorname{pr}_{n+1}.
\]
Take a fiber triangle in the finite stabilization,
\[
                  L\longrightarrow A\xrightarrow{v}A
                    \longrightarrow L[1].
\]
Preservation of the existing product and exactness of $F^{\mathrm{st}}$
identify its scalar image with the fiber triangle of $1-\mathrm{shift}$
on $\prod_nK_n$.

Here that scalar fiber is $P$, as follows directly at the chain level.
The sequence
\[
 0\longrightarrow P\longrightarrow\prod_nK_n
   \xrightarrow{1-\mathrm{shift}}\prod_nK_n\longrightarrow0
\]
is exact in every degree. Its kernel is the inverse limit, which is
$P$ by eventual degreewise constancy. Surjectivity follows recursively:
given $(z_n)$, choose $x_0=0$ and then choose $x_{n+1}$ with
$r_nx_{n+1}=x_n-z_n$, possible since each $r_n$ is surjective in that
degree. Thus the mapping fiber is quasi-isomorphic to $P$.
Consequently $F^{\mathrm{st}}L\simeq K$. The image is connective, so
$L$ is isomorphic in $\mathcal T$ to an object of $\mathcal C$.
Fix such a representative. This proves essential-image existence for
all $K$, without yet claiming comparison of arbitrary morphisms.

For any $X\in\mathcal C$, the product universal property and the
bounded-target comparison identify the actual comparison map
\[
 \operatorname{Hom}_{\mathcal T}(X,A)
       \longrightarrow\operatorname{Hom}_{D(k)}(FX,FA)
\]
as an isomorphism. The same is true for target $A[-1]$, since
\[
 \operatorname{Hom}_{\mathcal T}(X,A[-1])
   =\operatorname{Hom}_{\mathcal T}(SX,A)
   =\operatorname{Hom}_{\mathcal C}(SX,A),
\]
and the preceding product argument applies to the connective source
$SX$. Under $F^{\mathrm{st}}$, this is exactly the comparison with
$\operatorname{Hom}_{D(k)}(FX,FA[-1])$.

Apply the covariant Hom sequences to the fiber triangle and its
scalar image. The five consecutive terms are
\[
 \operatorname{Hom}(X,A[-1])\longrightarrow
 \operatorname{Hom}(X,A[-1])\longrightarrow
 \operatorname{Hom}(X,L)\longrightarrow
 \operatorname{Hom}(X,A)\longrightarrow
 \operatorname{Hom}(X,A).
\]
All four outer comparison maps are isomorphisms, so the five lemma
gives comparison into $L$ from every $X$. In particular the argument
retains the cokernel term of the inverse-limit exact sequence; it
has not replaced Hom into the fiber by an ordinary inverse limit.

Finally, for any $Y\in\mathcal C$, apply the construction to $K=FY$.
The comparison into its model $L$ lifts a scalar isomorphism
$FY\to FL$ to $Y\to L$. Conservativity makes this an isomorphism
in $\mathcal C$. Transporting the already proved comparison into $L$
therefore gives comparison into $Y$ from every source. Thus $F$ is
fully faithful and essentially surjective, proving (i).
The implications (i)$\Rightarrow$(ii)$\Rightarrow$(iii) are immediate.
\end{proof}

\section{Contractible embeddings and exact sums}\label{sec-lin-positive}

This section proves Theorems~\ref{thm-lin-positive} and \ref{thm-lin-test}
and Corollaries~\ref{cor-lin-literal} and \ref{cor-lin-groups}.
The scalar and interval hypotheses and
\eqref{eq-lin-scalar-normalization} are assumed, except in the proofs of the
corollaries. Since $\M$ has enough
projectives, products in $\M$ are exact: a family of epimorphisms
$X_i\to Y_i$ induces an epimorphism of the products, because a
projective object mapping onto $\prod_iY_i$ lifts to $\prod_iX_i$.

\subsection{Contractible objects}

\begin{lemma}\label{lem-lin-contractible}
Contractible objects are acyclic. Direct summands, finite sums and
arbitrary products of contractible objects are contractible. Injective
objects are contractible. If $\alpha\otimes1_J$ is a split monomorphism,
then $J\otimes X$ is contractible for every $X$.
\end{lemma}

\begin{proof}
Write $IX=J\otimes X$ and $\alpha_X=\alpha\otimes1_X$, as in
Section~\ref{sec-lin-finite}; $I$ is an additive functor and $\alpha_X$ is
natural. If $r\alpha_A=1_A$, then $F(A)$ is a direct summand of
$F(IA)=0$. For a family $r_i:IA_i\to A_i$ with $r_i\alpha_{A_i}=1$ and
$A=\prod_iA_i$, let $r:IA\to A$ have the components
$r_i\circ I(\operatorname{pr}_i)$. Then
\[
 \operatorname{pr}_i\,r\,\alpha_A=r_i\,I(\operatorname{pr}_i)\,\alpha_A
 =r_i\,\alpha_{A_i}\operatorname{pr}_i=\operatorname{pr}_i,
\]
so $r\alpha_A=1_A$. Finite sums are finite products, and if $A'$ is a
direct summand of $A$, with $\iota:A'\to A$ and $\rho:A\to A'$, then
$\rho\,r\,I(\iota)\,\alpha_{A'}=\rho\,r\,\alpha_A\,\iota=1$. If $A$ is
injective, the identity of $A$ extends along the monomorphism
$\alpha_A$. Finally, if $\mu(\alpha\otimes1_J)=1_J$, then
$\mu\otimes1_X$ is, up to the associativity constraint, a left inverse of
$\alpha_{J\otimes X}=\alpha\otimes1_J\otimes1_X$.
\end{proof}

The lemma gives the last part of Theorem~\ref{thm-lin-positive}: the class of contractible
objects is as in condition (ii) in case (a), because $X$ embeds in
$J\otimes X$, and in case (b). In case (c) the class of all
acyclic objects is, again because $X$ embeds in $J\otimes X$.

\subsection{The derived scalar adjunction}

Let $D_{\ge0}(\M)$ be the localization of $\Ch_{\ge0}(\M)$ at the
quasi-isomorphisms, or the category of connective complexes of
projective objects up to homotopy. The functor $\LL\varphi$ extends to
$D_{\ge0}(\M)\to D_{\ge0}(k)$ by applying $\varphi$ to a complex of
projectives, and it takes distinguished triangles to distinguished
triangles. We write $\M\subset D_{\ge0}(\M)$ for the complexes in degree
zero; for $X,Y\in\M$ one has $\Hom_{D(\M)}(X,Y)=\Hom_\M(X,Y)$.

\begin{lemma}\label{lem-lin-derived-counit}
The functor $\LL\varphi:D_{\ge0}(\M)\to D_{\ge0}(k)$ is left adjoint to
$\kappa$, applied to complexes term by term, and the counit
$\LL\varphi(\kappa K)\to K$ is invertible. If the terms of
$C\in\Ch_{\ge0}(\M)$ are acyclic objects, then $\LL\varphi(C)=0$.
\end{lemma}

\begin{proof}
For a connective complex $P$ of projectives and $K\in\Ch_{\ge0}(k)$, the
adjunction $\varphi\dashv\kappa$ identifies chain maps and homotopies
$P\to\kappa K$ with those $\varphi P\to K$, and $\varphi P$ consists of
projective modules because $\kappa$ is exact; the exact functor $\kappa$
preserves quasi-isomorphisms. This is the adjunction. If the
terms of $C\in\Ch_{\ge0}(\M)$ satisfy $L_i\varphi(C_n)=0$ for $i>0$, then $\LL\varphi(C)$
is represented by $\varphi(C)$: apply $\varphi$ to a first-quadrant
double complex of projectives resolving $C$ and compare the two
filtrations, which are finite in each total degree. For acyclic terms this gives
$\LL\varphi(C)=0$. For $C=\kappa K$ the hypothesis is
\eqref{eq-lin-scalar-normalization}, and
$\varphi\kappa K=K$ by the counit.
\end{proof}

\subsection{Complexes with terms in \texorpdfstring{$\mathcal K$}{K}}

In the next two statements $\mathcal K$ is a class of objects of $\M$,
containing zero and closed under countable products, such that every
object of $\M$ embeds in an object of $\mathcal K$. For the first, acyclicity plays no role.

\begin{proposition}\label{prop-lin-coresolution}
Every $C\in\Ch_{\ge0}(\M)$ is isomorphic in $D(\M)$ to a complex $T$,
possibly unbounded in both directions, with $T_n\in\mathcal K$ for all
$n$.
\end{proposition}

\begin{proof}
Recall that every complex $G$ with $G_n=0$ for $n>N$ has a
quasi-isomorphism $G\to G'$ with $G'_n\in\mathcal K$ for all $n$ and $G'_n=0$ for
$n>N$ \citep[Lemma 13.15.5, tag 05T6]{StacksAcyclics}; it needs
only that every object embeds in an object of $\mathcal K$ and
that $0\in\mathcal K$. Let $\tau_{\le d}C$ be the truncation with terms
$C_d/\operatorname{im}(C_{d+1})$ in degree $d$ and $C_n$ in degrees
$n<d$. We construct complexes $T^{(d)}$ with terms in $\mathcal K$ and
zero in degrees $>d$, isomorphisms
$\theta_d:\tau_{\le d}C\simeq T^{(d)}$ in $D(\M)$, and degreewise split
epimorphisms $T^{(d+1)}\to T^{(d)}$ with kernels having terms in
$\mathcal K$, compatible with the $\theta_d$ and
the truncation maps. Let $T^{(0)}$ be obtained from $H_0(C)[0]$ by the
fact recalled above. Given $T^{(d)}$, write $H=H_{d+1}(C)$. The triangle
\[
 H[d+1]\longrightarrow\tau_{\le d+1}C\longrightarrow\tau_{\le d}C
 \longrightarrow H[d+2]
\]
and $\theta_d$ give a morphism $T^{(d)}\to H[d+2]$ in $D(\M)$. It is
represented by chain maps $T^{(d)}\xrightarrow{u}G\xleftarrow{s}H[d+2]$
with $s$ a quasi-isomorphism. Replacing $G$ by its quotient complex
$\tau_{\le d+2}G$, which is quasi-isomorphic to it since
$H_n(G)=0$ for $n\ne d+2$, we may assume $G_n=0$ for $n>d+2$. Choose a
quasi-isomorphism $G\to G'$ with terms in $\mathcal K$, zero in degrees
$>d+2$, and let $v:T^{(d)}\to G'$ be the composite with $u$. Put
$T^{(d+1)}=\operatorname{cone}(v)[-1]$, so
\[
 T^{(d+1)}_n=T^{(d)}_n\oplus G'_{n+1}.
\]
It has terms in $\mathcal K$, vanishes in degrees $>d+1$, and projects
onto $T^{(d)}$, degreewise split, with kernel $G'[-1]$. Comparing the two triangles gives
$\theta_{d+1}$.

Let $T=\lim_dT^{(d)}$. Its term in degree $n$ is the product of $T^{(0)}_n$ and
of the terms $G'_{n+1}$ of all stages, a countable product of objects of $\mathcal K$.
The tower is degreewise split, so
\[
 0\longrightarrow T\longrightarrow\prod_dT^{(d)}
 \xrightarrow{\ 1-\mathrm{shift}\ }\prod_dT^{(d)}\longrightarrow0
\]
is exact. Products in $D(\M)$ of countably many complexes are computed term by term,
products in $\M$ being exact \citep[Lemma 13.34.2]{StacksProducts}. Put $A=\prod_dT^{(d)}$ and $u=1-\mathrm{shift}$.
The compatible morphisms $f_d:C\to\tau_{\le d}C\simeq T^{(d)}$
define $f:C\to A$ in $D(\M)$ with $uf=0$.
Applying $\Hom_{D(\M)}(C,-)$ to the triangle
$T\to A\xrightarrow{u}A\to T[1]$ gives a morphism
$g:C\to T$ whose composites with $T\to T^{(d)}$ are the $f_d$.
This uses compatibility in the derived category and does not require
compatible choices of chain-map representatives. For fixed $n$, the objects
$H_n(T^{(d)})$ are $H_n(C)$ for $d\ge n\ge 0$, with identities as transition
maps, and zero for $d<n$ or $n<0$. For a tower with $M_d=M$ and identity
transition maps for $d\ge n$, the map $1-\mathrm{shift}$ on $\prod_dM_d$ has
kernel $M$ and is a split epimorphism: the equations $x_d-x_{d+1}=y_d$, $d\ge n$, are solved
by $x_n=0$, $x_{d+1}=x_d-y_d$, a finite formula in each coordinate. So
the homology sequence shows that $H_n(g)$ is an isomorphism for every
$n$.
\end{proof}

\begin{proposition}\label{prop-lin-realization}
Suppose in addition that the objects of $\mathcal K$ are acyclic. For
every $C\in D_{\ge0}(\M)$ there are an object $R\in\M$ and a morphism
$R\to C$ in $D_{\ge0}(\M)$ that $\LL\varphi$ inverts.
\end{proposition}

\begin{proof}
Let $T$ be as in Proposition~\ref{prop-lin-coresolution}. Since
$H_n(T)=0$ for $n<0$, the complex $C$ is isomorphic in $D_{\ge0}(\M)$ to
\[
 \tau_{\ge0}T=(\cdots\to T_2\to T_1\to R),\qquad
 R=\ker(T_0\to T_{-1}).
\]
The inclusion of the subcomplex $R$, in degree zero, has the quotient
$(\cdots\to T_2\to T_1\to0)$, a connective complex with acyclic terms.
By Lemma~\ref{lem-lin-derived-counit}, $\LL\varphi$ of the quotient is zero, so
$\LL\varphi$ inverts $R\to\tau_{\ge0}T\simeq C$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm-lin-positive} under (ii)}

\emph{Essential surjectivity.} For $K\in D_{\ge0}(k)$ apply
Proposition~\ref{prop-lin-realization} to $C=\kappa K$. With
Lemma~\ref{lem-lin-derived-counit},
$F(R)\simeq\LL\varphi(\kappa K)\simeq K$.

\emph{Fullness.} Let $X,Y\in\M$ and $f:FX\to FY$. The unit
$\eta_Y:Y\to\kappa\varphi Y$ of the underived adjunction is made
invertible by $\varphi$. By Proposition~\ref{prop-lin-desuspension} it
factors as a weak monomorphism $Y\to Y'$ followed by an epimorphism
$e:Y'\to\kappa\varphi Y$. As $\varphi(e)$ is invertible, $e$ is
$\eta_{Y'}$ followed by an isomorphism. Replacing $Y$ by
$Y'$, we may assume that $\eta_Y$ is an epimorphism. Let $u_Y:Y\to\kappa FY$ be the unit of the
derived adjunction, where $\kappa FY$ is the complex $\kappa\varphi
P_\bullet$ for a projective resolution $P_\bullet\to Y$. Then
$H_0(u_Y)=\eta_Y$, and $\LL\varphi(u_Y)$ is invertible, being inverse to
the counit at $FY$. Let
\[
 N\longrightarrow Y\xrightarrow{u_Y}\kappa FY\longrightarrow N[1]
\]
be a distinguished triangle. Its homology sequence shows $H_n(N)=0$ for
$n<0$, because $\eta_Y$ is an epimorphism, so $N\in D_{\ge0}(\M)$, and
$\LL\varphi(N)=0$. Put $g=\kappa(f)\,u_X:X\to\kappa FY$ and choose a
distinguished triangle
\[
 N\longrightarrow E\xrightarrow{\ p\ }X\longrightarrow N[1]
\]
on the composite of $g$ with $\kappa FY\to N[1]$. Then
$E\in D_{\ge0}(\M)$, the functor $\LL\varphi$ inverts $p$, and since the
composite of $gp$ with $\kappa FY\to N[1]$ is zero, there is
$q:E\to Y$ with $u_Yq=gp$. By
Proposition~\ref{prop-lin-realization} there is $r:R\to E$, with $R\in\M$,
inverted by $\LL\varphi$. The morphisms $a=pr:R\to X$ and
$b=qr:R\to Y$ are morphisms of $\M$, and $a\in W$. From $u_Yb=ga$ and
the triangle identity
$\epsilon_{FY}\LL\varphi(u_Y)=1$, and likewise for $X$,
\[
 F(b)=\epsilon_{FY}\,\LL\varphi(u_Yb)
 =\epsilon_{FY}\,\LL\varphi(\kappa(f))\,\LL\varphi(u_X)\,F(a)
 =f\,\epsilon_{FX}\,\LL\varphi(u_X)\,F(a)=f\,F(a).
\]
So $f$ is the image of $ba^{-1}\in\Hom_{\mathcal C}(X,Y)$.

\emph{Faithfulness} follows from fullness by
Proposition~\ref{prop-lin-fullness-faithfulness}. \qed

\subsection{Proof of Theorem~\ref{thm-lin-positive} under (i)}

Let countable coproducts in $\M$ be exact. A countable coproduct of
projective resolutions is a projective resolution of the coproduct, and
$\varphi$ preserves coproducts; so $F$ preserves countable coproducts, countable
coproducts of acyclic objects are acyclic, and
a countable coproduct of weak monomorphisms is a weak monomorphism. By
Proposition~\ref{prop-lin-intrinsic-coproducts} it is enough to show that
for a sequence $(X_n)$ of objects of $\M$ the coproduct
$A=\bigoplus_nX_n$ in $\M$, with inclusions $\iota_n$, is a coproduct in
$\mathcal C$.

Let $a_n:X_n\to Y$ be morphisms of $\mathcal C$, and represent them by
roofs $X_n\xrightarrow{u_n}E_n\xleftarrow{s_n}Y$ with weak monomorphisms
$s_n$. Let $s:Y\to E$ be the pushout of
$\bigoplus_ns_n:\bigoplus_nY\to\bigoplus_nE_n$ along the codiagonal
$\bigoplus_nY\to Y$. It is a monomorphism with cokernel
$\bigoplus_nE_n/Y$, hence a weak monomorphism, and with
$z_n:E_n\to E$ one has $z_ns_n=s$. The morphism $s^{-1}(z_nu_n)_n:A\to Y$
of $\mathcal C$ restricts to the $a_n$.

For uniqueness, let $h:A\to Y$ be a morphism of $\mathcal C$ with
$h\iota_n=0$ for all $n$, and write $h=s^{-1}u$ with $u:A\to E$ in $\M$ and $s$ a
weak monomorphism. By the criterion in the proof of
Proposition~\ref{prop-lin-suspension-faithful}, for each $n$ there is a
weak monomorphism $j_n:E\to Z_n$ such that $j_nu\iota_n=v_nw_n$ with
$w_n:X_n\to A_n$, $v_n:A_n\to Z_n$ and $A_n$ acyclic. As before, the $j_n$ have a common
weak monomorphism $j:E\to Z$ with $z_n:Z_n\to Z$ and $z_nj_n=j$. Then
$ju$ is the composite of $\bigoplus_nw_n:A\to\bigoplus_nA_n$ and of the
map $\bigoplus_nA_n\to Z$ with components $z_nv_n$. Since
$\bigoplus_nA_n$ is acyclic, $ju=0$ in $\mathcal C$, so $u=0$ and
$h=0$. \qed

\subsection{Proof of Corollary~\ref{cor-lin-literal}}

Let all small coproducts in $\M$ be exact and let
\eqref{eq-lin-unit-normalization} hold. As in the previous proof $F$ preserves
small coproducts. The functor $\kappa$ preserves them, being left
adjoint to $\psi$, so the counit $F(\kappa V)\to V[0]$ is invertible for
every free module $V$. For arbitrary $V$ let $L_\bullet\to V$ be a resolution by free
modules. Since $\kappa$ is exact, $\kappa L_\bullet\to\kappa V$ is a resolution, by
objects with $L_i\varphi(\kappa L_n)=0$ for $i>0$ and
$\varphi\kappa L_n=L_n$. So $F(\kappa V)$ is represented by
$\varphi\kappa L_\bullet=L_\bullet$, and
\eqref{eq-lin-scalar-normalization} holds. Theorem~\ref{thm-lin-positive}(i)
applies. In a Grothendieck category coproducts are exact, and a category of
$k$-linear presheaves on a small $k$-linear category is a Grothendieck category with enough
projectives. \qed

\subsection{The embedding functor}\label{sec-lin-embedding}

\begin{proposition}\label{prop-lin-additive-embedding}
Let $\M$ be a complete and cocomplete
$k$-linear abelian category with enough projectives. Let $\kappa$ be exact with adjoints
$\varphi\dashv\kappa\dashv\psi$, and assume
\eqref{eq-lin-scalar-normalization}. Suppose that
\begin{equation}\label{eq-lin-embedding}
 I:\M\to\M\ \text{is additive},\quad \alpha_X:X\to IX\ \text{is a natural
 monomorphism},\quad F(IX)=0\ \text{for all }X.
\end{equation}
Then Theorem~\ref{thm-lin-bounded-all-rings},
Corollary~\ref{cor-lin-finite-projective-sources},
Propositions~\ref{prop-lin-fullness-realization}--\ref{prop-lin-intrinsic-products},
and the equivalence conclusion of Theorem~\ref{thm-lin-positive},
each under its respective additional hypotheses, hold with this $I$
in place of $J\otimes-$. In particular the positive equivalence
requires condition (i) or (ii) of that theorem.
Contractible means that
$\alpha_X$ splits. No tensor product is required.
Moreover, if $\kappa$ is the copower functor of an object $\one$,
unit normalization and exactness of all small coproducts imply scalar
normalization and the same equivalence.
\end{proposition}

\begin{proof}
The constructions of Section~\ref{sec-lin-finite} use $I$ only to
embed objects naturally into acyclic ones, to form their cokernels,
and to form the pushouts defining boundaries. Additivity gives their
compatibility with sums and differences of arrows. The proofs of
Propositions~\ref{prop-lin-fullness-realization}--\ref{prop-lin-intrinsic-products}
then use only those boundaries, finite triangles, and their stated
products or coproducts. The proof of
Lemma~\ref{lem-lin-contractible} through the injective-object assertion
uses only naturality of $\alpha$, and all subsequent arguments proving
Theorem~\ref{thm-lin-positive} use those same properties.
Thus those proofs apply to the displayed hypotheses verbatim.
The free-module resolution in the proof of
Corollary~\ref{cor-lin-literal} uses only the copower identification and
exact sums, so it proves the final assertion as well.
\end{proof}

\subsection{Proof of Theorem~\ref{thm-lin-test}}

Let $\M=\operatorname{Fun}(A^{\mathrm{op}},\operatorname{Mod}k)$, a
Grothendieck category in which the presheaves $k[h_a]$, with $h_a$ the presheaf of sets
represented by $a$, are projective generators. Let $\kappa$ be the constant
presheaf functor, $\varphi=\operatorname{colim}_{A^{\mathrm{op}}}$ and
$\psi=\lim_{A^{\mathrm{op}}}$; $\kappa$ is exact, it is the copower functor of the
constant presheaf $\one=\kappa k$, and $\LL\varphi$ is
homology. For a presheaf of sets $Y$ the bar resolution of $k[Y]$, whose
term in degree $n$ is the sum of the $k[h_{a_0}]$ over the chains
$a_0\to\cdots\to a_n$ with an element of $Y(a_n)$, is a projective resolution, and its
colimit is the complex of chains of the nerve of $A/Y$. So $F(k[Y])$ is the
$k$-homology of that nerve. For $Y$ the final presheaf this is
\eqref{eq-lin-unit-normalization}, by the hypothesis on $A$. It remains to
find $I$ as in \eqref{eq-lin-embedding}.

\emph{Case (a).} Let $D_a$ be $A/a$ with a new initial object $*$, so there are no arrows
from $A/a$ to $*$. Let $b$ be an object of $A$. For a functor
$A/b\to D_a$ the objects of $A/b$ not sent to $*$ form a cosieve $S$: with
$x\to y$ and $x\in S$ also $y\in S$. If $S$ is not empty, it contains the
final object $1_b$ of $A/b$, the functor is determined by its restriction
$S\to A/a$, and every functor $S\to A/a$ occurs. Such a functor is a functor
$G:S\to A$ with a cocone to $a$, and since $1_b$ is final in $S$ the
cocone is given by an arbitrary arrow $G(1_b)\to a$. Hence
\begin{equation}\label{eq-lin-cosieves}
 i_A^*(D_a)(b)=\{*\}\sqcup\coprod_{(S,G)}A(G(1_b),a),
\end{equation}
the coproduct over the nonempty cosieves $S$ of $A/b$ and the functors
$G:S\to A$, naturally in $a$. For a presheaf $X$ of $k$-modules put
\[
 (IX)(b)=\bigoplus_{(S,G)}X(G(1_b)).
\]
For $g:b'\to b$, let $S'=\{x\in A/b':gx\in S\}$ and $G'(x)=G(gx)$. The
restriction $(IX)(b)\to(IX)(b')$ is zero on the summand $(S,G)$ if
$g\notin S$, which means that $S'$ is empty; if $g\in S$, it maps this summand to the summand
$(S',G')$ by $X(G(1_b))\to X(G(g))$, the map given by the arrow $G(g)\to G(1_b)$. This
is a functor of $b$, because $S$ is a cosieve: if $gg'\in S$, then $g\in S$.
The functor $I$ is exact and preserves all colimits, being at each $b$ a
sum of evaluations. The summand with $S=A/b$ and $G$ the forgetful functor
is $X(b)$; its inclusion is a natural monomorphism $\alpha_X:X\to IX$. By
\eqref{eq-lin-cosieves},
\[
 I(k[h_a])=k[i_A^*(D_a)]/k[*],
\]
where $k[*]$ is the constant presheaf $k$, a direct summand of
$k[i_A^*(D_a)]$ by the augmentation. Its homology is $k$ by the hypothesis on $A$, and that of $k[i_A^*(D_a)]$
is $k$ by (a), so $F(I(k[h_a]))=0$. Every $X$ has a resolution by sums of
presheaves $k[h_a]$. Applying $I$ gives a resolution of $IX$ with acyclic
terms, and $F(IX)=0$ by the last statement of Lemma~\ref{lem-lin-derived-counit}, whose
proof does not use \eqref{eq-lin-scalar-normalization}.

\emph{Case (b).} Let $J$ be the kernel of $k[I]\to\one$ and $\alpha=e_1-e_0:\one\to J$. At
$a$ the module $J(a)$ is free on the elements $x-e_0(a)$,
$x\in I(a)$, $x\ne e_0(a)$, and $\alpha(a)$ maps $1$ to the one with
$x=e_1(a)$. So for the pointwise tensor product $\alpha\otimes1_X$ is a split monomorphism at each object, and
$J\otimes-$ is exact. The sequence
\[
 0\longrightarrow J\otimes k[h_a]\longrightarrow k[I\times h_a]
 \longrightarrow k[h_a]\longrightarrow0
\]
splits by $e_0$. The homology of the second term is $k$ by (b), that of the third is
$k$ because $A/a$ has a final object, and the map between them is an isomorphism, since a point
of the nerve of $A/(I\times a)$ maps to a point. Hence $F(J\otimes k[h_a])=0$, and
$F(J\otimes X)=0$ for all $X$ as in case (a). So the functor $J\otimes-$ satisfies \eqref{eq-lin-embedding}.

\emph{Case (c).} Put $(IX)(b)=\prod_a\operatorname{Map}(A(a,b),X(a))$, with
the restriction maps given by composition, and let $\alpha_X$ send $x\in X(b)$
to the family of the maps $f\mapsto X(f)(x)$, $f\in A(a,b)$. This is
natural, and injective by the component $a=b$, $f=1_b$. The functor $I$ is additive,
and $F(IX)=0$ by (c).

\emph{Weak test categories.} Let $A$ be a weak test category. The counits
$A/i_A^*(C)\to C$ are weak homotopy equivalences. For $C$ a point this says that the nerve of $A$ is
weakly contractible, since $i_A^*$ of a point is the final presheaf. For $C=D_a$ it says that the nerve of $A/i_A^*(D_a)$ is
weakly contractible, since $D_a$ has an initial object. So (a) holds for every $k$. \qed

\subsection{Proof of Corollary~\ref{cor-lin-groups}}

Right $k[G]$-modules are the presheaves of $k$-modules on the category
with one object and the arrows $G$, and its nerve has the $k$-homology of a point. We verify
condition (c) of Theorem~\ref{thm-lin-test}: $H_n(G;E)=0$ for all $n\ge0$,
where $E=\operatorname{Map}(G,V)$ with $(fg)(h)=f(gh)$ and $V$ is any
$k$-module. Homology is computed by the bar complex $E\otimes k[G^\bullet]$.

Let $z$ be a cycle in $E\otimes k[G^n]$. It is in $E\otimes k[K^n]$ for a finitely
generated subgroup $K$; let $t$ be as in the hypothesis. The subgroup
generated by $K$ and $t$ is $K\times\langle t\rangle$, and $t$ has infinite order. The left
$K\times\langle t\rangle$-set $G$ is a disjoint union of copies of
$K\times\langle t\rangle$, so that $E$, as a module over this subgroup, is
$\operatorname{Map}(K\times\mathbf Z,V')$ with $V'$ a product of copies of $V$, and
\[
 (ft)(\kappa,m)=f(\kappa,m+1),\qquad
 (f\lambda)(\kappa,m)=f(\lambda\kappa,m)\quad(\lambda\in K).
\]
The map $f\mapsto f-ft$ has the section $s$ determined by
\[
 (sf)(\kappa,0)=0,\qquad
 (sf)(\kappa,m+1)=(sf)(\kappa,m)-f(\kappa,m)\quad(m\in\mathbf Z),
\]
which commutes with the action of $K$. Applied to the coefficients, $s$ is an endomorphism of
the complex $E\otimes k[K^\bullet]$. Hence $w=s(z)$ is a cycle, and
$z=w-wt$, where $wt$ is obtained from $w$ by applying $f\mapsto ft$ to the
coefficients.

The cycles $w$ and $wt$ have the same class in $H_n(G;E)$. Indeed, the maps
\[
 e\otimes[g_1|\cdots|g_n]\longmapsto
 et\otimes[t^{-1}g_1t|\cdots|t^{-1}g_nt]
\]
define an endomorphism of the functors $H_n(G;-)$ which is compatible with
the connecting homomorphisms and is the identity for $n=0$. Since $H_n(G;P)=0$ for
$P$ projective and $n>0$, it is the identity for all $n$. On $E\otimes k[K^n]$ it is given by
$w\mapsto wt$, because $t$ commutes with the elements of $K$. So the class of $z$ is zero.

This proves the corollary. As to the examples: the group of homeomorphisms of $\mathbb R^d$ with
compact support is acyclic by Mather's theorem, in the form recalled in
\citet[Theorem 3.4 and Example 3.12(1)]{FournierFacioLohMoraschini},
and $t$ was given after
the statement. The restricted direct product of countably many copies of an acyclic group is acyclic by
the K\"unneth formula, and $t$ can be an element of infinite order in a copy in which
the generators of $K$ have trivial component. \qed

\begin{remark}\label{rem-lin-group-interval}
The additive form of Proposition~\ref{prop-lin-additive-embedding}
is essential for the group application. For a nonzero ring $k$, the
usual diagonal tensor product on $k[G]$-modules admits no object $J$
with a monomorphism $k\to J$ and $F(J\otimes_k X)=0$ for every $X$.
Indeed, take $X=k[G]$. The coinvariants of $J\otimes_k k[G]$ are
canonically the underlying $k$-module of $J$, so their vanishing
would force $J=0$. The coinduced embedding used above supplies an
additive acyclic enlargement without such a tensor interval.
\end{remark}

\begin{remark}\label{rem-lin-three}
For a test category the presheaf $I(a)=\Hom_{\mathsf{Cat}}(A/a,\{0<1\})$ is locally aspherical
\citep[Th\'eor\`eme 1.5.6]{Maltsiniotis}, so that (b) holds too, with the two constant sections. There
Theorem~\ref{thm-lin-positive} applies in three ways: coproducts
in $\M$ are exact, $\M$ has enough injectives, and the minimum on
$\{0<1\}$ makes $I$ a multiplicative interval, with $e_1$ neutral and
$e_0$ absorbing. The functor of case (a) has no such structure and does not come from a tensor product in an evident way.
\end{remark}

\begin{remark}\label{rem-lin-where}
Condition (ii) mentions only the class of acyclic objects, not the tensor
product. For $\M=\Ch_{\ge0}(\B)$, with $\B$ symmetric monoidal and the
standard interval $J=D_1(\one)$ of Section~\ref{sec-lin-chain-interval}, the complex $J$ is
contractible, so its inclusion in the cone $J\otimes J$ of its identity
splits and case (a) applies: \eqref{eq-lin-question} follows from the
normalization \eqref{eq-lin-scalar-normalization}, however badly sums behave
in $\B$.
In the corollary of scan 49 Grothendieck asks in addition whether, for a
resolving functor $\Lambda=\lambda_!$ with exact right adjoint
$\lambda^*$, the underived $\lambda^*$ induces the inverse equivalence.
Sections~\ref{sec-lin-raw} and~\ref{sec-lin-raw-ranges} give
criteria and positive cases for that specified ordinary adjunction;
Question~\ref{question-lin-general-ordinary-counit} states the remaining
general case.
\end{remark}

\begin{remark}\label{rem-lin-pseudo}
The embedding \eqref{eq-lin-embedding} is not necessary for the conclusion of
Theorem~\ref{thm-lin-test}. Let $A$ be the category of simplices with one more
object $t$, with $A(t,[n])=\{0,\dots,n\}$, the set of vertices, and with no
arrow from $[n]$ to $t$. A presheaf of sets on $A$ is a simplicial set $X$ with a map of sets $X_0\to S$.
Write $C=\Delta/X$ for the category of simplices of $X$, and
let $P$ have objects $([n],x,v)$, with $x\in X_n$ and $v$ a
vertex of $[n]$; its arrows are simplex maps carrying the marked
vertex to the marked vertex. There are functors $q:P\to C$
and $p:P\to S$, the latter sending a marked simplex to the image
of its marked vertex in $S$. The component of $P$ belonging to
a vertex $z\in X_0$ has initial object $([0],z,0)$, so
$NP\to X_0$ is a weak equivalence over $S$.

The elements category has the objects of $C$ and the objects of
$S$, with its additional arrows $s\to([n],x)$ indexed by
vertices $v$ whose image is $s$. A nondegenerate chain using such
an arrow starts at $s$ and thereafter lies in $C$. Its marked
first vertex uniquely propagates along the chain, so it is a
simplex of $N(p^{-1}s)$ with the cone vertex $s$ adjoined.
Consequently the geometric realization of the nerve is obtained
by attaching the cones on $|N(p^{-1}s)|$ to $|NC|$ along $q$,
and retaining an isolated vertex $s$ when $p^{-1}s$ is empty.
The cone inclusions are cofibrations, so this attachment realizes
the homotopy pushout of $S\leftarrow NP\to NC$.
The last-vertex map $NC\to X$ is a weak homotopy equivalence
\citep[Propositions~4.2.3.14 and 4.1.1.3(3)]{LurieHTT}.
The marked vertex defines a natural transformation from
$P\to X_0\to C$ to $q$, so these replacements respect the
attaching maps up to the specified homotopy. They identify the
weak homotopy type with the homotopy pushout of
$S\leftarrow X_0\to X$. Since the inclusion of the discrete
vertex simplicial set $X_0$ in $X$ is a monomorphism, this is the
ordinary pushout $\Phi X=X\sqcup_{X_0}S$.
The functor $\Phi$, the functor $Y\mapsto j(Y)=(Y,\ Y_0=Y_0)$ and the natural map $X\to j(\Phi X)$, which is
a weak equivalence, show that $A$ is a pseudo-test category. For module presheaves, the Dold--Kan equivalence
\citep[Theorem~14.24.3, Tag~019G]{StacksDoldKan} identifies the abelian category with
objects $(N,u:N_0\to S)$, where $N$ is a connective complex.
Define
\[
 \Theta(N,u)=
 \bigl(S\xleftarrow{\,u d_1\,}N_1
          \xleftarrow{\,d_2\,}N_2\leftarrow\cdots\bigr).
\]
This functor is exact and is left adjoint to the exact functor
$j(C)=(C,1:C_0\to C_0)$, so it preserves projective objects.
Moreover $\operatorname{colim}_{A^{\mathrm{op}}}=H_0\Theta$.
Applying Lemma~\ref{lem-lin-chain-derived} with the identity scalar
functor therefore identifies the derived colimit of $(N,u)$ with
$\Theta(N,u)$. The counit $\Theta j\to1$ is the identity, and the
unit $(N,u)\to j\Theta(N,u)$ is sent by $\Theta$ to the identity.
Consequently these functors induce mutually inverse equivalences
between the homology localization of module presheaves and $D_{\ge0}(k)$.
For $k\ne0$, the presheaf with $N_1=N_0=k$, $d=1$ and $S=0$ does not embed in a presheaf
$(M,M_0\to S')$ without homology: a generator of $N_1$ would lie in the kernel of
$M_1\to S'$, which is $dM_2$, and its boundary would be zero. In particular $A$ is not a weak test
category, and not every injective presheaf on it is acyclic.
\end{remark}

\section{The full localized infinity-category}\label{sec-lin-coherent}

Exact countable coproducts give more than the equivalence of ordinary
categories: they allow the comparison to retain all higher homotopies.
We write $\mathcal D_{\ge0}(\M)$ for the connective derived
$\infty$-category, whose homotopy category is $D_{\ge0}(\M)$.
The notation $N(\M)[W^{-1}]_\infty$ denotes the localization of
the nerve as an $\infty$-category. Universes may be enlarged once
to regard all categories used in a construction as small.

\begin{lemma}\label{lem-lin-comma-realizations}
Let $\mathcal E$ and $\mathcal A$ be $\infty$-categories admitting
geometric realizations, and let $g:\mathcal A\to\mathcal E$
be any functor. The comma $\infty$-category
$\mathcal B=(\id_{\mathcal E}\downarrow g)$ admits geometric
realizations, and its two projections preserve them. An object
of $\mathcal B$ is a triple $(e,a,u:e\to g(a))$.
No preservation assumption on $g$ is required.
\end{lemma}

\begin{proof}
For a simplicial diagram $(e_\bullet,a_\bullet,u_\bullet)$ put
$e=|e_\bullet|$ and $a=|a_\bullet|$. The maps
$e_n\to g(a_n)\to g(a)$ form a cocone, hence induce
$u:e\to g(a)$. For any $(e',a',u')$, the mapping space out of
$(e,a,u)$ is the homotopy pullback
\[
 \operatorname{Map}_{\mathcal E}(e,e')
 \mathop{\times}_{\operatorname{Map}_{\mathcal E}(e,g(a'))}
 \operatorname{Map}_{\mathcal A}(a,a'),
\]
where the two arrows are composition with $u'$ and the assignment
$v\mapsto g(v)u$. Replacing $e$ and $a$ by their realizations
expresses each mapping space as the limit of its simplicial
mapping diagram. Limits commute with this homotopy pullback.
The result is the limit of the mapping spaces from
$(e_n,a_n,u_n)$, proving the universal property and both
preservation assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-lin-coherent}]
Put $\mathcal E=N(\M)[W^{-1}]_\infty$, and write
$\gamma:N(\M)\to\mathcal E$ and
$\overline F:\mathcal E\to\mathcal D_{\ge0}(k)$ for the
localization and the induced comparison. We first construct the
colimits needed to compare coherent functors.

Declare every monomorphism in $\M$ a cofibration. The initial
object is zero; pushouts of cofibrations exist and remain
cofibrations. A pushout square along a monomorphism is taken by
$\LL\varphi$ to a pushout square in the connective derived
$\infty$-category: the square is expressed by the short exact
sequence from its common source to the sum of its adjacent
objects and then to its pushout. Consequently a weak equivalence
remains a weak equivalence after pushout along a cofibration.
For any $f:X\to Y$, choose a monomorphism $a_X:X\to A_X$
with $F(A_X)=0$. Then
\[
 X\xrightarrow{(a_X,f)} A_X\oplus Y\xrightarrow{\mathrm{pr}_Y}Y
\]
factors $f$ into a cofibration followed by a weak equivalence.
Finally $W$ satisfies two-out-of-three and two-out-of-six because
it is detected by the functor $F$. Thus these are the axioms of
a category of cofibrant objects
\citep[Definition~2.5]{RamziSosniloWinges}.
Their localization theorem gives finite colimits in $\mathcal E$
and preservation of pushouts along cofibrations
\citep[Theorem~2.6(1)]{RamziSosniloWinges}.
The exact-functor assertion of
\citet[Proposition~7.5.6, in its dual form]{CisinskiCatLR}
shows that $\overline F$ preserves finite colimits.

By hypothesis $F$ preserves countable coproducts, so $W$ is
closed under them. The localization also has countable
coproducts and $\gamma$ preserves them
\citep[Theorem~2.6(4)]{RamziSosniloWinges}.
The comparison $\overline F$ preserves these coproducts since
the original comparison does. Pushouts and countable coproducts
construct all countable colimits; their preservation also detects
preservation of countable colimits
\citep[Propositions~4.4.2.6--4.4.2.7]{LurieHTT}.
In particular $\mathcal E$ admits geometric realizations and
$\overline F$ preserves them.

The comparison is conservative. Indeed the calculus for a
category of cofibrant objects represents a morphism in its
homotopy category by $\gamma(s)^{-1}\gamma(f)$ with $s\in W$
\citep[Remark~2.3 and the proof of Theorem~2.6]{RamziSosniloWinges}.
If its image under $\overline F$ is invertible, then $F(f)$
is invertible, so $f\in W$ and the represented morphism is
invertible. Equivalences in an $\infty$-category are detected
in its homotopy category, giving the assertion.

We next use the universal property of a connective derived
category. If $\mathcal A$ is an abelian category with enough
projectives and $\mathcal Z$ admits geometric realizations,
restriction induces an equivalence of $\infty$-categories
\begin{equation}\label{eq-lin-projective-universality}
 \operatorname{Fun}_{|\cdot|}
       (\mathcal D_{\ge0}(\mathcal A),\mathcal Z)
 \xrightarrow{\ \simeq\ }
 \operatorname{Fun}(N(\mathcal A_{\mathrm{proj}}),\mathcal Z).
\end{equation}
Here the subscript means preservation of geometric realizations,
and $\mathcal A_{\mathrm{proj}}$ is the full subcategory of
projective objects. This is
\citet[Theorem~1.3.3.8]{LurieHA}. It is a statement about
entire functor $\infty$-categories, so it extends natural
transformations together with their coherence, not merely
functors on homotopy categories.

The exact functor $\kappa$ induces
$\kappa:\mathcal D_{\ge0}(k)\to\mathcal D_{\ge0}(\M)$;
$\varphi$ has the derived functor
$\LL\varphi:\mathcal D_{\ge0}(\M)\to\mathcal D_{\ge0}(k)$.
Both preserve geometric realizations. One way to check this
without an exact-coproduct assumption on $\M$ is to use the
left completeness of the bounded-below derived $\infty$-categories
and the criterion for their connective parts
\citep[Proposition~1.3.3.16 and Lemma~1.3.3.11(2)]{LurieHA}:
both functors preserve finite colimits. Their construction by
projective complexes agrees with localization at
quasi-isomorphisms
\citep[Theorem~1.3.4.4]{LurieHA}.

Since $\kappa$ is exact, $\varphi$ sends projective objects of
$\M$ to projective $k$-modules: apply adjunction to an
epimorphism of scalar modules. The assumed counit isomorphism
on free scalar modules holds also on projective scalar modules
by retracts. Both $\LL\varphi\kappa$ and the identity preserve
geometric realizations. Their counit is therefore an equivalence
on all of $\mathcal D_{\ge0}(k)$ by
\eqref{eq-lin-projective-universality}.
For a projective $P\in\M$, its adjunction unit
\[
 P\longrightarrow\kappa\varphi P
\]
belongs to $W$: its image is an inverse to the counit on the
projective scalar module $\varphi P$.

Apply \eqref{eq-lin-projective-universality} to extend
$Q\mapsto\gamma\kappa Q$, for projective $k$-modules $Q$,
and $P\mapsto\gamma P$, for projective $P\in\M$, to functors
\[
 L:\mathcal D_{\ge0}(k)\longrightarrow\mathcal E,
 \qquad
 T:\mathcal D_{\ge0}(\M)\longrightarrow\mathcal E
\]
preserving geometric realizations. The counit equivalence on
projective scalars and the just-constructed unit equivalences
on projective objects give, by the same universal property,
\begin{equation}\label{eq-lin-coherent-first-comparisons}
 \overline F L\simeq\id,
 \qquad T\simeq L\LL\varphi,
 \qquad \overline F T\simeq\LL\varphi.
\end{equation}
It remains to compare $T$ on degree-zero objects with $\gamma$.
This is the step for which objectwise choices of projective
resolutions alone would not give a coherent comparison.

The ordinary nerve $N(\M)$ admits geometric realizations: in an
ordinary category their value is the coequalizer of the first
two face maps. The functor
$H_0:\mathcal D_{\ge0}(\M)\to N(\M)$ is left adjoint
to the degree-zero inclusion $\iota$, hence preserves these
realizations. Lemma~\ref{lem-lin-comma-realizations} applies to
$g=\gamma$ and gives them in
$\mathcal B=(\id_{\mathcal E}\downarrow\gamma)$.
Extend the functor on projectives
\[
 P\longmapsto(\gamma P,P,\id_{\gamma P})
\]
to a realization-preserving functor
$\mathcal D_{\ge0}(\M)\to\mathcal B$ using
\eqref{eq-lin-projective-universality}.
The two projections and their projective restrictions identify
it with a coherent natural transformation
\begin{equation}\label{eq-lin-coherent-augmentation}
 b:T\longrightarrow\gamma H_0.
\end{equation}

We check its image under $\overline F$ with the same universal
property, so no unverified coherence is required. There is a
functor of comma categories
\[
 (\id_{\mathcal E}\downarrow\gamma)
 \longrightarrow
 (\id_{\mathcal D_{\ge0}(k)}\downarrow F),
 \qquad(e,X,u)\longmapsto(\overline F e,X,\overline F u).
\]
It preserves geometric realizations, because the two projections
do and $\overline F$ does. The resulting functor from
$\mathcal D_{\ge0}(\M)$ agrees on projectives with
\[
 C\longmapsto
 \bigl(\LL\varphi C,H_0C,
       \LL\varphi(C\to\iota H_0C)\bigr).
\]
This latter functor preserves geometric realizations by the
componentwise description of Lemma~\ref{lem-lin-comma-realizations}
and the already established preservation for $H_0$ and
$\LL\varphi$. Full faithfulness in
\eqref{eq-lin-projective-universality} identifies the two.
Consequently, when $C=\iota X$, the image
$\overline F(b_{\iota X})$ is the identity of $F(X)$.
Conservativity implies that every $b_{\iota X}$ is an
equivalence. We have proved $T\iota\simeq\gamma$ naturally.

Together with \eqref{eq-lin-coherent-first-comparisons} this gives
$L\overline F\gamma\simeq\gamma$. The defining universal
property of localization says that restriction along $\gamma$
is fully faithful on functor $\infty$-categories. Thus this
equivalence descends to
$L\overline F\simeq\id_{\mathcal E}$.
The other composite is already the identity by
\eqref{eq-lin-coherent-first-comparisons}. Hence $L$ and
$\overline F$ are mutually inverse equivalences.
\end{proof}

\begin{corollary}\label{cor-lin-coherent-ab4}
Let $\M$ have enough projectives and small exact coproducts,
and let $\varphi\dashv\kappa$ with $\kappa$ exact and
preserving small coproducts. Suppose every object embeds in an
$F$-acyclic object and the unit counit
$F(\kappa k)\to k[0]$ is an equivalence. Then
$N(\M)[W^{-1}]_\infty\simeq\mathcal D_{\ge0}(k)$.
More generally, exact countable coproducts suffice if the
counit is assumed on every free scalar module.
In particular all the equivalences of
Theorem~\ref{thm-lin-test} and Corollary~\ref{cor-lin-groups}
are equivalences of $\infty$-categories.
\end{corollary}

\begin{proof}
Sums of projective objects are projective. Exactness of the
relevant coproducts implies that sums of projective resolutions
are projective resolutions. Since $\varphi$ preserves coproducts
and scalar coproducts are exact, $F$ preserves those coproducts.
When all small sums are exact, the unit counit therefore extends
to every free scalar module. Theorem~\ref{thm-lin-coherent}
now applies. Presheaf and group-module categories have exact
small coproducts; their scalar normalization and the required
enlargements were proved in Section~\ref{sec-lin-embedding}.
\end{proof}

\begin{remark}\label{rem-lin-coherent-inverse}
The inverse in the proof has a concrete description. For
$C\in\mathcal D_{\ge0}(k)$ choose a connective projective
representative $P_\bullet$ and let $\Gamma P_\bullet$ be its
Dold--Kan simplicial module
\citep[Theorem~14.24.3, Tag~019G]{StacksDoldKan}. Then
\[
 L(C)\simeq\left|\gamma\kappa\Gamma P_\bullet\right|.
\]
Every simplicial degree is a finite sum of projective modules.
The projective generation theorem
\citep[Lemma~1.3.3.17]{LurieHA} identifies $C$ with that
realization, and \eqref{eq-lin-projective-universality} gives
independence and coherence of the description. Neither a
functorial choice of $P_\bullet$ nor a functorial choice of
the acyclic embeddings is an additional hypothesis.
The product-class alternative of Theorem~\ref{thm-lin-positive}
still gives the asserted ordinary equivalence; the present
argument requires the separate coproduct hypothesis for the
$\infty$-categorical conclusion. Theorem~\ref{thm-lin-chains} reaches
it by another route, under its condition on chains.
\end{remark}

\section{Chains of acyclic cones}\label{sec-lin-chains}

This section proves Theorem~\ref{thm-lin-chains} and
Corollary~\ref{cor-lin-chains}. Let $\M$, $\varphi\dashv\kappa$, $I$
and $\lambda$ be as in Theorem~\ref{thm-lin-chains}. Let
$\Ch_{\ge0}(\M)$ be the category of complexes in degrees $\ge0$, let
$F(X)$ be the derived functor of a complex $X$, computed by a projective
resolution, and let $W_\bullet$ be the class of morphisms of complexes
which $F$ inverts; it contains the quasi-isomorphisms.

\subsection{The realization of a complex}

For a complex $X$ let $\mathcal S(X)$ be the category of sequences
$T=(T_n)_{n\ge0}$ of objects of $\M$ with morphisms
$a_n:T_{n+1}\to X_n$ such that $d\,a_n=0$ for $n\ge1$. Put
\[
 \Psi(T)_n=\coker\bigl(T_{n+1}\xrightarrow{(a_n,-\iota)}
                       X_n\oplus IT_{n+1}\bigr).
\]
The morphism $\Psi(T)_{n+1}\to X_n$ is $d$ on $X_{n+1}$ and zero on
$IT_{n+2}$. It is well defined because $d\,a_{n+1}=0$, and its
composite with $d$ is zero, so $\Psi$ is an endofunctor of
$\mathcal S(X)$. Starting with $T^{(0)}=0$, define $T^{(\beta)}$ for
$\beta\le\lambda$ by $T^{(\beta+1)}=\Psi(T^{(\beta)})$ and by colimits
at limit ordinals. The map $T^{(0)}\to T^{(1)}$ is zero, and the other
transition maps are obtained by applying $\Psi$ and passing to
colimits. Let $T=T(X)=T^{(\lambda)}$ and, for $n\ge1$,
$A_n=\operatorname{colim}_{\beta<\lambda}IT^{(\beta)}_n$, which is
acyclic by hypothesis. Since cokernels commute with colimits,
\[
 T_n=\operatorname{colim}_{\beta<\lambda}T^{(\beta+1)}_n
    =\coker\bigl(T_{n+1}\xrightarrow{(a_n,-\iota)}X_n\oplus A_{n+1}\bigr),
\]
where $\iota:T_{n+1}\to A_{n+1}$ is the colimit of the maps $\iota$. It
is a monomorphism, because its composite with the canonical map
$A_{n+1}\to IT_{n+1}$ is $\iota_{T_{n+1}}$. So the sequences
\begin{equation}\label{eq-lin-chain-ses}
 0\longrightarrow T_{n+1}\xrightarrow{(a_n,-\iota)}X_n\oplus A_{n+1}
  \xrightarrow{\ \pi_n\ }T_n\longrightarrow0,\qquad n\ge0,
\end{equation}
are exact, and natural in $X$. The restriction of
$a_{n-1}:T_n\to X_{n-1}$ along $\pi_n$ is $d$ on $X_n$ and zero on
$A_{n+1}$. Put $R(X)=T_0(X)$.

\begin{lemma}\label{lem-lin-chain-realization}
There are morphisms of complexes $R(X)[0]\leftarrow\mathbb B(X)\to X$,
natural in $X$, which both belong to $W_\bullet$. If $X_n=0$ for
$n\ge1$, then $R(X)=X_0$.
\end{lemma}

\begin{proof}
Let $\mathbb B(X)_n=X_n\oplus A_{n+1}$, with the differential
$\mathbb B(X)_n\xrightarrow{\pi_n}T_n\xrightarrow{(a_{n-1},-\iota)}
\mathbb B(X)_{n-1}$. By \eqref{eq-lin-chain-ses} this is a complex,
exact in positive degrees, and $\pi_0:\mathbb B(X)\to T_0[0]$ is a
quasi-isomorphism. The projections $\mathbb B(X)_n\to X_n$ form a
morphism of complexes, by the description of $a_{n-1}\pi_n$. They are
degreewise split epimorphisms, and their kernel is a complex with the
acyclic terms $A_{n+1}$. A complex $K$ in degrees $\ge0$ with acyclic
terms has $F(K)=0$: in a Cartan--Eilenberg resolution
$P_{\bullet\bullet}$ of $K$ the columns of $\varphi(P_{\bullet\bullet})$
are exact, hence so is its total complex. So
$F(\mathbb B(X))\to F(X)$ is an isomorphism. If $X_n=0$ for $n\ge1$,
then by induction $T^{(\beta)}_n=0$ for $n\ge1$ and every $\beta$,
since $I(0)=0$; so $A_n=0$ and $T_0=X_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-lin-chains}]
The functors $i:\M\to\Ch_{\ge0}(\M)$, $X\mapsto X[0]$, and
$R:\Ch_{\ge0}(\M)\to\M$ send $W$ into $W_\bullet$ and $W_\bullet$ into
$W$; for $R$ this is Lemma~\ref{lem-lin-chain-realization}. We have
$Ri=\id$, and $iR$ is connected with the identity by the natural
morphisms $iR\leftarrow\mathbb B\to\id$ in $W_\bullet$. So $i$ induces
an equivalence $\mathcal C\simeq\Ch_{\ge0}(\M)[W_\bullet^{-1}]$, and an
equivalence of the localizations as $\infty$-categories.

The exact functor $\kappa$ induces a functor $\kappa$ from connective
complexes of $k$-modules to $\Ch_{\ge0}(\M)$, which preserves
quasi-isomorphisms. By \eqref{eq-lin-scalar-normalization}
the counit $F\kappa(K)\to K$ is an isomorphism for every connective
complex $K$ of $k$-modules: both sides are computed from a
Cartan--Eilenberg resolution of $\kappa K$, and the counit is an
isomorphism on each term. For a complex $X$ with a projective
resolution $P\to X$, the unit $P\to\kappa\varphi(P)$ belongs to
$W_\bullet$, since the composite
$F(P)=\varphi(P)\to F(\kappa\varphi P)\to\varphi(P)$ is the identity
and its second map is an isomorphism. The localization of
$\Ch_{\ge0}(\M)$ at the quasi-isomorphisms is $\mathcal D_{\ge0}(\M)$,
represented by complexes of projectives
\citep[Theorem~1.3.4.4]{LurieHA}. On it $F=\LL\varphi$ is left adjoint
to $\kappa$, and $\kappa$ is fully faithful because the counit is an
isomorphism. A left adjoint whose right adjoint is fully faithful
exhibits its target as the localization at the morphisms it inverts.
Hence $F$ and $\kappa$ induce inverse equivalences between
$\Ch_{\ge0}(\M)[W_\bullet^{-1}]$ and $\mathcal D_{\ge0}(k)$. Composed
with the first equivalence this is $F$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-lin-chains}]
If $I$ commutes with colimits of chains of length $\lambda$, then
$\operatorname{colim}_\beta IX_\beta=I(\operatorname{colim}_\beta X_\beta)$
is acyclic, which is case (i).

Let $\M$ be locally $\lambda$-presentable, for a regular cardinal
$\lambda$. Colimits of chains of length $\lambda$ are
$\lambda$-filtered, hence exact in $\M$: maps out of
$\lambda$-presentable objects commute with $\lambda$-filtered colimits
and with kernels, and they detect isomorphisms. The category of chains
$\M^\lambda$ has enough projectives: every chain is a quotient of a
coproduct of chains $(i_\beta)_!P$, which vanish below $\beta$ and are
constant from $\beta$ on with value a projective object $P$ of $\M$.
These coproducts are projective, and so are their colimits. So if
$P_\bullet\to A$ is a projective resolution of a chain $A$, then
$\operatorname{colim}P_\bullet$ is a projective resolution of
$\operatorname{colim}A$, and
$\varphi(\operatorname{colim}P_\bullet)
 =\operatorname{colim}_\beta\varphi(P_{\bullet,\beta})$ has the
homology $\operatorname{colim}_\beta H_*(F(A_\beta))$, since
$P_{\bullet,\beta}$ is a projective resolution of $A_\beta$ and
filtered colimits of $k$-modules are exact. If every $A_\beta$ is
acyclic, then so is $\operatorname{colim}A$. Applied to
$A_\beta=IX_\beta$, this gives the hypothesis of
Theorem~\ref{thm-lin-chains}, which is case (ii).

Under the scalar and interval hypotheses $J\otimes-$ is a cone functor
with acyclic values, and $\M$ is cocomplete. Let the tensor product be
right exact and let $Q\otimes-$ preserve countable coproducts. Then
$0\to X\to J\otimes X\to Q\otimes X\to0$ is exact for every $X$. For a
countable family $(X_i)$ the map
$\bigoplus X_i\to\bigoplus J\otimes X_i$ is a monomorphism, because its
composite with the canonical map
$\bigoplus J\otimes X_i\to J\otimes\bigoplus X_i$ is
$\alpha\otimes1$. The five lemma, applied to the coproduct of these
exact sequences and to the exact sequence of $\bigoplus X_i$, shows that
$J\otimes-$ preserves countable coproducts. Being right exact, it then
commutes with colimits of sequences, which are cokernels of maps
between countable coproducts.
\end{proof}

\section{The counit of a projective integrator}\label{sec-lin-raw}

An inverse to the localized scalar functor need not be induced by the
ordinary right adjoint of a chosen chain realization. We now treat that
specified adjunction. The results apply to every projective resolution
used to construct the integrator, including resolutions with infinitely
generated terms. All chain complexes in this section are connective and
homologically indexed. A \emph{projective chain object} means a projective
object of the abelian category of complexes, a stronger requirement than
having projective terms.

Grothendieck gives the realization calculation on cote~134-8,
scan~054, and lists the successive counit tests on scans~053--055
\citep{Grothendieck}. We state their exact abelian form first;
the subsequent vanishing arguments establish the additional
interval-dependent step.

\begin{lemma}\label{lem-lin-raw-realization}
Let $\M$ be an abelian category with enough projectives, let $\A$
be an abelian category, and let
$\Lambda:\M\to\Ch_{\ge0}(\A)$ be exact. Put $\varphi=H_0\Lambda$.
If $H_j\Lambda P=0$ for every projective $P$ of $\M$ and every $j>0$,
then $\varphi$ is right exact and there is a natural identification
$\Lambda X\simeq\LL\varphi(X)$ in $D_{\ge0}(\A)$.
\end{lemma}

\begin{proof}
Right exactness follows from exactness of $\Lambda$ and right exactness
of $H_0$. For a projective resolution $P_a\to X$, form the first-quadrant
double complex $(\Lambda P_a)_b$. Its total complex has the two natural
augmentations
\[
 \Lambda X\longleftarrow\operatorname{Tot}(\Lambda P_\bullet)
                 \longrightarrow\varphi(P_\bullet).
\]
The first is a quasi-isomorphism by exactness in the resolution direction;
the second is one by the assumed vanishing of the positive homology of
each $\Lambda P_a$. The filtrations on every total degree are finite, so
these comparisons require no infinite totalization. The right-hand
complex computes $\LL\varphi(X)$. Comparison maps of projective
resolutions, unique up to homotopy, give the claimed naturality.
\end{proof}

\begin{theorem}[The exact counit criterion]\label{thm-lin-raw-criterion}
Let $\A$ be an abelian category with enough projectives and let
$\Lambda:\M\rightleftarrows\Ch_{\ge0}(\A):G$ be an additive
adjunction whose two functors are exact, with $\M$ abelian. Put
$W=\Lambda^{-1}(\{\text{quasi-isomorphisms}\})$. The following conditions
are equivalent:
\begin{enumerate}[label=(\roman*)]
\item The ordinary counit $\varepsilon_C:\Lambda G C\to C$ is a
quasi-isomorphism for every $C$.
\item It is a quasi-isomorphism for every projective chain object $C$.
\item The functor $G$ takes quasi-isomorphisms to $W$, and the adjunction
induces mutually inverse equivalences
\[
 \M[W^{-1}]\ \rightleftarrows\ D_{\ge0}(\A)
\]
with its original unit and counit.
\end{enumerate}
Suppose in addition that $\A=\operatorname{Mod}(k)$, that $\M$ has enough projectives,
$H_0\Lambda=\varphi\dashv\kappa$, that $\kappa$ preserves coproducts,
that $\Lambda$ satisfies Lemma~\ref{lem-lin-raw-realization}, and that
the canonical scalar counit
$\LL\varphi(\kappa k)\to k[0]$ is invertible. Then these conditions
are also equivalent to
\begin{equation}\label{eq-lin-raw-residual}
 \LL\varphi(GP)=0\quad\text{for every acyclic projective chain object }P.
\end{equation}
When they hold, every adjunction unit $X\to G\Lambda X$ belongs to $W$,
and $G^{-1}(W)$ is exactly the class of quasi-isomorphisms.
\end{theorem}

\begin{proof}
Recall the chain projectives described in
Section~\ref{sec-lin-chain-interval}. Explicitly, every projective chain
object is isomorphic to
\begin{equation}\label{eq-lin-raw-projective-disks}
 Q[0]\oplus\prod_{n\ge1}D_n(Q_n),
 \qquad Q,Q_n\text{ projective in }\A.
\end{equation}
Here $D_n(Q_n)$ has identity differential in degrees $n,n-1$; the
product of disks is also their coproduct, since only two factors meet
any degree. To verify the decomposition, cover a complex by the standard
projectives $Q[0]$ and $D_n(Q_n)$. A projective complex is a retract of
that cover, and therefore has projective terms, projective $H_0$, and
zero higher homology. Split its augmentation onto $H_0$, then split
successively the surjections onto its boundary modules, starting in
degree zero. These splittings give the displayed disks. Conversely
their Hom functors are products of exact evaluation Hom functors, so
these complexes are projective.

To prove (ii)$\Rightarrow$(i), resolve $C$ in the abelian category of
complexes by projective chain objects $P_a$. Exactness of $\Lambda G$
gives an augmentation
$\operatorname{Tot}(\Lambda G(P_\bullet))\to\Lambda G C$ which is a
quasi-isomorphism. The identity functor gives the analogous augmentation
$\operatorname{Tot}(P_\bullet)\to C$. The counits define a map between
these double complexes. It is a quasi-isomorphism on each row by (ii),
and therefore on their total complexes. Both filtrations are finite in
each total degree. Naturality and two-out-of-three now give (i).
The converse is immediate.

If (i) holds, the naturality square of the counit shows that
$\Lambda G(f)$ is a quasi-isomorphism exactly when $f$ is. The triangle
identity
$\varepsilon_{\Lambda X}\Lambda(\eta_X)=1_{\Lambda X}$ then puts
$\eta_X$ in $W$. Thus both functors descend and their unit and counit
become inverse isomorphisms, proving (iii) and the final assertions.
Conversely (iii) makes the counit invertible in the derived category.
The quasi-isomorphisms are saturated, since homology factors through
that category and detects them. Hence the original counit is a
quasi-isomorphism.

For the last equivalence, the natural adjunction identifications
\[
 \Hom_{\M}(X,G(U[0]))
 =\Hom_{\Ch}(\Lambda X,U[0])
 =\Hom_k(\varphi X,U)
 =\Hom_{\M}(X,\kappa U)
\]
give $G(U[0])\simeq\kappa U$ and identify its counit with the canonical
scalar counit. The functors $\Lambda$ and $\kappa$ preserve coproducts.
Exactness of scalar sums therefore propagates normalization at $k$ to
free modules and their projective retracts. In
\eqref{eq-lin-raw-projective-disks}, the degree-zero summand is thus
already normalized. The remaining summand is an acyclic projective
chain object, for which the counit is a quasi-isomorphism precisely
when $\Lambda GP$ is acyclic. Lemma~\ref{lem-lin-raw-realization}
identifies that condition with \eqref{eq-lin-raw-residual}.
\end{proof}

\subsection{Purity after the chosen realization}
\label{sec-lin-raw-disk-tests}

We retain the final setting of Theorem~\ref{thm-lin-raw-criterion},
including normalization, and write $F(X)$ for the derived object
represented by the specified exact realization $\Lambda X$.
Assume also that $\M$ and the chosen adjunction are $k$-linear;
both adjoints $\Lambda\dashv G$ are exact. Assume every $X$
admits a monomorphism $e_X:X\to A_X$ with $F(A_X)=0$.
Such maps are supplied by a full acyclic interval, but neither
functorial choices nor a tensor product will be needed in the
next two results. The purity conditions below concern
$\Lambda(e_X)$, so they do not require a presheaf presentation.

Let $\mathcal Q=\prod_{m\ge1}\operatorname{Mod}k$ be the category
of scalar coefficient families and set
\[
 \mathcal D(U)=\prod_{m\ge1}D_m(U_m),\qquad T(U)=G\mathcal D(U).
\]
The disk functor $\mathcal D$ is exact and preserves colimits:
in each chain degree only two of its factors occur. Thus $T$ is
exact, and the disk adjunction gives
\begin{equation}\label{eq-lin-raw-disk-family-adjunction}
 \Hom_{\M}(X,T(U))
 \cong\prod_{m\ge1}\Hom_k((\Lambda X)_{m-1},U_m).
\end{equation}

\begin{lemma}[Relative injectivity of disk families]
\label{lem-lin-raw-disk-relative}
The object $T(U)$ is $F$-acyclic in each of the following cases:
\begin{enumerate}[label=(\roman*)]
\item every $U_m$ is injective;
\item every $\Lambda(e_X)$ is degreewise pure and every $U_m$
is pure-injective;
\item every $\Lambda(e_X)$ is degreewise split, with no
restriction on the coefficients $U_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $Z=T(U)$. Under
\eqref{eq-lin-raw-disk-family-adjunction}, its identity corresponds
to scalar maps $(\Lambda Z)_{m-1}\to U_m$. In case (i) these
maps extend across $(\Lambda e_Z)_{m-1}$, since this map is
monic by exactness of $\Lambda$. In case (ii) they extend by
pure injectivity. In case (iii) they extend by composition with
the degreewise retractions. The family of extensions corresponds
under the same adjunction to a map $A_Z\to T(U)$ whose composite
with $e_Z$ is the identity. Thus $Z$ is a retract of the acyclic
object $A_Z$ and is acyclic.
\end{proof}

\begin{theorem}[Abstract finite coresolution and split ranges]
\label{thm-lin-raw-disk-bound}
The ordinary counit of the specified adjunction is a
quasi-isomorphism on every connective target under any of the
following additional hypotheses:
\begin{enumerate}[label=(\roman*)]
\item the maps $\Lambda(e_X)$ are degreewise split;
\item the maps $\Lambda(e_X)$ are degreewise pure, and one
integer $d$ bounds the length of ordinary exact pure-injective
coresolutions of all projective scalar modules;
\item one integer $d$ bounds the injective dimension of all
projective scalar modules.
\end{enumerate}
In each case $F(T(U))=0$ for every scalar coefficient family
$U$, including families of nonprojective modules. Case (iii)
does not require enough injectives in $\M$.
\end{theorem}

\begin{proof}
Case (i) is Lemma~\ref{lem-lin-raw-disk-relative}(iii).
In case (ii), choose the assumed length-$d$ ordinary exact
pure-injective coresolutions componentwise for a family of
projective scalar modules. Apply the exact functor $T$.
Every term of the resulting finite coresolution is acyclic by
Lemma~\ref{lem-lin-raw-disk-relative}(ii). Its short exact
sequence triangles, starting at the last term, imply acyclicity
of $T$ on the original projective family. The same argument
with injective coresolutions and part (i) of that lemma proves
the projective-family assertion in case (iii).

To remove projectivity of the coefficients, choose a
componentwise free epimorphism $Q\to U$ and write $\Omega U$
for its kernel family. Exactness of $T$ gives a short exact
sequence with acyclic middle term, hence
\[
 F(T(U))\simeq F(T(\Omega U))[1].
\]
Its zeroth homology is zero by connectivity. For each fixed
$n\ge1$, iterate exactly $n$ times to identify its $n$th
homology with $H_0F(T(\Omega^nU))=0$. No infinite
totalization is used. In particular $F(GP)=0$ for every
acyclic projective chain object $P$, since such an object
is a disk family on projective coefficients. The exact
counit criterion proves the conclusion.
\end{proof}

\begin{corollary}[Scalar compatibility supplies realized purity]
\label{cor-lin-raw-disk-copowers}
Suppose $e_X=\alpha\otimes X$ comes from a full acyclic interval
and the internal tensor commutes with external scalar copowers,
compatibly with the interval maps. Then $\Lambda(e_X)$ is
degreewise pure. In particular
Theorem~\ref{thm-lin-raw-disk-bound}(ii) applies when
$|k|\le\aleph_t$ for a finite integer $t$, with coresolution
bound $t+1$, or when $k$ is commutative noetherian of finite
Krull dimension. More generally it applies whenever a uniform
finite ordinary pure-injective coresolution bound holds for
the projective scalar modules.
\end{corollary}

\begin{proof}
Since $\Lambda$ is a $k$-linear left adjoint, it commutes with
scalar copowers. For any scalar module $V$, the assumed
compatibility identifies $\Lambda(e_X)\otimes_kV$ with
$\Lambda(e_{X\otimes_kV})$. The latter is degreewise monic
by universal monicity of the interval and exactness of
$\Lambda$. This is precisely degreewise purity. The
Gruson--Jensen bound is
\citet[Theorem~7.47, p.~155]{JensenLenzing}; its countable
case is Lemma~\ref{lem-lin-raw-countable-pure-bound}. For the stated
noetherian rings, the required ordinary coresolutions of
projective, indeed flat, scalar modules are supplied by
\citet[Theorem~9.2 and Remark~9.3]{NakamuraYoshino}.
\end{proof}

\subsection{An auxiliary realization on disk coefficients}
\label{sec-lin-raw-disk-auxiliary}

Continue to assume degreewise purity of $\Lambda(e_X)$. Let
$\Lambda_0:\M\to\Ch_{\ge0}(k)$ be any exact $k$-linear
functor representing the same derived functor $F$, and put
\[
 E=\Lambda_0 T:\mathcal Q\longrightarrow\Ch_{\ge0}(k).
\]
This functor is exact. By
Lemma~\ref{lem-lin-raw-disk-relative}, $E(U)$ is acyclic
whenever every $U_m$ is pure-injective. The next two tests
propagate that vanishing to arbitrary families. The auxiliary
realization need not be the chosen left adjoint $\Lambda$.

\begin{lemma}[Purity in a category of coefficient families]
\label{lem-lin-raw-disk-family-purity}
Let $I$ be any small index set and let
$H:\prod_{i\in I}\operatorname{Mod}k\to\operatorname{Mod}k$
be additive and preserve filtered colimits. Then $H$ takes
every componentwise pure monomorphism to a monomorphism.
\end{lemma}

\begin{proof}
For each coordinate, a pure short exact sequence is a filtered
colimit of split short exact sequences; this is one form of
the scalar purity criterion
\citep[Theorem~10.82.3, Tag~058K]{StacksPurity}.
Choose a small filtered indexing category for each coordinate
and take their product. It is filtered: a cone on a finite
diagram can be chosen in each coordinate and then assembled.
Each projection to a coordinate indexing category is cofinal,
since the other factors are nonempty and filtered. Pulling
the coordinate diagrams back to this product therefore
expresses the given family sequence as a filtered colimit of
split short exact sequences of families. The splittings are
chosen coordinatewise and need not be compatible with
transition maps. An additive functor takes a split
monomorphism to a split monomorphism. Preservation and
exactness of scalar filtered colimits now make its value on
the original pure monomorphism injective.
\end{proof}

\begin{theorem}[Coproduct preservation on disk coefficients]
\label{thm-lin-raw-disk-coproducts}
If the exact functor $E=\Lambda_0G\mathcal D$ preserves small
coproducts, then $F(T(U))=0$ for every coefficient family $U$.
Consequently the original ordinary adjunction
$\Lambda\dashv G$ has quasi-isomorphic counit on every
connective target.

A sufficient condition is that both $\Lambda_0$ and $G$
preserve coproducts. In a module presentation of $\M$ with
representables $h_a$, the latter condition holds if every
$\Lambda(h_a)$ is a compact projective chain object; for
example, a retract of a finite sum of spheres in degree zero
and disks on finitely generated projective scalar modules.
\end{theorem}

\begin{proof}
An additive exact functor preserving coproducts preserves all
colimits, since a general colimit is the cokernel of the two
maps between coproducts over the arrows and objects of its
indexing category. Hence $E$ preserves filtered colimits.
Scalar filtered colimits are exact, so every $H_nE$ preserves
them as well. Embed $U$ componentwise purely into a family
$V$ of pure-injective modules, using character double duals.
Lemma~\ref{lem-lin-raw-disk-family-purity} gives
\[
 H_nE(U)\lhook\joinrel\longrightarrow H_nE(V)=0
 \qquad(n\ge0).
\]
Thus $E(U)$ is acyclic. Because $\Lambda_0$ represents $F$,
this is $F(T(U))=0$. Applying it to projective disk families
and invoking the exact counit criterion proves the first
assertion.

The disk functor preserves coproducts, so preservation by
$\Lambda_0$ and $G$ is sufficient. For the last assertion,
evaluate the coproduct comparison for $G$ at a representable
$h_a$. The adjunction identifies it with the coproduct
comparison for $\Hom_{\Ch}(\Lambda h_a,-)$, which is an
isomorphism by the assumed compactness. Evaluations detect
isomorphisms in a module category. The displayed finite
projective spheres and disks are compact projective objects,
and the property is preserved by finite sums and retracts.
\end{proof}

\begin{lemma}[A represented coefficient test]
\label{lem-lin-raw-disk-represented}
Let $\mathcal Q=\prod_{i\in I}\operatorname{Mod}k$, and let
$E:\mathcal Q\to\Ch_{\ge0}(k)$ be $k$-linear. Suppose each
component functor has a representation
\[
 E_n(-)\cong\Hom_{\mathcal Q}(P^n,-)
\]
by a projective object $P^n$ of $\mathcal Q$. If $E(U)$ is
acyclic for every componentwise pure-injective family $U$,
then it is contractible for every family $U$.
\end{lemma}

\begin{proof}
Yoneda identifies the differential $E_n\to E_{n-1}$ with a
map $P^{n-1}\to P^n$. Thus the $P^n$ form a nonnegative
cochain complex $P^\bullet$ and
$E(U)=\Hom_{\mathcal Q}(P^\bullet,U)$, with the displayed
degree reversal. Test on an injective cogenerator of
$\mathcal Q$, obtained by taking a scalar injective
cogenerator in every coordinate. Exactness and the
cogenerator property show that $P^\bullet$ is acyclic.
Write $Z^n=\ker(P^n\to P^{n+1})$; in particular $Z^0=0$.

For a componentwise pure-injective $U$, every map
$f:Z^n\to U$ extends to $P^n$. For $n\ge1$, compose $f$
with the epimorphism $P^{n-1}\to Z^n$. The resulting
element of $E_{n-1}(U)$ is a cycle. Its being a boundary
gives a map $P^n\to U$ with the required restriction.
The case $n=0$ is immediate. Taking $U$ supported in one
coordinate and equal there to a character module
$\Hom_{\mathbf Z}(V,\mathbf Q/\mathbf Z)$ shows, by
tensor--Hom adjunction and the scalar cogenerator property,
that every coordinate map $Z^n_i\to P^n_i$ is pure.

For each fixed $i$, these are pure cycle sequences of an
acyclic cochain complex of projective scalar modules.
The modules $Z^n_i$ are flat. Taking their direct sum over
$n\ge0$ gives an exact sequence
\[
 0\longrightarrow Z_i\longrightarrow Q_i
       \longrightarrow Z_i\longrightarrow0,
 \qquad Z_i=\bigoplus_{n\ge0}Z^n_i,
 \quad Q_i=\bigoplus_{n\ge0}P^n_i,
\]
where $Q_i$ is projective and $Z_i$ is flat; the right
term is again $Z_i$ because $Z^0_i=0$. By
\citet[Theorem~2.5]{BensonGoodearl}, $Z_i$ is projective.
Every $Z^n_i$ is its direct summand, so all coordinate
cycle sequences split. Choose these splittings in every
coordinate. They assemble into splittings in $\mathcal Q$
and a contraction of $P^\bullet$. Applying
$\Hom_{\mathcal Q}(-,U)$ gives a contraction of $E(U)$
for arbitrary $U$.
\end{proof}

\begin{theorem}[One finite auxiliary realization]
\label{thm-lin-raw-disk-finite-auxiliary}
Suppose $\M$ is a module category with projective
representables $h_a$. If every component of $\Lambda_0$
is a retract of a finite sum of evaluation functors
$\Hom_{\M}(h_a,-)$, then the original ordinary adjunction
$\Lambda\dashv G$ has quasi-isomorphic counit on every
connective target. The chosen $\Lambda$ need not have
finite evaluation components. In particular the assertion
holds with $\Lambda_0=\Lambda$ when that chosen
realization has finite evaluation components.
\end{theorem}

\begin{proof}
Exactness of $G$ implies that $\Lambda$ preserves projective
objects. Hence each $\Lambda h_a$ is a projective chain
object, and all its scalar components are projective.
The disk adjunction gives
\[
 \Hom_{\M}(h_a,G\mathcal D(U))
 \cong\prod_{m\ge1}
       \Hom_k((\Lambda h_a)_{m-1},U_m)
 =\Hom_{\mathcal Q}(P_a,U),
 \qquad (P_a)_m=(\Lambda h_a)_{m-1}.
\]
Each $P_a$ is projective in $\mathcal Q$, since its
coordinates are projective and products of scalar exact
sequences are exact. A finite sum of these represented
functors is represented by the finite direct sum of the
$P_a$. A retract is represented by a retract of that
projective object: Yoneda turns its idempotent into an
idempotent on the representer, which splits in the abelian
category $\mathcal Q$. The assumed finiteness of
$\Lambda_0$ therefore makes every component of
$E=\Lambda_0G\mathcal D$ represented by a projective
object of $\mathcal Q$.

For pure-injective coefficient families $U$, the object
$G\mathcal D(U)$ is $F$-acyclic by
Lemma~\ref{lem-lin-raw-disk-relative}; thus $E(U)$ is
acyclic. Lemma~\ref{lem-lin-raw-disk-represented} proves
the same for every coefficient family. Since $\Lambda_0$
represents $F$, the exact counit criterion applies to the
original $\Lambda\dashv G$, including when its components
are infinitely generated.
\end{proof}

The represented test uses a single representer in each degree.
A finite sum of represented functors has such a representer;
an arbitrary sum of represented functors need not. No claim
about arbitrary sums of represented components follows from
this argument.

\subsection{The ringoid construction}

Let $R$ be a small $k$-linear category such that every $R(x,y)$ is a
projective $k$-module, and put
$\M=\operatorname{Fun}_k(R^{\mathrm{op}},\operatorname{Mod}k)$.
Assume $\varphi\dashv\kappa\dashv\psi$, with $\kappa$ exact, and set
\[
 P_x=R(-,x),\qquad D(x)=\varphi P_x.
\]
The functorial dependence on $x$ makes $D$ a left $R$-module. Each
$D(x)$ is a projective scalar module because $\varphi$, being left
adjoint to an exact functor, preserves projectives. Presentations by
coproducts of right representables give a natural identification
\begin{equation}\label{eq-lin-raw-tensor-coefficient}
 \varphi X=D\otimes_R X.
\end{equation}
Indeed both sides preserve coproducts and cokernels and agree on every
$P_x$, which proves the assertion on a presentation of $X$.

\begin{definition}\label{def-lin-raw-integrator}
A \emph{projective integrator} for these data is a projective resolution
$B_\bullet\to D$ in left $R$-modules. Its ordinary realization and
right adjoint are
\begin{equation}\label{eq-lin-raw-adjunction}
 \Lambda_B X=B_\bullet\otimes_R X,
 \qquad
 (G_B C)(x)=\Hom_{\Ch_{\ge0}(k)}(B_\bullet(x),C).
\end{equation}
No finite generation condition is imposed on the $B_n$.
\end{definition}

\begin{proposition}\label{prop-lin-raw-construction}
Formula \eqref{eq-lin-raw-adjunction} is an adjunction and both functors
are exact. Its realization represents $F(X)=\LL\varphi(X)$ naturally,
including the canonical scalar counits. In particular
Theorem~\ref{thm-lin-raw-criterion} applies whenever
$F(\kappa k)\to k[0]$ is invertible.
\end{proposition}

\begin{proof}
A projective left $R$-module is a retract of a coproduct of left
representables. Its tensor functor is consequently a retract of a
coproduct of evaluations and is exact. This proves degreewise
exactness of $\Lambda_B$. The ordinary tensor--Hom adjunction, with
the compatibility conditions for the differentials, gives the stated
right adjoint.

Every $B_n(x)$ is projective over $k$, and the evaluated complex
$B_\bullet(x)$ resolves the projective module $D(x)$. Splitting its
augmentation and successive boundary sequences decomposes it as in
\eqref{eq-lin-raw-projective-disks}. Thus it is a projective chain
object, so $\Hom_{\Ch}(B_\bullet(x),-)$ is exact. This proves
exactness of $G_B$ objectwise. On $P_x$, the realization is
$B_\bullet(x)$, with positive homology zero and $H_0=D(x)$.
Coproducts and retracts give this positive vanishing on all projective
right modules. Lemma~\ref{lem-lin-raw-realization} proves the assertion
about $F$. Its augmentation is the evaluation map induced by
$B_\bullet\to D$, so the comparison respects the canonical counits.
\end{proof}

For $x\in R$ and a scalar module $U$, define the coinduced right module
\begin{equation}\label{eq-lin-raw-coinduced}
 C_x(U)(y)=\Hom_k(R(x,y),U).
\end{equation}
It is the right adjoint of evaluation at $x$:
\begin{equation}\label{eq-lin-raw-coinduction}
 \Hom_{\M}(X,C_x(U))=\Hom_k(X(x),U).
\end{equation}
The adjunction follows by evaluating a natural transformation at
$1_x$; its inverse sends $q:X(x)\to U$ to
$v\mapsto(r\mapsto q(X(r)v))$.

\begin{lemma}\label{lem-lin-raw-coinduced-test}
For every family $(x_i)$ the functor
\[
 \Gamma_{(x_i)}((U_i))=\prod_i C_{x_i}(U_i)
\]
from families of scalar modules to $\M$ is exact. Suppose canonical
unit normalization holds. If
\begin{equation}\label{eq-lin-raw-coinduced-vanishing}
 F\left(\prod_iC_{x_i}(Q_i)\right)=0
 \quad\text{for all families of projective scalar modules }Q_i,
\end{equation}
then every projective integrator has a quasi-isomorphic ordinary
counit on every connective target.
\end{lemma}

\begin{proof}
Projectivity of $R(x_i,y)$ makes its scalar Hom functor exact, and
products of scalar modules are exact. This proves exactness of
$\Gamma$ at every $y$.

Let $P=\prod_{n\ge1}D_n(Q_n)$ be an acyclic projective chain object.
The right disk adjunction and preservation of products by $G_B$ give
\begin{equation}\label{eq-lin-raw-right-disk}
 G_B P=\prod_{n\ge1}\Hom_k(B_{n-1}(-),Q_n).
\end{equation}
For clarity, a chain map into $D_n(Q_n)$ is determined by its map
from degree $n-1$; the degree-$n$ component is its composite with
the source differential. Each $B_{n-1}$ is a retract of a coproduct
of left representables, so its scalar Hom is a retract of a product
of modules $C_x(Q_n)$. Taking the product of these retractions makes
$G_BP$ a retract of a single product in
\eqref{eq-lin-raw-coinduced-vanishing}. Thus $F(G_BP)=0$.
Theorem~\ref{thm-lin-raw-criterion} finishes the proof for this
arbitrary choice of $B$.
\end{proof}

\section{Ranges in which the ordinary counit is invertible}
\label{sec-lin-raw-ranges}

We retain the ringoid and scalar adjunction data of
Section~\ref{sec-lin-raw}. The vanishing statements about coinduced
modules below do not require scalar normalization; their conclusions
about integrators assume the canonical normalization
$F(\kappa k)\to k[0]$. There is no cardinality assumption on $R$, on
its scalar morphism modules, or on the chosen projective integrator.

\begin{definition}\label{def-lin-raw-effacement}
An \emph{acyclic embedding} of $X$ is a monomorphism $e_X:X\to A_X$
with $F(A_X)=0$. It is \emph{objectwise split} if each scalar map
$X(x)\to A_X(x)$ splits. It is \emph{objectwise pure} if every such
map remains injective after tensoring over $k$ with any scalar module.
The choices of $A_X$ and their splittings need not be functorial.
\end{definition}

The interval gives acyclic embeddings $X\to J\otimes X$. Their
evaluations are pure if the natural identifications
\begin{equation}\label{eq-lin-raw-scalar-compatibility}
 J\otimes(X\otimes_k U)\simeq(J\otimes X)\otimes_k U
\end{equation}
carry the interval map to its scalar tensor with $U$. This follows,
for example, when the $k$-linear tensor product preserves colimits
in the relevant variable: scalar copowers are formed from coproducts
and cokernels. Bilinearity alone is not being used to assert
\eqref{eq-lin-raw-scalar-compatibility}.

\begin{theorem}[Split evaluations]\label{thm-lin-raw-split}
Suppose every $X\in\M$ admits an objectwise split acyclic embedding.
Then
\[
 F\left(\prod_iC_{x_i}(U_i)\right)=0
\]
for arbitrary families of objects and arbitrary scalar coefficients.
Under canonical unit normalization, every projective integrator has
ordinary counit $\Lambda_B G_B C\to C$ a quasi-isomorphism for all $C$,
and its original adjunction induces the localization equivalence.
\end{theorem}

\begin{proof}
Put $Z=\prod_iC_{x_i}(U_i)$. By
\eqref{eq-lin-raw-coinduction}, its identity corresponds to scalar
maps $q_i:Z(x_i)\to U_i$. Choose retractions
$r_i:A_Z(x_i)\to Z(x_i)$ of the evaluations of its acyclic embedding.
The composites $q_ir_i$ correspond to an $R$-module morphism
$r:A_Z\to Z$. Its composite with $e_Z$ corresponds to the original
family $(q_i)$, so $re_Z=1_Z$. Thus $F(Z)$ is a retract of
$F(A_Z)=0$. Apply Lemma~\ref{lem-lin-raw-coinduced-test} and
Theorem~\ref{thm-lin-raw-criterion} for the counit assertion.
\end{proof}

\subsection{Proof of Corollary~\ref{cor-lin-raw-test}}

\begin{proof}
The scalar morphism modules of $k[A]$ are free, and the normalization
is the hypothesis that the nerve of $A$ has the $k$-homology of a
point. In case (a), the acyclic embedding constructed in the proof of
Theorem~\ref{thm-lin-test} is split at $b$ by projection onto its
summand indexed by the full cosieve $A/b$ and the forgetful functor
$A/b\to A$. In case (b), the free basis of
$J(b)=\ker(k[I(b)]\to k)$ consists of the $x-e_0(b)$ with
$x\ne e_0(b)$. Projection onto the $e_1(b)-e_0(b)$ coordinate splits
$k\to J(b)$, and its tensor with $X(b)$ splits the evaluated
embedding of $X$. Its acyclicity was proved there on representables
and then on their resolutions. Theorem~\ref{thm-lin-raw-split}
therefore applies in (a) and (b).

In case (c), coinduction for $k[A]$ is exactly
$C_a(U)(b)=\operatorname{Map}(A(a,b),U)$. An arbitrary family of
these modules can be grouped by its object index:
\[
 \prod_i C_{a_i}(U_i)
 =\prod_{a\in A} C_a\left(\prod_{i:a_i=a}U_i\right).
\]
The empty product of modules is zero. Hypothesis (c) makes the
displayed product acyclic, and
Lemma~\ref{lem-lin-raw-coinduced-test} applies. Weak test categories
satisfy (a), and the cited groups satisfy (c), as already established
in their respective proofs.
\end{proof}

Hubert proves the corresponding Quillen equivalence for a free
integrator on a test category satisfying the strong Whitehead
condition over $\mathbf Z$
\citep[remark following Theorem~5.14, p.~20]{Hubert}.
In that setting weak equivalences are homology isomorphisms and scalar
chain targets are fibrant. The integrator sends every homology
isomorphism to a quasi-isomorphism; applying it to a cofibrant
replacement of the right-adjoint image therefore compares his
derived counit with the ordinary counit by a quasi-isomorphism.
Thus his Quillen equivalence also gives the ordinary counit assertion.
Corollary~\ref{cor-lin-raw-test} allows
every projective integrator, every commutative coefficient ring, and
every weak test category.

\subsection{Pure evaluations and scalar coresolutions}

A scalar module $E$ is \emph{pure-injective} if maps to $E$ extend
across pure scalar monomorphisms. The character module
$V^+=\Hom_{\mathbf Z}(V,\mathbf Q/\mathbf Z)$ is pure-injective:
tensor--Hom adjunction turns the extension problem into extension of
a homomorphism of abelian groups to the injective group
$\mathbf Q/\mathbf Z$.

\begin{lemma}\label{lem-lin-raw-pure-coefficients}
If every object admits an objectwise pure acyclic embedding, then
\[
 F\left(\prod_i C_{x_i}(E_i)\right)=0
 \quad\text{whenever all }E_i\text{ are pure-injective over }k.
\]
\end{lemma}

\begin{proof}
For $Z=\prod_iC_{x_i}(E_i)$, its identity corresponds to maps
$Z(x_i)\to E_i$. Pure injectivity extends each of these maps to
$A_Z(x_i)$. Coinduction assembles the extensions into a retraction
$A_Z\to Z$, exactly as in Theorem~\ref{thm-lin-raw-split}.
\end{proof}

\begin{lemma}[From projective to arbitrary coefficients]
\label{lem-lin-raw-all-coefficients}
For a fixed family $(x_i)$, if $F\Gamma_{(x_i)}((Q_i))=0$ for every
family of projective scalar modules, then
$F\Gamma_{(x_i)}((U_i))=0$ for every family of scalar modules.
\end{lemma}

\begin{proof}
Choose componentwise free epimorphisms $Q_i\to U_i$ and put
$\Omega U_i=\ker(Q_i\to U_i)$. Exactness of $\Gamma$, proved in
Lemma~\ref{lem-lin-raw-coinduced-test}, gives a short exact sequence
whose middle term is $F$-acyclic. Its derived triangle gives
\[
 F\Gamma((U_i))\simeq F\Gamma((\Omega U_i))[1].
\]
In particular its degree-zero homology vanishes, since $F$ is
connective. For a fixed $n\ge1$, iterate the construction exactly
$n$ times to obtain
\[
 H_nF\Gamma((U_i))\simeq H_0F\Gamma((\Omega^nU_i))=0.
\]
This is a finite dimension shift for each degree; no infinite
resolution totalization or exchange with a product is involved.
\end{proof}

\begin{theorem}[A finite pure-injective coresolution range]
\label{thm-lin-raw-pure-bound}
Suppose every object admits an objectwise pure acyclic embedding.
Assume there is an integer $d\ge0$ such that every projective scalar
module $Q$ admits an ordinary exact sequence
\[
 0\longrightarrow Q\longrightarrow E^0\longrightarrow\cdots
              \longrightarrow E^d\longrightarrow0
\]
with each $E^j$ pure-injective. The sequence itself need not be pure
exact. Then all products $\prod_iC_{x_i}(U_i)$ with arbitrary scalar
coefficients are $F$-acyclic. Under unit normalization the ordinary
counit of every projective integrator is a quasi-isomorphism on every
connective target.
\end{theorem}

\begin{proof}
For a family of projective coefficients choose such length-$d$
coresolutions componentwise. The exact functor $\Gamma$ gives a
length-$d$ ordinary coresolution of their coinduced product. Each
term is acyclic by Lemma~\ref{lem-lin-raw-pure-coefficients}.
Starting at the last term and using the short exact sequence
triangles proves acyclicity of every successive kernel, hence of
the original coinduced product, including its zeroth homology.
Lemma~\ref{lem-lin-raw-all-coefficients} removes the projectivity
restriction on the coefficients. The counit follows from
Lemma~\ref{lem-lin-raw-coinduced-test}.
\end{proof}

\begin{corollary}[Noetherian rings of finite Krull dimension]
\label{cor-lin-raw-noetherian}
Let $k$ be commutative noetherian of finite Krull dimension. If every
object admits an objectwise pure acyclic embedding, then every product
of coinduced modules with arbitrary scalar coefficients is acyclic.
With unit normalization, every projective integrator has a
quasi-isomorphic ordinary counit on every connective target.
\end{corollary}

\begin{proof}
Put $d=\dim k$. Nakamura and Yoshino construct ordinary exact
length-$d$ pure-injective coresolutions for flat modules
\citep[Theorem~9.2 and Remark~9.3, pp.~432--433]{NakamuraYoshino}.
Projective scalar modules are flat, so
Theorem~\ref{thm-lin-raw-pure-bound} applies. The final arbitrary
coefficients are supplied by Lemma~\ref{lem-lin-raw-all-coefficients};
they do not require individual finite-dimensional coresolutions.
\end{proof}

\subsection{Descent along a pure scalar extension}
\label{sec-lin-raw-scalar-descent}

The following argument transfers vanishing of coinduced products along
a pure scalar extension. The coefficient module and the scalar morphism
modules are part of the descent data. Neither flatness of the scalar
extension nor normalization over the smaller ring is needed.

\begin{lemma}[Countable pure subrings]
\label{lem-lin-raw-countable-subring}
Every commutative unital ring $k$ contains a countable pure unital
subring $s$. One may require $s$ to contain any prescribed countable
subset of $k$.
\end{lemma}

\begin{proof}
Start with the unital subring $s_0$ generated by the prescribed subset.
Inductively, there are only countably many finite systems of linear
equations with coefficients and constants in $s_n$. For each such
system solvable in $k$, choose one solution in $k$. Let $s_{n+1}$ be
the unital subring generated by $s_n$ and all the coordinates of the
chosen solutions. It is countable. Put $s=\bigcup_{n\ge0}s_n$.
Every finite system over $s$ appears over some $s_n$ and, if solvable
in $k$, has a solution in $s_{n+1}$. The finite-equation criterion for
purity therefore makes $s\hookrightarrow k$ a pure monomorphism of
$s$-modules; see \citet[Theorem~10.82.3, Tag~058K]{StacksPurity}.
\end{proof}

\begin{lemma}[The countable scalar bound]
\label{lem-lin-raw-countable-pure-bound}
If $s$ is a countable ring, every $s$-module $U$ admits a pure exact
sequence
\[
 0\longrightarrow U\longrightarrow E^0\longrightarrow E^1
   \longrightarrow0
\]
with $E^0$ and $E^1$ pure-injective. The bound is uniform in $U$.
\end{lemma}

\begin{proof}
The countable case of the Gruson--Jensen pure-global-dimension theorem
has this conclusion; an authorial proof is given in
\citet[Corollary~7.44 and Theorem~7.47, pp.~154--155]{JensenLenzing}.
More explicitly, take the character evaluation $U\to U^{++}$, which
is pure with pure-injective target, as verified in the proof of
Theorem~\ref{thm-lin-raw-finite-hom}. Over a countable ring a pure
quotient of a pure-injective module is pure-injective by the cited
Corollary~7.44. Thus $E^0=U^{++}$ and $E^1=U^{++}/U$ give the
required sequence.
\end{proof}

\begin{theorem}[Pure scalar descent]
\label{thm-lin-raw-pure-descent}
Let $s\subseteq k$ be a pure unital inclusion of commutative rings,
where $s$ is countable. Let $R_s$ be a small $s$-linear category
whose scalar morphism modules $R_s(x,y)$ are projective, and let
$D_s$ be a left $R_s$-module whose evaluations $D_s(x)$ are
projective $s$-modules. Set
\[
 R_k=k\otimes_sR_s,\qquad D_k=k\otimes_sD_s,
 \qquad \M_r=\operatorname{Fun}_r(R_r^{\mathrm{op}},
                                      \operatorname{Mod}r),
 \quad r=s,k,
\]
and write
\[
 F_r(X)=D_r\otimes_{R_r}^{\LL}X,\qquad
 L=k\otimes_s-:\M_s\rightleftarrows\M_k:U.
\]
Suppose every $Y\in\M_k$ admits an objectwise $k$-pure
monomorphism $Y\to A_Y$ with $F_k(A_Y)=0$. Then
\begin{equation}\label{eq-lin-raw-descent-coinduced}
 F_k\left(\prod_i C_{x_i}^k(V_i)\right)=0
 \quad\text{for every family of scalar modules }V_i,
\end{equation}
where $C_x^r(V)(y)=\Hom_r(R_r(x,y),V)$.

Consequently, suppose the right adjoint $\kappa_k$ of
$\varphi_k=D_k\otimes_{R_k}-$ preserves coproducts and the canonical
normalization $F_k(\kappa_k k)\to k[0]$ is invertible. Then the
ordinary counit of every projective integrator over $R_k$ is a
quasi-isomorphism on every connective target. Its actual right
adjoint induces the inverse equivalence of the ordinary
localizations.
\end{theorem}

\begin{proof}
Choose a projective left $R_s$-resolution $B_s\to D_s$.
Its evaluation at $x$ is a resolution by projective $s$-modules,
because a projective $R_s$-module is a retract of a coproduct of
representables and all $R_s(y,x)$ are projective. Since $D_s(x)$
is projective, its augmented resolution is split exact: split the
augmentation, then split the successive surjections onto the
resulting projective kernels. Tensoring with $k$ therefore preserves
this evaluated resolution even if $k$ is not flat over $s$.
The terms of $k\otimes_sB_s$ are projective left $R_k$-modules,
since extension of scalars preserves representables, coproducts,
and retracts. Hence $k\otimes_sB_s\to D_k$ is a projective
$R_k$-resolution.

For $Y\in\M_k$, balancing gives a natural isomorphism of complexes
\begin{equation}\label{eq-lin-raw-derived-restriction}
 B_s\otimes_{R_s}UY
 \ \cong\ U\bigl((k\otimes_sB_s)\otimes_{R_k}Y\bigr).
\end{equation}
On pure tensors it sends $b\otimes y$ to $(1\otimes b)\otimes y$;
its inverse sends $(a\otimes b)\otimes y$ to $b\otimes ay$.
The two balancing relations show that these maps are well-defined
and inverse, and they commute with the differentials. Thus
\begin{equation}\label{eq-lin-raw-derived-scalar-comparison}
 F_s(UY)\simeq U F_k(Y).
\end{equation}

Every $X\in\M_s$ now has the composite embedding
\[
 X\longrightarrow ULX\longrightarrow U A_{LX}.
\]
The first map is objectwise $s$-pure. Indeed, after tensoring an
evaluation with an arbitrary $s$-module $V$, it is the map
$V\otimes_sX(x)\to k\otimes_s(V\otimes_sX(x))$, which is
injective by purity of $s\subseteq k$. The second is also
objectwise $s$-pure: for any $k$-module $M$ there is the natural
identification
\[
 V\otimes_s UM\cong
 U\bigl((k\otimes_sV)\otimes_k M\bigr),
\]
so restriction takes $k$-pure monomorphisms to $s$-pure
monomorphisms. Equation~\eqref{eq-lin-raw-derived-scalar-comparison}
makes $U A_{LX}$ acyclic for $F_s$. Thus every $s$-object has an
objectwise pure acyclic embedding.

We spell out the countable bound's application without assuming any
scalar normalization over $s$. For any family $U_i$ of $s$-modules,
choose the length-one pure-injective coresolutions of
Lemma~\ref{lem-lin-raw-countable-pure-bound}. The functor
$\Gamma^s((U_i))=\prod_iC^s_{x_i}(U_i)$ is exact: each scalar
morphism module is projective, and products of scalar modules are
exact. It gives a short exact sequence
\[
 0\longrightarrow\Gamma^s((U_i))
 \longrightarrow\Gamma^s((E_i^0))
 \longrightarrow\Gamma^s((E_i^1))\longrightarrow0.
\]
Each of the last two objects is acyclic by
Lemma~\ref{lem-lin-raw-pure-coefficients}. In detail, pure
injectivity extends each scalar evaluation map into $E_i^j$
across a pure acyclic embedding, and coinduction assembles the
extensions into a retraction of that embedding. The short exact
sequence triangle therefore makes $F_s\Gamma^s((U_i))=0$.

Extension--restriction adjunction gives natural isomorphisms
\[
 U C_x^k(V)\cong C_x^s(UV),
\]
since $\Hom_k(k\otimes_sR_s(x,y),V)
\cong\Hom_s(R_s(x,y),UV)$. Restriction preserves products.
For $Z=\prod_iC^k_{x_i}(V_i)$ it follows that
\[
 U F_k(Z)\simeq F_s(UZ)
 \simeq F_s\!\left(\prod_iC^s_{x_i}(UV_i)\right)=0.
\]
The exact faithful restriction functor detects acyclicity, proving
\eqref{eq-lin-raw-descent-coinduced}.

Finally $D_k(x)=k\otimes_sD_s(x)$ and the scalar morphism modules
of $R_k$ are projective. Thus the construction and exactness of
both integrator adjoints apply. The stated coproduct and
normalization assumptions and
Lemma~\ref{lem-lin-raw-coinduced-test} give the counit assertion;
Theorem~\ref{thm-lin-raw-criterion} gives the equivalence with its
actual unit and counit.
\end{proof}

\begin{corollary}[A finite projective scalar form of the unit]
\label{cor-lin-raw-unit-scalar-form}
Let $s\subseteq k$ and $R_s$ satisfy the scalar and morphism-module
assumptions of Theorem~\ref{thm-lin-raw-pure-descent}. Let $T_s$
be a right $R_s$-module with finitely generated projective
evaluations, and put $T_k=k\otimes_sT_s$. Define
$\kappa_r(V)=T_r\otimes_rV$. Suppose $\M_k$ has a cocontinuous
$k$-bilinear monoidal product with unit $T_k$, a full acyclic
interval, and canonical unit normalization for the left adjoint
$\varphi_k$ of $\kappa_k$. Then every projective integrator for
$\varphi_k$ has a quasi-isomorphic ordinary counit on every
connective target.

No monoidal product on $\M_s$ or projection formula relating two
monoidal products is required.
\end{corollary}

\begin{proof}
Put $D_r(x)=\Hom_r(T_r(x),r)$, with the left action dual to that
of $T_r$. Finite projectivity gives
\[
 \Hom_{\M_r}(X,T_r\otimes_rV)
 \cong\Hom_r(D_r\otimes_{R_r}X,V),
\]
by applying scalar duality at each object and imposing the
naturality relations. Hence $\varphi_r=D_r\otimes_{R_r}-$.
The same finite projectivity gives the natural identification
$D_k\cong k\otimes_sD_s$, and all evaluations of $D_s$ are
projective. The functor $\kappa_k$ is exact and preserves
coproducts, as can be checked at each object.

Write $\alpha:T_k\to J$ for the interval. Cocontinuity and
$k$-bilinearity identify the functor $J\otimes-$ with its
extension to scalar copowers: naturally in a scalar module $V$,
\[
 J\otimes(X\otimes_kV)\cong(J\otimes X)\otimes_kV.
\]
Here $\otimes_kV$ is the external scalar tensor, and the unmarked
tensor is the given internal monoidal product. To verify the
isomorphism, first take $V$ free, when it follows from preservation
of coproducts, and then use a free presentation of $V$ and
preservation of cokernels. Under it the interval map for
$X\otimes_kV$ is the scalar tensor of the interval map for $X$.
Universal monicity of the interval therefore makes
$X\to J\otimes X$ objectwise $k$-pure. Its target is acyclic
by the full interval hypothesis. The preceding theorem applies.
\end{proof}

\begin{corollary}[Ordinary presheaves over every ring]
\label{cor-lin-raw-ordinary-presheaves}
Let $A$ be any small ordinary category and $k$ any commutative ring.
Equip $\M=\operatorname{Fun}(A^{\mathrm{op}},\operatorname{Mod}k)$
with the pointwise tensor product, let $\kappa$ be the constant
presheaf functor, and put
$F=\LL\operatorname{colim}_{A^{\mathrm{op}}}$.
Assume canonical unit normalization $F(\kappa k)\to k[0]$ and a
full acyclic interval. Then, for every projective integrator,
its ordinary right adjoint induces the inverse equivalence
\[
 \M[W^{-1}]\simeq D_{\ge0}(k),
 \qquad W=F^{-1}(\{\text{isomorphisms}\}),
\]
and its unreplaced counit is a quasi-isomorphism on every connective
target. The integrator may have infinitely generated projective
terms.
\end{corollary}

\begin{proof}
Choose a countable pure unital subring $s\subseteq k$ by
Lemma~\ref{lem-lin-raw-countable-subring}. Let $R_s=s[A]$ be the
linearization of $A$ and $D_s$ the constant left module with value
$s$. Its morphism modules are free and the values of $D_s$ are
projective. Base change gives $R_k=k[A]$ and the constant left
module $D_k$. The coend $D_r\otimes_{R_r}X$ is precisely
$\operatorname{colim}_{A^{\mathrm{op}}}X$, and its right adjoint
is the constant presheaf functor, which is exact and preserves
coproducts. The pointwise interval gives objectwise pure acyclic
embeddings: apply universal monicity to $X\otimes_k V$ and
evaluate at each object. Theorem~\ref{thm-lin-raw-pure-descent}
now proves the assertion, including its scope for every chosen
projective integrator.
\end{proof}

\subsection{An interval represented at a projective stage}
\label{sec-lin-raw-filtered-interval}

\begin{lemma}\label{lem-lin-raw-pure-unit-projective}
A pure scalar monomorphism $u:k\to P$ into a projective
$k$-module has a scalar retraction.
\end{lemma}

\begin{proof}
Choose a split inclusion $P\hookrightarrow k^{(I)}$.
The image of $u(1)$ has finitely many nonzero coordinates
$a_1,\ldots,a_m$. Put $\mathfrak a=(a_1,\ldots,a_m)$.
After tensoring with $k/\mathfrak a$, the image of $u$ in the
free module is zero. The inclusion of $P$ remains split, so
$u\otimes k/\mathfrak a$ is itself zero. Purity says this map
is injective; hence $k/\mathfrak a=0$. Choose $b_j$ with
$\sum_jb_ja_j=1$. The functional on the free module taking those
coordinates to $b_j$ and the other coordinates to zero restricts
to a retraction of $u$ on $P$.
\end{proof}

\begin{proposition}[Filtered projective interval stages]
\label{prop-lin-raw-filtered-interval}
Retain the ringoid and scalar adjunction setting of
Section~\ref{sec-lin-raw}, and suppose the monoidal structure has
specified pointwise identifications
\[
 \one(x)=k,\qquad (X\otimes Y)(x)=X(x)\otimes_kY(x)
\]
compatible with the unit constraints. Let $\alpha:\one\to J$
be a full acyclic interval. Assume
\[
 J\cong\operatorname*{colim}_{i\in I}P_i
\]
for a small filtered category $I$, with every $P_i(x)$ projective
as a scalar module, and assume $\alpha$ factors through
$\alpha_{i_0}:\one\to P_{i_0}$ at one stage.
Then every product of coinduced modules with arbitrary scalar
coefficients is $F$-acyclic. Under unit normalization every
projective integrator has a quasi-isomorphic ordinary counit on
every connective target.

In particular, the hypothesis on the stages holds if the $P_i$
are projective right $R$-modules; they need not be finitely
generated. If the unit is finitely presented, factorization of
$\alpha$ holds for any such filtered presentation of $J$.
\end{proposition}

\begin{proof}
Replace the indexing category by $I'=(i_0\downarrow I)$.
This category is filtered, and its target functor to $I$ is
cofinal. Indeed finite diagrams with a specified arrow from
$i_0$ admit compatible cones by filteredness of $I$, including
the coequalization of the finitely many compatibility relations.
For every $j\in I$, the comma category of arrows from $j$ to
this target functor is likewise nonempty and filtered: use a
cone on $j$, $i_0$, and the finitely many specified arrows.
It is therefore connected, which gives cofinality. We may thus
index the presentation by $I'$, with compatible maps
$\alpha_i:\one\to P_i$ inducing $\alpha$.

The scalar map $\alpha(x):k\to J(x)$ is pure. To see this,
apply universal monicity of the interval to the external scalar
copower $\one\otimes_kV$, for any scalar module $V$, and evaluate
at $x$. Its value is $k\otimes_kV=V$, so the resulting map is
$V\to J(x)\otimes_kV$. Since the composite
$k\xrightarrow{\alpha_i(x)}P_i(x)\to J(x)$ is pure, each
$\alpha_i(x)$ is pure as well: after any scalar tensor, an
injective composite has injective first map. By
Lemma~\ref{lem-lin-raw-pure-unit-projective}, each
$\alpha_i(x)$ splits over $k$.

Let $Z=\prod_tC_{x_t}(V_t)$ with arbitrary scalar coefficients.
For every $i$ the map $Z\to P_i\otimes Z$ is objectwise split.
It is in fact split in $\M$: the projection of $Z$ to its
$t$th coinduced factor corresponds to a scalar map
$Z(x_t)\to V_t$. Compose it with an evaluation retraction of
$Z(x_t)\to(P_i\otimes Z)(x_t)$. Coinduction and then the
product assemble these maps into a retraction
$P_i\otimes Z\to Z$. Consequently
\[
 H_nF(Z)\longrightarrow H_nF(P_i\otimes Z)
\]
is injective for every $n\ge0$ and every $i$. These monomorphisms
are compatible with the transition maps, because the
$\alpha_i$ are compatible; no compatibility of the chosen
retractions is needed.

The functors $H_nF$ commute with filtered colimits. A fixed
projective left resolution $B\to D$ computes $F$ by
$B\otimes_R-$, each of whose terms preserves colimits;
filtered colimits of scalar modules are exact and therefore
commute with the homology of this complex. Pointwise tensor
also commutes with the presentation of $J$. Taking the filtered
colimit of the preceding monomorphisms, and using exactness of
that colimit, gives
\[
 H_nF(Z)\lhook\joinrel\longrightarrow
 \operatorname*{colim}_{i\in I'}H_nF(P_i\otimes Z)
 \cong H_nF(J\otimes Z)=0.
\]
Here the colimit of the constant source is $H_nF(Z)$ because
$I'$ is nonempty and filtered. The last equality is the full
acyclic interval condition. This proves acyclicity of $Z$ in
every degree. Under normalization the counit conclusion is
Lemma~\ref{lem-lin-raw-coinduced-test}.

If each $P_i$ is projective as an $R$-module, its evaluations
are scalar-projective by the local projectivity of $R$.
Finally finite presentation of $\one$ makes
$\Hom_{\M}(\one,-)$ commute with filtered colimits, so a map
from $\one$ into the displayed colimit is represented at one
stage. These observations prove the last assertions.
\end{proof}

\subsection{Finite projective scalar morphism modules}

\begin{lemma}\label{lem-lin-raw-purity-tor}
A monomorphism $M\to N$ of right $R$-modules is called $R$-pure if
$L\otimes_R M\to L\otimes_R N$ is injective for every left
$R$-module $L$. Products of $R$-pure monomorphisms are $R$-pure.
Moreover an $R$-pure monomorphism induces monomorphisms
\[
 \operatorname{Tor}_n^R(D,M)\longrightarrow
                  \operatorname{Tor}_n^R(D,N)\qquad(n\ge0)
\]
for every left module $D$.
\end{lemma}

\begin{proof}
We use the finite-equation criterion for purity, in its ringoid form.
For scalar modules it is \citet[Theorem~10.82.3, Tag~058K]{StacksPurity};
the following argument records the extension to matrices between
representables. The criterion says that every finite
system of $R$-linear equations with constants in $M$, whose unknowns
have specified object components, has a solution in $M$ whenever
it has one in $N$. To obtain this criterion from tensor purity,
tensor with the left module presented by the transpose of the
finite matrix of coefficients. Its cokernel identifies the given
constants modulo solutions, so tensor injectivity is exactly the
required implication. Conversely every element of a tensor product,
and every witness that its image vanishes, involves finitely many
elements and finitely many balancing relations. Their coefficient
matrix gives such a finite system; a solution in $M$ proves that
the original tensor element was already zero. This also proves
the criterion for a ringoid, where the matrix entries are morphisms
between the finitely many specified objects.

Now suppose a finite system with constants in $\prod_iM_i$ has a
solution in $\prod_iN_i$, and each $M_i\to N_i$ is pure. Its
projection to each factor has a solution in $M_i$. Choose those
solutions and assemble each of the finitely many unknowns
coordinatewise. This is a solution in $\prod_iM_i$, proving product
purity by the criterion.

For the Tor assertion choose a projective left resolution of $D$
and write $\Omega^nD$ for its $n$th syzygy. For $n\ge1$ dimension
shifting and the short exact sequence
$0\to\Omega^nD\to P_{n-1}\to\Omega^{n-1}D\to0$ give a natural
injection
\[
 \operatorname{Tor}_n^R(D,M)\simeq
 \operatorname{Tor}_1^R(\Omega^{n-1}D,M)
                  \lhook\joinrel\longrightarrow\Omega^nD\otimes_R M.
\]
The corresponding diagram for $M\to N$ has injective right
vertical map by purity. Its left vertical map is therefore
injective too. Degree zero is the definition of purity.
\end{proof}

\begin{theorem}\label{thm-lin-raw-finite-hom}
Suppose each scalar morphism module $R(x,y)$ is finitely generated
projective, and every object admits an objectwise pure acyclic
embedding. Then every product $\prod_i C_{x_i}(U_i)$ is acyclic
for arbitrary scalar coefficients. Under canonical unit
normalization, every projective integrator has quasi-isomorphic
ordinary counit on every connective target. This holds over every
commutative scalar ring.
\end{theorem}

\begin{proof}
Every scalar module $U$ has a pure monomorphism into a pure-injective
module: take its character evaluation $U\to U^{++}$. To check
purity explicitly, its character dual $U^{+++}\to U^+$ has the
section given by character evaluation of $U^+$, by the evaluation
identity. Tensor--Hom adjunction shows that the character dual of
$V\otimes U\to V\otimes U^{++}$ is surjective for every $V$.
The cogenerator property of $\mathbf Q/\mathbf Z$ makes this
tensor map injective. The target $U^{++}$ is a character module
and therefore pure-injective.

Put $L_x(y)=\Hom_k(R(x,y),k)$, a right $R$-module. Finite
projectivity gives the natural identification
$C_x(U)=L_x\otimes_k U$. If $U\to E$ is a scalar pure
monomorphism, then $C_x(U)\to C_x(E)$ is $R$-pure: tensoring with
a left module $L$ identifies it with
\[
 (L\otimes_R L_x)\otimes_k U\longrightarrow
                     (L\otimes_R L_x)\otimes_k E,
\]
which is monic by scalar purity. Choose pure-injective embeddings
$U_i\to E_i$. By Lemma~\ref{lem-lin-raw-purity-tor} their product
gives an $R$-pure monomorphism
\[
 Z=\prod_iC_{x_i}(U_i)\longrightarrow
                         Z'=\prod_iC_{x_i}(E_i).
\]
Lemma~\ref{lem-lin-raw-pure-coefficients} makes $F(Z')=0$.
The Tor monomorphisms in Lemma~\ref{lem-lin-raw-purity-tor} now
inject every homology group of $F(Z)$ into zero. The counit
conclusion follows from Lemma~\ref{lem-lin-raw-coinduced-test}.
\end{proof}

\subsection{A degreewise finite projective resolution}

\begin{theorem}[The $\mathrm{FP}_{\infty}$ range]
\label{thm-lin-raw-fpinfty}
Suppose every object admits an objectwise pure acyclic embedding, and
suppose the left coefficient module $D$ has a projective resolution
$A_\bullet\to D$ in which each $A_n$ is a retract of a finite
coproduct of left representables. Then every product
$\prod_iC_{x_i}(U_i)$, with arbitrary scalar coefficients, is acyclic.
Under unit normalization the ordinary counit is a quasi-isomorphism
for every projective integrator $B_\bullet\to D$, whether or not its
own terms are finitely generated. The assertion holds over every
commutative $k$, and $A_\bullet$ need not have finite length.
\end{theorem}

\begin{proof}
Fix $x\in R$ and form the cochain complex
\[
 K_x^n=\Hom_{R\text{-}\operatorname{Mod}}(A_n,R(x,-)),
 \qquad \delta^n(f)=f\circ d_{n+1}.
\]
Each $K_x^n$ is projective over $k$: this is $R(x,y)$ for
$A_n=R(y,-)$ and follows for general $A_n$ by finite sums and
retracts. Evaluation on a representable gives natural isomorphisms
\begin{equation}\label{eq-lin-raw-finite-duality}
 A_n\otimes_R C_x(U)\simeq\Hom_k(K_x^n,U).
\end{equation}
Finite sums and retracts extend that isomorphism to $A_n$, naturally
in its maps; consequently it identifies the differentials too.
The transpose complex $\Hom_k(K_x^\bullet,U)$ therefore computes
$F(C_x(U))$.

By Lemma~\ref{lem-lin-raw-pure-coefficients}, this transpose is
acyclic for every pure-injective $U$. Taking the injective scalar
cogenerator $\Hom_{\mathbf Z}(k,\mathbf Q/\mathbf Z)$ shows that
$K_x^\bullet$ is itself acyclic. Let $Z^n=\ker\delta^n$. Thus
$Z^0=0$ and
\begin{equation}\label{eq-lin-raw-pure-cycles}
 0\longrightarrow Z^n\longrightarrow K_x^n
                  \longrightarrow Z^{n+1}\longrightarrow0
\end{equation}
is exact for every $n\ge0$. These sequences are pure. Indeed, for
$n\ge1$, a map $f:Z^n\to E$ to a pure-injective module gives a cycle
$f\delta^{n-1}$ in the transpose complex. Its acyclicity yields
$g:K_x^n\to E$ with $g\delta^{n-1}=f\delta^{n-1}$, so $g$ extends
$f$. For $n=0$ this is immediate. In particular the extension property
holds for all character modules $V^+$. Tensor--Hom adjunction and
the cogenerator property of $\mathbf Q/\mathbf Z$ then imply that
$V\otimes Z^n\to V\otimes K_x^n$ is injective for every $V$.

Each $Z^n$ is flat. To see the required elementary fact, place its
pure inclusion into the flat module $K_x^n$ in the tensor square
associated to an injection $V'\to V$. The horizontal maps are
injective by purity and the right vertical map by flatness of
$K_x^n$, so the left vertical map is injective too. Taking the sum
of \eqref{eq-lin-raw-pure-cycles}, and using $Z^0=0$, gives
\[
 0\longrightarrow Z\longrightarrow P\longrightarrow Z
       \longrightarrow0,
 \qquad Z=\bigoplus_{n\ge0}Z^n,\quad
 P=\bigoplus_{n\ge0}K_x^n,
\]
where $Z$ is flat and $P$ is projective. The periodic flat module
theorem of Benson and Goodearl makes $Z$ projective
\citep[Theorem~2.5, p.~50]{BensonGoodearl}. Every $Z^n$ is therefore
projective, as a direct summand of $Z$. All the sequences
\eqref{eq-lin-raw-pure-cycles} split, making $K_x^\bullet$
contractible. Explicitly, in splittings
$K_x^n=Z^n\oplus Z^{n+1}$ the differential is
$(z,w)\mapsto(w,0)$ and the contraction is $(z,w)\mapsto(0,z)$.
Transposing gives a contraction of \eqref{eq-lin-raw-finite-duality}
for every coefficient module $U$.

Finally $A_n\otimes_R-$ commutes with arbitrary products, being a
retract of a finite sum of evaluations. Hence
\[
 A_\bullet\otimes_R\prod_iC_{x_i}(U_i)
     \simeq\prod_i\bigl(A_\bullet\otimes_R C_{x_i}(U_i)\bigr).
\]
Products of scalar modules are exact, so this complex is acyclic.
It computes $F$ independently of the originally chosen integrator
$B$. Lemma~\ref{lem-lin-raw-coinduced-test} proves the last assertion.
\end{proof}

\subsection{Finiteness supplied by the embedding functor}

\begin{proposition}\label{prop-lin-raw-product-functor}
Suppose a $k$-linear functor $K:\M\to\M$ preserves coproducts,
cokernels, and products, and there is a natural monomorphism
$\alpha_X:X\to KX$ with $F(KX)=0$. Then every $\alpha_X$ is
objectwise split. Consequently Theorem~\ref{thm-lin-raw-split}
applies. Exactness of $K$ is not required.
\end{proposition}

\begin{proof}
For $x\in R$, set $L_x(a)=(K R(-,a))(x)$. Evaluation of the images
under $K$ of maps $R(-,a)\to X$ gives a balanced pairing and a
natural map
$L_x\otimes_R X\to(KX)(x)$. It is an isomorphism on right
representables and hence on all their coproduct presentations,
because $K$ preserves coproducts and cokernels. Thus it is an
isomorphism for all $X$.

We record why product preservation implies that $L_x$ is finitely
presented. For any left module $L$ whose tensor functor preserves
products, index a product of right representables $R(-,a_i)$ by all
pairs $(a_i,\ell_i)$ with $\ell_i\in L(a_i)$. The tuple $(\ell_i)$
lifts through
\[
 L\otimes_R\prod_iR(-,a_i)\ \longrightarrow\ \prod_iL(a_i).
\]
Such a lift is a finite sum $\sum_{j=1}^m\ell'_j\otimes w_j$.
Its coordinate identities express all elements of $L$ in terms of
the finitely many $\ell'_j$, so they generate $L$. Choose an
epimorphism $T\to L$ with $T$ a finite representable sum and kernel
$H$. Index a second product by all pairs $(a_i,h_i)$ with
$h_i\in H(a_i)$. Since $T\otimes_R-$ preserves products, their
tuple lifts to an element $z\in T\otimes_R\prod_iR(-,a_i)$.
Its image in $L\otimes_R\prod_iR(-,a_i)$ is zero, by injectivity
of the product comparison for $L$. Right exactness in the left
variable writes $z$ as the image of a finite sum
$\sum_jh'_j\otimes v_j$ in $H\otimes_R\prod_iR(-,a_i)$.
Coordinates show that the finitely many $h'_j$ generate $H$.
This is a finite presentation of $L$. Applying the argument to
$L_x$ proves its finite presentation.

Under the tensor description, $\alpha_X(x)$ is induced by a left
module map $u_x:R(x,-)\to L_x$, first on representables and then on
their presentations. Its tensor with every right module is monic,
so it is pure. Its quotient $V_x$ is finitely presented: lift the
map from the projective $R(x,-)$ to a finite free presentation of
$L_x$ and add that one representable to the relation module.
A pure exact sequence with finitely presented quotient splits
\citep[Lemma~10.82.4, Tag~058L, for scalar modules]{StacksPurity}.
Here the same finite-equation proof applies over the ringoid: lift a
finite set of generators of $V_x$ to $L_x$. Their finite relations
are a finite linear system with constants in $R(x,-)$ and a solution
in $L_x$. Tensoring with the right module presented by the transpose
of the relation matrix shows, by purity, that the system has a
solution in $R(x,-)$. Subtract that solution from the lifts; they
now satisfy every relation and define a section of $L_x\to V_x$.
We obtain a retraction $L_x\to R(x,-)$ of $u_x$. Tensor it with
$X$ to split $\alpha_X(x)$. These retractions need not be natural
in $x$, which is precisely the scope of
Theorem~\ref{thm-lin-raw-split}.
\end{proof}

\subsection{An outer connective-chain category}

\begin{theorem}\label{thm-lin-raw-outer-chain}
Let $R$ have projective scalar morphism modules and let
$\N=\operatorname{Mod}\!-\!R$ have exact scalar functor
$\kappa_{\N}$ with adjoints
$\varphi_{\N}\dashv\kappa_{\N}\dashv\psi_{\N}$. Assume the
canonical map $\LL\varphi_{\N}(\kappa_{\N}k)\to k[0]$ is
invertible. Put
\[
 \M=\Ch_{\ge0}(\N),\qquad
 \kappa_{\M}U=\kappa_{\N}U[0],\qquad
 \varphi_{\M}=\varphi_{\N}H_0.
\]
Present $\M$ by the compact projective generators
$Q_{a,0}=R(-,a)[0]$ and $Q_{a,m}=D_m(R(-,a))$, $m\ge1$,
and let $S$ be their full small $k$-linear category. Then every
projective integrator for the left $S$-module
$D(s)=\varphi_{\M}Q_s$ has quasi-isomorphic ordinary counit on
every connective scalar complex. No tensor or interval assumption
is needed for this assertion.
\end{theorem}

\begin{proof}
The identification
$\Hom_{\M}(Q_{a,m},X)=X_m(a)$ proves that these are compact
projective generators. Restricted Yoneda gives an equivalence with
right $S$-modules: presentations by their coproducts prove full
faithfulness, and a representable presentation of a right $S$-module
gives a realizing cokernel. Each $S(s,t)$ is zero or one of the
projective scalar morphism modules of $R$. The scalar adjunctions
are
\[
 \varphi_{\N}H_0\dashv\kappa_{\N}(-)[0]
       \dashv\psi_{\N}\operatorname{ev}_0,
\]
so the construction of Proposition~\ref{prop-lin-raw-construction}
applies.

We need the arbitrary-ring form of
Lemma~\ref{lem-lin-chain-derived}. The same proof gives
\begin{equation}\label{eq-lin-raw-outer-derived}
 \LL\varphi_{\M}(X)\simeq\LL\varphi_{\N}(X),
\end{equation}
where the right side is evaluated on the outer $\N$-complex.
Indeed, resolve $X$ in the abelian chain category by projective
chain objects $A_r$. Their terms and their $H_0$ are projective
in $\N$, and their positive homology vanishes. The two augmentations
of the finite-diagonal bicomplex $(A_r)_m$ give quasi-isomorphisms
from its total complex to $X$ and to $H_0(A_\bullet)$.
Both latter projective computations therefore give
\eqref{eq-lin-raw-outer-derived}, compatibly with scalar counits.
In particular an outer contractible complex is annihilated.

Let $C_a(U)(b)=\Hom_k(R(a,b),U)$. The right adjoint of
$X\mapsto X_m(a)$ is $D_{m+1}(C_a(U))$, since a map into this disk
is determined by its degree-$m$ component. Thus the coinduced
$S$-module at $(a,m)$ corresponds to this outer disk. Products of
these disks are contractible: take the products of their
contracting homotopies degree by degree. Their identity
$dh+hd=1$ survives coordinatewise, without an exactness assumption
on products. Consequently every product of coinduced $S$-modules
is annihilated by \eqref{eq-lin-raw-outer-derived}.

The same equation identifies the unit normalization for $\M$
with the assumed one for $\N$. Lemma~\ref{lem-lin-raw-coinduced-test}
now proves the counit assertion for every chosen projective
integrator. In this application scalar normalization beyond $k$
also follows from exact sums in the module category, but the
counit criterion already requires only its value at $k$.
\end{proof}

\begin{proposition}\label{prop-lin-raw-infinite-amplitude}
If $k\ne0$, canonical unit normalization and acyclic embeddings
$X\to A_X$ for every $X$ imply that the left coefficient module
$D$ has infinite flat and projective dimension. If
$S(X)=\coker(X\to A_X)$, then
\[
 F(S^n\kappa k)\simeq k[n],\qquad
 \operatorname{Tor}_n^R(D,S^n\kappa k)\simeq k\ne0
 \quad(n\ge0).
\]
\end{proposition}

\begin{proof}
The short exact sequence triangle gives $F(SX)\simeq F(X)[1]$.
Iterate from $F(\kappa k)=k[0]$. Taking homology gives the displayed
nonvanishing in every degree, which excludes finite flat dimension
and hence finite projective dimension. This uses the
cokernel; its description as a quotient tensor is unnecessary.
\end{proof}

\section{The two-component abelian category}\label{sec-lin-two-component}

This section proves Theorem~\ref{thm-lin-double-dual}, including the
existence assertions needed later.

\subsection{The coefficient functor}

Write $V^*=\Hom_k(V,k)$ and identify $V$ with its image under the
evaluation map into $V^{**}$. The latter map is injective because
linear functionals separate vectors. Double dualization and its
quotient $E$ are additive $k$-linear functors. Every short exact
sequence of vector spaces is split, so $E$ is exact. For finite
dimensional $V$ the evaluation map is an isomorphism, giving $E(V)=0$.

For later use we verify directly that $E(k^{(\mathbb N)})\ne0$.
Put $V=k^{(\mathbb N)}$, so $V^*=k^{\mathbb N}$. The constant
sequence with value $1$ is not finitely supported; hence
$k^{\mathbb N}/k^{(\mathbb N)}$ is nonzero. Choose a nonzero
functional on this quotient and compose with the quotient map.
The resulting $f\in V^{**}$ is nonzero and vanishes on the
finite-support subspace of $V^*$. If $f$ were evaluation at $v\in V$,
evaluation on the individual coordinate vectors of $V^*$ would force
every coordinate of $v$ to vanish. Then $f$ would vanish, a
contradiction. Thus $[f]\in E(V)$ is nonzero. This argument uses the
ordinary choice of a vector-space basis.
For any infinite-dimensional $U$, choose a countably infinite independent
family and split off its span $V\simeq k^{(\mathbb N)}$. Additivity of
$E$ on this finite direct-sum decomposition makes $E(V)$ a direct
summand of $E(U)$, so $E(U)\ne0$ as well.

\subsection{Kernels, cokernels, and free objects}

For objects $X=(X_0,X_1,b,a)$ and $Y=(Y_0,Y_1,b',a')$, a morphism
$u:X\to Y$ consists of linear maps $u_i:X_i\to Y_i$ satisfying
\[
 u_1b=b'u_0,
 \qquad u_0a=a'E(u_1).
\]
The kernel is formed on $\ker u_0,\ker u_1$; exactness of $E$
identifies $E(\ker u_1)$ with $\ker E(u_1)$ and defines its
$a$-map. The cokernel is formed on $\coker u_0,\coker u_1$;
right exactness of $E$ defines its $a$-map. The two relations
descend in each case. The coimage-to-image map is an isomorphism in
both components, hence an isomorphism in $\N$. Consequently $\N$
is abelian and the forgetful functor
$U:\N\to\Vect_k^2$ is faithful and exact.

Given vector spaces $R,S$, define an object $P(R,S)$ by
\[
 P(R,S)_0=R\oplus E(S),\qquad
 P(R,S)_1=R\oplus S,
\]
\[
 b(r,e)=(r,0),\qquad
 a(e_R,e_S)=(0,e_S),
\]
where additivity identifies $E(R\oplus S)$ with
$E(R)\oplus E(S)$. These maps satisfy both relations. For maps
$f:R\to X_0$ and $g:S\to X_1$, the unique induced morphism
$P(R,S)\to X$ has components
\begin{equation}\label{eq-lin-free-map}
 (f,aE(g)):R\oplus E(S)\to X_0,
 \qquad (bf,g):R\oplus S\to X_1.
\end{equation}
Conversely, the restrictions to $R$ and $S$ of any morphism determine
these components. We have therefore proved the natural bijection
\begin{equation}\label{eq-lin-free-hom}
 \Hom_{\N}(P(R,S),X)
 =\Hom_k(R,X_0)\times\Hom_k(S,X_1).
\end{equation}
Thus $P:\Vect_k^2\to\N$ is left adjoint to $U$.
All vector spaces are projective, so this Hom functor is exact.
Thus $P(R,S)$ is projective. The map $P(X_0,X_1)\to X$ obtained
from two identity maps is epic in each component. This proves that
$\N$ has enough projectives.

\subsection{All limits and colimits}

Products have underlying components $\prod_iX_{i,0}$ and
$\prod_iX_{i,1}$. Their $b$-map is the product of the $b_i$;
the $i$-th component of their $a$-map is
$a_iE(\operatorname{pr}_i)$. Both defining relations can be checked
after projection to a factor. The resulting object has the product
universal property. Products and kernels provide all small limits.

We give a coproduct construction because forming ordinary sums in the
two components would be incorrect. For a family $(X_i)$ put
\[
 L=\bigoplus_iUX_i,\qquad R=\bigoplus_iUPUX_i
 \quad\text{in }\Vect_k^2.
\]
The counits $\epsilon_i:PUX_i\to X_i$ give the first map
$P(R)\to P(L)$. The second is the map adjoint to the family
$UP(\iota_i):UPUX_i\to UP(L)$, where $\iota_i:UX_i\to L$
is the summand inclusion. Thus each summand contributes the
underlying map obtained by applying the free functor to $\iota_i$. Let $Q$ be the coequalizer of these two maps, which
exists as the cokernel of their difference.

A morphism $P(L)\to Z$ amounts by \eqref{eq-lin-free-hom} to a family
of linear maps $UX_i\to UZ$. For this morphism to coequalize the
two maps is precisely for each member of the family to commute with
$a_i,b_i$ and the corresponding structure maps of $Z$. Hence
\[
 \Hom_{\N}(Q,Z)=\prod_i\Hom_{\N}(X_i,Z).
\]
This proves that $Q$ is the coproduct. Coproducts and cokernels
provide all small colimits.

\subsection{Scalar adjoints and their derived functors}

Let $\kappa_{\N}V=(V,0,0,0)$. It is fully faithful and exact by
the componentwise description. A morphism $X\to\kappa_{\N}V$
is a map $X_0\to V$ killing $\operatorname{im}a$; a morphism
$\kappa_{\N}V\to X$ is a map $V\to X_0$ landing in $\ker b$.
These descriptions prove both adjunctions in
Theorem~\ref{thm-lin-double-dual}. In particular $\kappa_{\N}$
preserves products and coproducts.

Set
\[
 P_0(V)=P(V,0)=(V,V,1,0),\qquad
 P_1(V)=P(0,V)=(E(V),V,0,1),\qquad S(V)=(0,V,0,0).
\]
There are exact sequences
\begin{equation}\label{eq-lin-two-exact}
 \begin{split}
 0&\longrightarrow S(V)\longrightarrow P_0(V)
                     \longrightarrow\kappa_{\N}V\longrightarrow0,\\
 0&\longrightarrow\kappa_{\N}E(V)\longrightarrow P_1(V)
                     \longrightarrow S(V)\longrightarrow0.
 \end{split}
\end{equation}
Their exactness is visible in both components. Splicing them, and
then applying the same construction to $E(V)$ and its iterates,
gives a projective resolution with terms
\[
 P_{2r}=P_0(E^rV),\qquad P_{2r+1}=P_1(E^rV).
\]
The odd differential is $(0,1)$ and the positive even differential
is $(1,0)$, with the respective vector spaces identified by these
formulas. The kernels in \eqref{eq-lin-two-exact} establish exactness
at every term. Applying $\varphi_{\N}=\coker a$ gives $E^rV$
in degree $2r$ and zero in degree $2r+1$; all differentials are zero.
This proves \eqref{eq-lin-scalar-homology}. For $r=0$ the canonical
counit is the identity $V\to V$.

\begin{remark}\label{rem-lin-projective-unit}
The unit map $P\to\kappa\varphi P$ for a projective object $P$ is a
weak equivalence if the canonical normalization holds for
$\varphi P$. Normalization only at $k$ proves this when $\varphi P$
is finitely generated projective: the counit for that module is a
retract of a finite direct sum of the counit for $k$. It does not
prove the assertion for arbitrary projective scalar modules.
Indeed, here $P_0(V)$ is projective, $\varphi_{\N}P_0(V)=V$, and
$F(P_0(V))=V[0]$, whereas $H_2(F\kappa_{\N}V)=E(V)$.
For infinite-dimensional $V$ the unit is not a weak equivalence,
although $F\kappa_{\N}k=k[0]$. This identifies the missing
infinite-sum step in the projective-unit argument on cote 134-8,
scan 076, manuscript p.~75 \citep{Grothendieck}.
\end{remark}

Finally, because $E(k)=0$, the maps
$P_1(k)=S(k)\hookrightarrow P_0(k)$ are monomorphisms.
The countable coproduct of copies of this map is
\[
 P_1(k^{(\mathbb N)})\longrightarrow P_0(k^{(\mathbb N)}).
\]
Indeed $P$ is a left adjoint and hence preserves coproducts; its map
has components $(0,1)$ by \eqref{eq-lin-free-map}. Its kernel is
$\kappa_{\N}E(k^{(\mathbb N)})\ne0$. Countable coproducts are
therefore not exact. This completes the proof of
Theorem~\ref{thm-lin-double-dual}.

\subsection{Obstructions to tensoring the two-component category}

The scalar defect also explains why this category cannot itself
carry the tensor needed for the counterexample.

\begin{lemma}[The direction of double-dual strength]
\label{lem-lin-no-dual-contraction}
Fix a vector space $V$ with $E(V)\ne0$, let
$W=k^{(\mathbb N)}$, and write $\epsilon_n:W\to k$ for its
coordinate functionals. There is no linear map
\[
 c:E(V\otimes_kW)\longrightarrow E(V)\otimes_kW
 \quad\text{such that}\quad
 (1\otimes\epsilon_n)c=E(1_V\otimes\epsilon_n)
 \quad\text{for every }n.
\]
Consequently there is no family
$E(V\otimes_kU)\to E(V)\otimes_kU$, natural in $U$ and
the identity at $U=k$. In particular, $\N$ admits no unital
bifunctor with unit $\kappa_{\N}k$ and natural, unit-compatible
component identifications
\[
 (X\star\kappa_{\N}U)_i\cong X_i\otimes_kU
 \qquad(i=0,1).
\]
The last assertion does not require associativity or symmetry.
\end{lemma}

\begin{proof}
Choose $f\in V^{**}$ whose class $e\in E(V)$ is nonzero.
The dual of $V\otimes_kW$ is $\prod_{n\ge0}V^*$.
On its direct-sum subspace define the functional
$(\lambda_n)\mapsto\sum_n f(\lambda_n)$, and extend it
linearly to the full product. Let $u\in E(V\otimes_kW)$
be the class of this extension. The dual of
$1_V\otimes\epsilon_n$ is the inclusion of the $n$th
copy of $V^*$, so
\[
 E(1_V\otimes\epsilon_n)(u)=e\qquad(n\ge0).
\]
Every element of $E(V)\otimes_kW$ has only finitely many
nonzero coordinates. A map $c$ with the asserted identities
would give an element $c(u)$ with every coordinate equal to
$e$, a contradiction. Naturality and the unit value of a
family of maps would imply those same identities.

For the bifunctor assertion, apply its component identifications
to $P_1(V)\star\kappa_{\N}U$. Its structure map $a$ would
be a natural map
$E(V\otimes_kU)\to E(V)\otimes_kU$. The unit isomorphism
is a morphism of $\N$ and the structure map of $P_1(V)$
is the identity, so its value at $U=k$ would be the identity.
The preceding obstruction excludes it.
\end{proof}

\begin{proposition}[A countable scalar factor cannot be exact]
\label{prop-lin-countable-scalar-nonflat}
Suppose $\N$ has an additive monoidal product with unit
$\kappa_{\N}k$, and $\kappa_{\N}$ is strong monoidal.
Then $-\otimes\kappa_{\N}(k^{(\mathbb N)})$ is not exact.
The same statement holds for any additive monoidal product
on $\Ch_{\ge0}(\N)$ with unit $\kappa_{\N}k[0]$ for
which $V\mapsto\kappa_{\N}V[0]$ is strong monoidal.
Neither conclusion assumes symmetry, closedness, or
compatibility with nonscalar copowers.
\end{proposition}

\begin{proof}
Splice the two exact sequences in \eqref{eq-lin-two-exact}
to obtain the natural two-extension
\[
 \delta_V:\quad
 0\longrightarrow\kappa_{\N}E(V)\longrightarrow P_1(V)
 \longrightarrow P_0(V)\longrightarrow\kappa_{\N}V
 \longrightarrow0.
\]
The middle objects are projective and
$\Hom_{\N}(P_1(V),\kappa_{\N}U)=0$, since $P_1(V)$
represents the second component. The two connecting maps
therefore give natural isomorphisms
\[
 \Ext^2_{\N}(\kappa_{\N}V,\kappa_{\N}U)
 \cong\Ext^1_{\N}(S(V),\kappa_{\N}U)
 \cong\Hom_k(E(V),U).
\]
Here $\delta_V$ corresponds to $1_{E(V)}$: the connecting
map is the pushout of the displayed extension along the
chosen map $E(V)\to U$. This is the Yoneda convention of
\citep[Lemmas~13.27.5--13.27.6]{StacksExt}.

Put $W=k^{(\mathbb N)}$ and suppose tensoring by
$\kappa_{\N}W$ were exact. The tensor of $\delta_V$
is an exact two-extension, and strong scalar compatibility
identifies its class with a map
\[
 c:E(V\otimes_kW)\longrightarrow E(V)\otimes_kW.
\]
Tensoring with the scalar maps
$\kappa_{\N}(\epsilon_n):\kappa_{\N}W\to\kappa_{\N}k$
gives morphisms from this extension to $\delta_V$.
The unit constraint identifies their target with the
original extension. Naturality of the connecting
isomorphisms gives
\[
 (1_{E(V)}\otimes\epsilon_n)c
       =E(1_V\otimes\epsilon_n)\qquad(n\ge0).
\]
Choose $V$ with $E(V)\ne0$, whose existence was proved in
Theorem~\ref{thm-lin-double-dual}. This contradicts
Lemma~\ref{lem-lin-no-dual-contraction}.

For the chain-category assertion, $P[0]$ is projective
in $\Ch_{\ge0}(\N)$ whenever $P$ is projective in $\N$:
its Hom functor is $\Hom_{\N}(P,\operatorname{ev}_0(-))$,
and degree-zero evaluation is exact. Putting a projective
resolution in degree-zero stalks thus gives
\[
 \Ext^2_{\Ch_{\ge0}(\N)}
       (\kappa_{\N}V[0],\kappa_{\N}U[0])
 \cong\Hom_k(E(V),U),
\]
with the same extension $\delta_V[0]$. The preceding
argument applies to the stipulated tensor on this chain
category, whether or not it is induced from a tensor on
$\N$.
\end{proof}

The scalar compatibility in this proposition only concerns
products of scalar objects. It does not impose the componentwise
formula excluded by Lemma~\ref{lem-lin-no-dual-contraction}.
The next obstruction concerns preservation of coproducts instead
of exactness of tensoring with a scalar object.

\begin{lemma}\label{lem-lin-unit-extension-hom}
Let $\mathcal A$ be an abelian category with a monoidal product
additive in both variables and unit $\one$. If
\[
 0\longrightarrow S\xrightarrow{i}D\xrightarrow{p}\one
       \longrightarrow0
\]
is exact, then for every $X$ the induced map
\[
 \Hom_{\mathcal A}(\one,S\otimes X)
 \longrightarrow\Hom_{\mathcal A}(\one,D\otimes X)
\]
is injective. No symmetry or exactness of the tensor is required.
\end{lemma}

\begin{proof}
Suppress the associators and unitors using monoidal coherence.
The map $p\otimes D-D\otimes p:D\otimes D\to D$ is killed by
$p$, because both composites are $p\otimes p$. It therefore
factors uniquely as $i\delta$, where $\delta:D\otimes D\to S$.
Composing with $D\otimes i$ and cancelling the monomorphism $i$
gives
\[
 \delta(D\otimes i)=p\otimes S.
\]
If $f:\one\to S\otimes X$ satisfies $(i\otimes X)f=0$, then
\[
 fp=(p\otimes S\otimes X)(D\otimes f)
   =(\delta\otimes X)(D\otimes i\otimes X)(D\otimes f)=0.
\]
Since $p$ is epimorphic, $f=0$.
\end{proof}

\begin{proposition}\label{prop-lin-two-component-monoidal-obstruction}
Let $k$ be a field and let $\N$ be the two-component category of
Section~\ref{sec-lin-two-component}, with scalar object
$\one=\kappa_{\N}k$. Put $S=P_1(k)$ and $D=P_0(k)$.
Here $W\odot Y$ denotes the external scalar copower.
There is no $k$-bilinear monoidal product on $\N$ with unit
$\one$ for which the canonical scalar-copower comparisons
\[
 W\odot S\longrightarrow S\otimes\kappa_{\N}W,\qquad
 W\odot D\longrightarrow D\otimes\kappa_{\N}W
\]
are isomorphisms for every vector space $W$.
In particular no such monoidal product preserves arbitrary
coproducts in its second variable, so no cocontinuous symmetric
$k$-bilinear tensor with this unit exists.
\end{proposition}

\begin{proof}
The previously computed projectives give a short exact sequence
\[
 0\longrightarrow S\longrightarrow D\longrightarrow\one
       \longrightarrow0,
\]
because $E(k)=0$. Both free functors $P_i$ preserve copowers.
Consequently the canonical comparisons, assumed invertible,
identify $S\otimes\kappa_{\N}W$ with $P_1(W)$ and
$D\otimes\kappa_{\N}W$ with $P_0(W)$, naturally in their displayed
map. The right scalar adjoint computes
\[
 \Hom_{\N}(\one,P_1(W))=E(W)=W^{**}/W,\qquad
 \Hom_{\N}(\one,P_0(W))=0.
\]
For $W=k^{(\mathbb N)}$, the first vector space is nonzero,
as established in the construction of $\N$. This contradicts
Lemma~\ref{lem-lin-unit-extension-hom} with $X=\kappa_{\N}W$.

Finally $\kappa_{\N}W$ is the actual scalar copower of $\one$.
If tensoring preserves arbitrary coproducts in the second
variable, $k$-bilinearity and the right unit isomorphism give
the two canonical copower isomorphisms. This proves the final
assertions.
\end{proof}

\section{Adding a scalar component and a tensor product}\label{sec-lin-unitization}

This section constructs a tensor category that contains the preceding
example and has projective scalar objects.

\begin{proposition}\label{prop-lin-unitization}
Let $k$ be a field and $\N$ a complete and cocomplete $k$-linear
abelian category with enough projectives. Suppose
$\varphi_{\N}\dashv\kappa_{\N}\dashv\psi_{\N}$ and
$\kappa_{\N}:\Vect_k\to\N$ is exact and fully faithful.
Let $\A$ consist of triples $(V,X,h)$, where $V\in\Vect_k$,
$X\in\N$, and $h:\kappa_{\N}V\to X$.
Then $\A$ is a complete and cocomplete abelian category with enough
projectives. It admits a colimit-preserving symmetric monoidal
$k$-bilinear product with scalar unit $(k,\kappa_{\N}k,1)$.
Its scalar adjunctions are
\begin{equation}\label{eq-lin-A-adjunction}
 \varphi_{\A}(V,X,h)=\varphi_{\N}X,
 \quad \kappa_{\A}U=(U,\kappa_{\N}U,1),
 \quad \psi_{\A}(V,X,h)=V.
\end{equation}
Every $\kappa_{\A}U$ is projective. The functor
$i(X)=(0,X,0)$ is exact, preserves coproducts and projectives, and
satisfies $\varphi_{\A}i=\varphi_{\N}$.
\end{proposition}

\begin{proof}
A morphism $(V,X,h)\to(W,Y,g)$ is a pair $(f,t)$ with
$th=g\kappa_{\N}f$. Since $\kappa_{\N}$ preserves limits and
colimits, both are computed on the two components of triples.
Exactness is likewise componentwise; the abelian axioms follow.

For a vector space $U$, write $U\odot X$ for the scalar copower in
$\N$. It is determined by
\[
 \Hom_{\N}(U\odot X,Y)
   =\Hom_k(U,\Hom_{\N}(X,Y)).
\]
It exists by choosing a basis of $U$ and taking the corresponding
coproduct of copies of $X$. Its universal property makes this
independent of the basis and gives coherent isomorphisms
$k\odot X\simeq X$ and
$(U\otimes V)\odot X\simeq U\odot(V\odot X)$.
It preserves colimits in each argument. The scalar adjunction also
gives coherent identifications
\begin{equation}\label{eq-lin-copower-scalar}
 U\odot\kappa_{\N}V\simeq\kappa_{\N}(U\otimes_kV).
\end{equation}

Define
\begin{equation}\label{eq-lin-A-tensor}
 (V,X,h)\otimes_{\A}(W,Y,g)
 =\left(V\otimes W,
 (V\odot Y)\amalg_{\kappa_{\N}(V\otimes W)}(W\odot X),
 \overline h\right).
\end{equation}
The two arrows forming the pushout are the copowers of $g$ and $h$
under \eqref{eq-lin-copower-scalar}. Their common composite to the
pushout is $\overline h$. This is functorial and $k$-bilinear.

For completeness, the associativity here is a consequence of an
explicit colimit description. For finitely many triples
$(V_j,X_j,h_j)$, put $V=\bigotimes_jV_j$. Take the star diagram
whose center is $\kappa_{\N}V$ and whose $a$-th outer object is
\[
 \left(\bigotimes_{j\ne a}V_j\right)\odot X_a,
\]
with arrow induced by $h_a$. Every parenthesized iterated product
\eqref{eq-lin-A-tensor} has this colimit as its second component:
an induction uses preservation of pushouts by copowers. Define the
associativity isomorphisms by this common description. Their
pentagon commutes because every composite is the same on each object
of the star diagram. Permuting the factors defines symmetry;
the same universal property verifies its hexagon and involution.
Tensoring with $(k,\kappa_{\N}k,1)$ collapses a pushout with one
identity leg to $X$, furnishing the unit constraints and their
triangle. This proves all the monoidal coherence requirements.
Preservation of colimits follows from the formula: copowers, scalar
tensor products, and the indicated finite colimit each preserve
colimits in either variable.

A morphism $(V,X,h)\to\kappa_{\A}U$ is determined by
$t:X\to\kappa_{\N}U$. Full faithfulness of $\kappa_{\N}$
recovers the unique map $f$ from $th$. In the other direction a
morphism $\kappa_{\A}U\to(V,X,h)$ is determined by $f:U\to V$,
with second component $h\kappa_{\N}f$. These two statements
give \eqref{eq-lin-A-adjunction}. Exactness of $\kappa_{\A}$ is
componentwise. In the tensor of two scalar objects both pushout
legs are isomorphisms, proving that $\kappa_{\A}$ is strong
symmetric monoidal. It is also the scalar copower of the displayed
unit, by its right adjoint.

If $Q$ is projective in $\N$, the object
\[
 (U,Q\oplus\kappa_{\N}U,\operatorname{incl})
\]
represents the exact functor
\[
 (V,X,h)\longmapsto
       \Hom_k(U,V)\times\Hom_{\N}(Q,X).
\]
It is projective. Given $(V,X,h)$, choose an epimorphism $Q\to X$
with $Q$ projective and use the morphism with components
$1_V$ and $(Q\to X,h)$. This is epic. Hence $\A$ has enough
projectives. Setting $Q=0$ proves the assertion for scalar objects,
and setting $U=0$ proves that $i$ preserves projectives. Its remaining
properties follow componentwise.
\end{proof}

\section{Chain complexes provide the interval}\label{sec-lin-chain-interval}

This section checks the interval condition without using exactness of
infinite coproducts.

Let $\B$ be any abelian category with enough projectives and
coproducts. In $\Ch_{\ge0}(\B)$, let $D_n(Q)$, for $n\ge1$,
denote the complex with identity differential from $Q$ in degree $n$
to $Q$ in degree $n-1$ and zero elsewhere. If $Q$ is projective,
both $Q[0]$ and $D_n(Q)$ are projective objects of this chain
category: their Hom functors are respectively
$\Hom_{\B}(Q,C_0)$ and $\Hom_{\B}(Q,C_n)$.
Projective epimorphisms onto the terms of $C$ therefore give an
epimorphism from a sum of these disks and a degree-zero projective.
There are only two potentially nonzero summands in each degree of
this chosen source. In particular the construction uses no exactness
of an infinite sum.

Every projective object of the chain category is a retract of a
source of this form. Such an object has projective terms,
projective $H_0$, and zero positive homology. Its degree-zero homology
is a retract of the degree-zero projective, and its remaining part
is a retract of a contractible disk complex.

\begin{lemma}\label{lem-lin-chain-derived}
Suppose $\theta:\B\to\Vect_k$ is additive and right exact.
For $C\in\Ch_{\ge0}(\B)$ there is a natural identification
\begin{equation}\label{eq-lin-chain-derived}
 L(\theta H_0)(C)\simeq\LL\theta(C)
 \quad\text{in }D_{\ge0}(k).
\end{equation}
On the left $C$ is an object of the abelian chain category;
on the right it is a complex in $\B$.
\end{lemma}

\begin{proof}
Resolve $C$ in the abelian chain category by projective chain objects
$R_r$, $r\ge0$. The resulting first-quadrant bicomplex has a total
complex with projective terms. The augmentation
$\operatorname{Tot}R\to C$ is a quasi-isomorphism, since the
augmented columns in the resolution direction are exact. The other
augmentation
$\operatorname{Tot}R\to H_0(R_\bullet)$ is a quasi-isomorphism,
since each $R_r$ has no positive homology. These claims follow by
the finite filtrations on each total degree of a first-quadrant
double complex. Only finite direct sums occur on those diagonals.
The complexes $\operatorname{Tot}R$ and $H_0(R_\bullet)$ are
bounded below and projective termwise. A quasi-isomorphism between
such complexes is a chain-homotopy equivalence: its acyclic projective
cone splits inductively from its lowest degree. Thus applying the
additive functor $\theta$ to this comparison preserves its
quasi-isomorphism. The two sides of \eqref{eq-lin-chain-derived} are
computed by these two projective complexes. The augmentations make
the comparison natural and compatible with any scalar counits.
\end{proof}

Now use the category $\A$ of Proposition~\ref{prop-lin-unitization},
with $\N$ as in Theorem~\ref{thm-lin-double-dual}, and put
$\M=\Ch_{\ge0}(\A)$. Its homological tensor uses the product in
$\A$ and a finite sum over $p+q=n$ in degree $n$, with the usual
Koszul sign. The already established coherence for $\A$ gives a
symmetric monoidal structure on $\M$.
Its scalar adjunctions are
\[
 \varphi_{\M}=\varphi_{\A}H_0,
 \qquad \kappa_{\M}(V)=\kappa_{\A}V[0],
 \qquad \psi_{\M}=\psi_{\A}\operatorname{ev}_0.
\]
Indeed a map to a degree-zero complex factors through $H_0$,
and a map from a degree-zero complex is determined by its
degree-zero component. The scalar functor is exact and strong
symmetric monoidal. Its values are projective in the chain category,
so $L\varphi_{\M}(\kappa_{\M}V)=V[0]$ for every $V$.

Set $J=D_1(\one_{\A})$. The inclusion of the tensor unit into
degree zero defines $\alpha:\one_{\M}\hookrightarrow J$.
For each $C\in\M$ the tensor has the following form:
\begin{equation}\label{eq-lin-cone}
 (J\otimes C)_n=C_n\oplus C_{n-1},\qquad
 d(x,y)=(d_Cx+y,-d_Cy),
\end{equation}
with $C_{-1}=0$. The map $\alpha\otimes1$ is $x\mapsto(x,0)$,
which is split monic in each degree. The degree-one homotopy
$h(x,y)=(0,x)$ gives $dh+hd=1$. Thus $J\otimes C$ is contractible.
Lemma~\ref{lem-lin-chain-derived} identifies its derived scalar image
with zero. The functor in \eqref{eq-lin-cone} is exact, as is tensoring
with $J/\one$, which is shift by one. All interval assertions in
Theorem~\ref{thm-lin-main} are proved.

For the failure of the comparison on sums, take
$X_s=i(\kappa_{\N}k)[0]$ for every $s\in\mathbb N$.
Exactness of $i$ and preservation of projectives give
\[
 L_n\varphi_{\M}(iY[0])=L_n\varphi_{\N}(Y).
\]
Both $i$ and $\kappa_{\N}$ preserve coproducts, so
$\bigoplus_sX_s=i(\kappa_{\N}k^{(\mathbb N)})[0]$.
Equation~\eqref{eq-lin-scalar-homology} now identifies the comparison
in degree two with the claimed map from zero to a nonzero vector
space.

\section{The localization still has the expected value}\label{sec-lin-unitized-localization}

This section proves the equivalence in Theorem~\ref{thm-lin-main} and
locates the explicit failure of closure of weak equivalences.

We first recall an elementary categorical observation. If $q\dashv r$
has invertible counit $qr\to\id$, then $q$ is the localization at
the arrows it inverts. In fact the adjunction unit $X\to rqX$ is
inverted by $q$ by the triangle identities. On localizing at these
arrows it becomes an isomorphism, while the counit already is one;
the induced functor and $r$ are therefore mutually inverse.

The adjunction in \eqref{eq-lin-A-adjunction} derives to
\begin{equation}\label{eq-lin-derived-adjunction}
 \LL\varphi_{\A}:D_{\ge0}(\A)
          \rightleftarrows D_{\ge0}(k):\kappa_{\A}.
\end{equation}
To verify this directly, represent the first argument by a
bounded-below projective complex. Since $\kappa_{\A}$ is exact,
$\varphi_{\A}$ sends projectives to projectives. The termwise
adjunction then computes derived Hom groups by chain maps modulo
homotopy. The required lifting and homotopy arguments for
bounded-below projective complexes use induction on degree and do
not use infinite sums of exact sequences.

Every scalar complex is sent by $\kappa_{\A}$ to a complex of
projectives, by Proposition~\ref{prop-lin-unitization}. Thus the
counit of \eqref{eq-lin-derived-adjunction} is represented by the
literal identity
$\varphi_{\A}\kappa_{\A}(C)=C$ for every scalar complex $C$.
The preceding categorical observation shows that
$\LL\varphi_{\A}$ is a localization at the arrows it inverts.
On the other hand, Lemma~\ref{lem-lin-chain-derived} identifies
$L\varphi_{\M}$ with the composite of
$\M\to D_{\ge0}(\A)$ and $\LL\varphi_{\A}$.
Localizing in these two successive stages proves
$\M[W^{-1}]\simeq D_{\ge0}(k)$.

For every vector space $U$ there is a natural map in $\A$
\[
 u_U:i(\kappa_{\N}U)\longrightarrow\kappa_{\A}U
\]
with components $0\to U$ and $1_{\kappa_{\N}U}$. If $U=k$,
equation~\eqref{eq-lin-scalar-homology} shows that $u_k[0]$ is in
$W$: its degree-zero scalar map is the identity and both sides have
no higher homology. Its countable coproduct is $u_V[0]$ for
$V=k^{(\mathbb N)}$. The source then has nonzero scalar homology
$E(V)$ in degree two, whereas the target has none. Hence
$u_V[0]\notin W$. This proves the last remaining assertion of
Theorem~\ref{thm-lin-main}.

\subsection{Products do not remove the obstruction}

The same example also shows why exact products in the original
abelian category do not justify passage to an inverse limit after
applying the derived scalar functor.

\begin{proposition}\label{prop-lin-products}
In the category $\M$ of Theorem~\ref{thm-lin-main}, products are exact,
but there is a countable family $(A_s)$ of $F$-acyclic projective
objects for which
\[
 H_1F\!\left(\prod_s A_s\right)=E(k^{\mathbb N})\ne0.
\]
In particular $W$ is not closed under countable products.
\end{proposition}

\begin{proof}
Write $S_{\N}(V)=(0,V,0,0)$, the object denoted by $S(V)$ in
Section~\ref{sec-lin-two-component}. The second sequence in \eqref{eq-lin-two-exact} and the
projective acyclicity of $P_1(V)$ give
\[
 \LL\varphi_{\N}(S_{\N}(V))
   \simeq\LL\varphi_{\N}(\kappa_{\N}E(V))[1].
\]
Thus its first homology is $E(V)$. In particular
$S_{\N}(k)=P_1(k)$ is an acyclic projective. Products in $\N$
are componentwise, so their countable product is
$S_{\N}(k^{\mathbb N})$. The inclusion
$k^{(\mathbb N)}\subset k^{\mathbb N}$ splits as a map of vector
spaces. Therefore $E(k^{(\mathbb N)})$ is a direct summand of
$E(k^{\mathbb N})$, and the nonvanishing proved in Section~\ref{sec-lin-two-component}
shows that the latter is nonzero.

The functor $i:\N\to\A$ and passage to degree-zero complexes
both preserve products and projective objects. Lemma~\ref{lem-lin-chain-derived}
therefore identifies the scalar homology of
$A_s=i(S_{\N}(k))[0]$ and of its product with the calculation
above. Products in $\N$, then in $\A$, and finally in $\M$
are exact because they are componentwise products of vector spaces.
Taking the product of the weak equivalences $A_s\to0$ proves the
last assertion.
\end{proof}

\section{The literal statement fails}\label{sec-lin-counterexample}

This section proves Theorem~\ref{thm-lin-counterexample}. The field $k$ is
fixed, $E(V)=V^{**}/V$ is the exact functor of Section~\ref{sec-lin-two-component}, with
$E(k)=0$ and $E(V)\ne0$ for $V$ infinite-dimensional. We use one
component more than in Theorem~\ref{thm-lin-double-dual}; this is what
makes room for a tensor product with unit $\kappa k$.

\subsection{The three-component category}

Let $\mathcal P$ have objects
\[
 (X_0,X_1,X_2;\ a:X_0\to X_1,\ c:X_1\to X_2,\ b:E(X_2)\to X_0),
 \qquad ca=0,\quad ab=0,\quad bE(c)=0,
\]
and as morphisms the triples of linear maps commuting with the
operations. As in Section~\ref{sec-lin-two-component}, exactness of $E$ gives kernels and
cokernels componentwise, so $\mathcal P$ is abelian and the forgetful
functor to triples of vector spaces is exact and faithful. Products are
componentwise, with $b$ induced by
$E(\prod_iX_{i,2})\to\prod_iE(X_{i,2})\to\prod_iX_{i,0}$; they are exact.
The free object on a triple $(R,S,T)$ has components
\[
 R\oplus E(T),\qquad R\oplus S,\qquad S\oplus T
\]
with $a(r,e)=(r,0)$, $c(r,s)=(s,0)$ and $b$ the projection of
$E(S)\oplus E(T)$ onto $E(T)$, followed by the inclusion; a map out of it is the choice of
three linear maps on $R,S,T$. Free objects are therefore projective, and
every object is a quotient of one. Coproducts, hence all colimits, are
obtained from free presentations as in Section~\ref{sec-lin-two-component}. Write
\[
 P_0(V)=(V,V,0),\quad P_1(V)=(0,V,V),\quad P_2(V)=(E(V),0,V)
\]
for the free objects on one component, so
$\Hom(P_i(V),X)=\Hom_k(V,X_i)$, and $S_i(V)$ for the object with $V$ in
the component $i$ and zero elsewhere. Put
\[
 \kappa V=S_0(V),\qquad
 \phi(X)=\coker b,\qquad \psi(X)=\ker a.
\]
As before $\phi\dashv\kappa\dashv\psi$, and $\kappa$ is exact and fully
faithful. The functors $P_i$ are left adjoint to the forgetful
functors, so they preserve coproducts. The exact sequences
\begin{align*}
 0\longrightarrow S_1(V)&\longrightarrow P_0(V)
     \longrightarrow\kappa V\longrightarrow0,\\
 0\longrightarrow S_2(V)&\longrightarrow P_1(V)
     \xrightarrow{\ q\ }S_1(V)\longrightarrow0,\\
 0\longrightarrow\kappa E(V)&\longrightarrow P_2(V)
     \longrightarrow S_2(V)\longrightarrow0
\end{align*}
splice to a projective resolution of $\kappa V$ with the terms
\[
 P_0(V),\ P_1(V),\ P_2(V),\ P_0(EV),\ P_1(EV),\ P_2(EV),\ P_0(E^2V),\ \dots
\]
Since $\phi P_0(V)=V$, $\phi P_1(V)=0$ and $\phi P_2(V)=0$, applying $\phi$ gives
\begin{equation}\label{eq-lin-three-homology}
 L_{3n}\phi(\kappa V)=E^n(V),\qquad
 L_{3n+1}\phi(\kappa V)=L_{3n+2}\phi(\kappa V)=0,
\end{equation}
and the counit in degree zero is the identity of $V$. Thus the
canonical map $\LL\phi(\kappa V)\to V[0]$ is an isomorphism for $V=k$
and is not for $V$ infinite-dimensional.

\subsection{The product on free objects}

Write $S=S_1$. From the cokernel $P_2(V)\to P_1(V)\to S(V)\to0$ and the
preservation of coproducts by $P_1,P_2$, the functor $S$ preserves
coproducts. For $L=U\otimes_kV$ put
\begin{equation}\label{eq-lin-product-table}
 \begin{array}{c|ccc}
 \boxtimes&P_0(V)&P_1(V)&P_2(V)\\ \hline
 P_0(U)&P_0(L)\oplus S(L)&P_1(L)&P_2(L)\\
 P_1(U)&P_1(L)&0&0\\
 P_2(U)&P_2(L)&0&0
 \end{array}
\end{equation}
Besides the maps $P_i(f)$, the maps between the $P_i$ are
\[
 A_f:P_1(U)\to P_0(V),\qquad C_f:P_2(U)\to P_1(V),\qquad
 B_h:P_0(U)\to P_2(V),
\]
with $f:U\to V$ and $h:U\to E(V)$ linear; all other $\Hom$ groups between
different indices are zero, so the composites
$A_fC_g$, $B_hA_f$ and $C_fB_h$ vanish. For linear $f$ and a vector space $U$ the linear functor $E$ has the
natural map
\[
 t_{V,U}:E(V)\otimes U\longrightarrow E(V\otimes U),\qquad
 t(e\otimes u)=E(v\mapsto v\otimes u)(e),
\]
with $t_{V,k}=1$ and
$t_{V\otimes U,U'}(t_{V,U}\otimes1)=t_{V,U\otimes U'}$. On diagonal maps
$\boxtimes$ is the tensor product on every summand of
\eqref{eq-lin-product-table}. For the others, with second argument
$P_0(U)$ and the maps $f\otimes1_U$ inserted,
\begin{align*}
 A\boxtimes P_0&=(0,q):P_1\to P_0\oplus S,&
 P_0\boxtimes A&=(A,-q):P_1\to P_0\oplus S,\\
 C\boxtimes P_0&=C:P_2\to P_1,&
 P_0\boxtimes C&=C:P_2\to P_1,\\
 B_h\boxtimes P_0(U)&=(B_{t(h\otimes1_U)},0):P_0\oplus S\to P_2,&
 P_0(U)\boxtimes B_h&=(B_{t'(1_U\otimes h)},0),
\end{align*}
where $t'$ is $t$ conjugated by the symmetry of vector spaces. The
product of one of $A$, $B$, $C$ with $P_1$ or $P_2$ is zero.

We check that this is a bifunctor. Compatibility with diagonal maps is
the naturality of $t$. The relations
$AC=0$, $BA=0$, $CB=0$ are respected in the first variable because
$qC=0$, $(B,0)(0,q)=0$, $CB=0$, and in the second because
$(A,-q)C=(AC,-qC)=0$, $(B,0)(A,-q)=BA=0$, $CB=0$. For the interchange of
a nondiagonal map in the first variable with one in the second there
are nine ordered pairs. If both maps have sources with a positive index,
the source of the square is zero; if both have targets with a positive
index, its target is zero. This leaves $(A,B)$ and $(B,A)$, where both
composites are zero by the formulas $(B,0)(0,q)=0$, $(B,0)(A,-q)=BA=0$
and the zero entries of \eqref{eq-lin-product-table}. Extended additively to free objects,
$\boxtimes$ preserves coproducts of free objects in each variable.

\subsection{Extension and coherence}

Choose presentations $G_1\to G_0\to X\to0$ and $H_1\to H_0\to Y\to0$ by
free objects and put
\[
 X\boxtimes Y=\coker\bigl((G_1\boxtimes H_0)\oplus(G_0\boxtimes H_1)
     \longrightarrow G_0\boxtimes H_0\bigr).
\]
Maps lift to these projective presentations. Two choices of the
degree-zero lift differ by a map through the relation object, so
they induce the same map on the displayed cokernel. Comparison lifts
between two presentations therefore give canonical inverse
identifications. The construction is consequently independent of
the presentations, functorial, $k$-bilinear, and right exact in
each variable. A coproduct of
presentations by free objects is a presentation, coproducts being right exact, and
$\boxtimes$ preserves coproducts of free objects; so $\boxtimes$
preserves coproducts, hence all colimits, in each variable. A natural
transformation between functors of several variables which are right
exact in each is determined by its values on free objects, and may be
defined there.

The matrices of the associativity and the symmetry come from a model
with vector spaces. Cochain complexes $X_0\to X_1\to X_2$ of vector
spaces have the symmetric monoidal product with
$(X\otimes Y)_0=X_0\otimes Y_0$ and
$(X\otimes Y)_n=(X_n\otimes Y_0)\oplus(X_0\otimes Y_n)$ for $n=1,2$, with
unit $k$ in degree zero; iterated products retain the terms with at
most one positive degree. The table \eqref{eq-lin-product-table} without
$E$ is this product on free objects: in $P_0\boxtimes P_0$ the
degree-one coordinates, the first for the positive degree in the first
factor, are
\begin{equation}\label{eq-lin-coordinates}
 (x,y)=(p+s,\,p)\qquad\text{for }(p,s)\in P_0\oplus S.
\end{equation}
In these coordinates the symmetry $x\leftrightarrow y$ is
$(p,s)\mapsto(p+\iota s,-s)$, with $\iota:S\to P_0$ the inclusion. From
$P_2\to P_1\to S\to0$ one finds $S(U)\boxtimes P_0(V)=S(U\otimes V)$ and
$S(U)\boxtimes P_i(V)=0$ for $i>0$, so a triple product of $P_0$'s is
$P_0\oplus S\oplus S$. With $(p,r,s)$ on the left bracketing, $r$ the
summand from the outer product, the three degree-one coordinates are
$(p+r+s,\,p+r,\,p)$; on the right bracketing they are
$(p'+r',\,p'+s',\,p')$; so the associativity is
$(p,r,s)\mapsto(p,r+s,r)$. With exactly one positive index it is the
associativity of vector spaces, with two or more both sides are zero.

These maps are natural for the diagonal maps and for $A$ and $C$,
because the model is a monoidal category. For $B_h$: every map
$S(U)\to P_2(V)$ is zero, so $B_h$ in any factor annihilates the
summands $S$; on the summand $P_0$, the associativity and the symmetry
are those of vector spaces, and the required identities are the two identities of $t$
and the definition of $t'$. The pentagon and the two
hexagons hold on free objects: without a positive index by the model,
with one by the coherence of vector spaces, with two trivially. Finally
the unit $\kappa k=\coker(A:P_1(k)\to P_0(k))$ gives
$\kappa k\boxtimes P_0(V)=\coker\bigl((0,q):P_1\to P_0\oplus S\bigr)=P_0(V)$ and
$P_0(V)\boxtimes\kappa k=\coker(A,-q)\simeq P_0(V)$ by $(1,\iota)$,
where $A=\iota q$, while
$\kappa k\boxtimes P_i(V)=P_i(V)$ for $i>0$. These identifications are
natural for $A$, $C$ and, since $t_{V,k}=1$ and $B\iota=0$, for $B_h$;
the triangle identities hold in the model. So $(\mathcal P,\boxtimes,\kappa k)$ is
symmetric monoidal, $k$-bilinear, and its product preserves colimits in
each variable; as $\kappa V$ is the copower $V\odot\kappa k$, the
functor $\kappa$ is strong monoidal.

\subsection{Proof of Theorem~\ref{thm-lin-counterexample}}

Put $\M=\Ch_{\ge0}(\mathcal P)$ with the homological tensor product,
Koszul signs, $\varphi=\phi H_0$, $\kappa_\M(V)=\kappa V[0]$,
$\psi_\M=\psi\operatorname{ev}_0$, $J=D_1(\kappa k)$ and
$\alpha:\kappa k[0]\to J$ the inclusion in degree zero. Only finite sums occur in the
tensor product. As in Section~\ref{sec-lin-chain-interval}, $\M$ is complete and cocomplete with exact
products and enough projectives, $J\otimes X$ is the contractible cone
\eqref{eq-lin-cone}, $\alpha\otimes1_X$ is split monic in each degree, and
Lemma~\ref{lem-lin-chain-derived} gives $\LL\varphi(J\otimes X)=0$ and
$\LL\varphi(C[0])=\LL\phi(C)$ for $C\in\mathcal P$. By \eqref{eq-lin-three-homology},
$\LL\varphi(\kappa_\M k)\to k[0]$ is an isomorphism, and $H_3F(\kappa_\M V)=E(V)$.
Hypotheses (a)--(d) of scan 48 hold.

Let $X=\kappa k[3]$, the complex with $\kappa k$ in degree three.
Lemma~\ref{lem-lin-chain-derived} gives $F(X)\simeq\LL\phi(\kappa k)[3]=k[3]$.
For every object $Z$ and every $f\in W$ the map $\Hom_\M(f,\kappa_\M V)$
is bijective, because $\varphi(f)=H_0F(f)$ is an isomorphism and
$\varphi\dashv\kappa_\M$. So localization does not change the maps into
$\kappa_\M V$, and
\[
 \Hom_{\mathcal C}(X,\kappa_\M V)=\Hom_k(\varphi X,V)=0,
\]
since $H_0(X)=0$. On the other hand
$\Hom_{D(k)}(FX,F(\kappa_\M V))=H_3F(\kappa_\M V)=E(V)$, which is not
zero when $V$ is infinite-dimensional. This proves the theorem. \qed

\begin{remark}\label{rem-lin-necessary}
The last argument is general. Under the scalar and interval hypotheses, with any
normalization, $\Hom_{\mathcal C}(X,\kappa V)=\Hom_k(\varphi X,V)
=\Hom_{D(k)}(FX,V[0])$ for all $X$. If $F:\mathcal C\to D_{\ge0}(k)$ is an
equivalence, the left side is also $\Hom_{D(k)}(FX,F(\kappa V))$, for $FX$ running over
$D_{\ge0}(k)$, and the canonical map $F(\kappa V)\to V[0]$ is an isomorphism by
the Yoneda lemma. So \eqref{eq-lin-scalar-normalization} is necessary. The
category of Theorem~\ref{thm-lin-counterexample} does not have exact
coproducts: the coproduct of the monomorphisms $P_2(k)=S_2(k)\to P_1(k)$
over a basis of $V$ is $P_2(V)\to P_1(V)$, with kernel $\kappa E(V)$.
\end{remark}

\section{Boundaries of the additional hypotheses}
\label{sec-lin-raw-boundaries}

\begin{proposition}\label{prop-lin-raw-compact-boundary}
For every nonzero commutative $k$ there is a symmetric monoidal
example satisfying the scalar and full interval hypotheses in which
the unit and interval are finitely presented projective, there is
a countable family of finitely presented projective generators with
morphism modules zero or $k$, and the coefficient module $D$ is not
finitely generated. Its connective localization and the ordinary
counits of all projective integrators nevertheless have the asserted
values.
\end{proposition}

\begin{proof}
Regard $\mathbb N$ as the category $0\to1\to2\to\cdots$ and put
\[
 \M=\operatorname{Fun}(\mathbb N,\Ch_{\ge0}(k)),\quad
 \kappa U=\operatorname{const}(U[0]),\quad
 \Lambda X=\operatorname*{colim}_{i\in\mathbb N}X_i.
\]
Use the pointwise chain tensor. Filtered colimits of scalar modules
are exact, so $\Lambda$ is exact; its exact right adjoint is the
constant diagram functor $G$. Set $\varphi=H_0\Lambda$. The scalar
adjunctions are $\varphi\dashv\kappa\dashv(X\mapsto(X_0)_0)$.
For the right adjunction a map from a constant diagram is determined
at the initial object $0$; for the left adjunction use the universal
property of the colimit and factor maps to $U[0]$ through $H_0$.

Put $C_0=k[0]$ and $C_a=D_a(k)$ for $a\ge1$. Let $P_{i,a}$ be
zero before diagram index $i$ and equal to $C_a$ from $i$ onward,
with identity transition maps. Then
\[
 \Hom_{\M}(P_{i,a},X)=(X_i)_a.
\]
These are finitely presented projective generators, and
$\Lambda P_{i,a}=C_a$. Lemma~\ref{lem-lin-raw-realization} gives
$F(X)\simeq\Lambda X$. The unit is $P_{0,0}$ and the interval is
$J=P_{0,1}$, with the degree-zero inclusion. Its tensor with each
$X_i$ has terms $X_{i,n}\oplus X_{i,n-1}$ and differential
$(x,y)\mapsto(d x+y,-d y)$; the homotopy $(x,y)\mapsto(0,x)$
contracts it. Thus the interval embedding is monic and its target
is acyclic. Scalar normalization is the identity.

Let $R$ be the full category of the $P_{i,a}$. Its Hom module
$R((i,a),(j,b))$ is zero for $i<j$, and otherwise is
$\Hom_{\Ch}(C_a,C_b)=(C_b)_a$, which is zero or $k$.
The left coefficient module is
\[
 D(i,a)=\begin{cases}k,&a=0,\\0,&a>0.\end{cases}
\]
A map from a left representable based at $(i,a)$ to $D$ is zero
unless $a=0$. Such a representable has value zero at $(j,0)$ for
$j>i$. A finite family of them therefore misses the nonzero value
$D(j,0)$ for all sufficiently large $j$. Hence $D$ is not finitely
generated and is not of type $\mathrm{FP}_{\infty}$.

The displayed exact adjunction has $\Lambda G=1$, with identity
counit, and its unit is inverted by $\Lambda$. This proves its
localization assertion. For every other projective integrator use
Theorem~\ref{thm-lin-raw-split}: evaluations on the indicated
generators are chain-degree evaluations, and the interval embedding
has a scalar retraction in every such degree. Thus none of the
conclusions here requires finite generation of $D$.
\end{proof}

The next construction separates exactness and continuity properties
of the ambient category from those of the scalar functor. It will
give two distinct boundaries using the same completely specified
tensor product.

\begin{lemma}\label{lem-lin-raw-square-zero}
Let $k$ be a field and let $\A$ be a complete and cocomplete
$k$-linear abelian category with enough projectives. On
$\M=\Ch_{\ge0}(k)\times\A$ define
\begin{equation}\label{eq-lin-raw-square-zero-tensor}
 (C,A)\boxtimes(D,B)
    =(C\otimes_kD,\ C_0\odot B\oplus D_0\odot A),
\end{equation}
where $U\odot A$ is the scalar copower. This is a closed symmetric
monoidal product preserving colimits in each variable, with unit
$(k[0],0)$. Its scalar adjunctions are
\[
 \varphi(C,A)=H_0C,\quad \kappa U=(U[0],0),\quad
 \psi(C,A)=C_0,
 \qquad\varphi\dashv\kappa\dashv\psi.
\]
$\kappa$ is exact and strong monoidal, and
$F(C,A)\simeq C$ naturally. Thus $F$ preserves all coproducts and
the canonical scalar counit is invertible for every module. The
interval $J=(D_1(k),0)$ with degree-zero unit inclusion has monic
acyclic embeddings; both $J\boxtimes-$ and
$(J/\one)\boxtimes-$ are exact. Projection to chains and the section
$C\mapsto(C,0)$ form an exact adjunction with identity ordinary
counit and induce the localization equivalence.
\end{lemma}

\begin{proof}
The scalar copower is characterized by
\[
 \Hom_{\A}(U\odot A,B)=\Hom_k(U,\Hom_{\A}(A,B));
\]
it exists as a coproduct of copies of $A$ indexed by a basis of $U$,
with the displayed property making it independent of the basis.
Currying gives coherent isomorphisms
$(U\otimes V)\odot A\simeq U\odot(V\odot A)$ and
$k\odot A\simeq A$. The action preserves colimits in each variable.
These facts prove that \eqref{eq-lin-raw-square-zero-tensor} is a
colimit-preserving bifunctor. For its associativity, the second
component of every parenthesization of an $m$-fold product identifies
canonically with
\[
 \bigoplus_{i=1}^m
       \left(\bigotimes_{j\ne i}(C_j)_0\right)\odot A_i.
\]
Define the associators by this common expression and the symmetry
by permuting the labelled summands and their degree-zero scalar
factors. Both pentagon composites are the same currying map on
each summand. The hexagon is the equality of the corresponding
permutations, and the triangle reduces to $k\odot A=A$.
The first component uses the usual coherent signed chain tensor;
there is no sign in the degree-zero factors of the second.

For closedness, let $U\pitchfork B$ be the scalar cotensor, obtained
using products and characterized by
\[
 \Hom_{\A}(A,U\pitchfork B)=\Hom_k(U,\Hom_{\A}(A,B)).
\]
Write $[C,D]_{\ge0}$ for the connective internal Hom of chain
complexes, with degree zero the kernel of the outgoing differential
of the full Hom complex. An internal Hom for \eqref{eq-lin-raw-square-zero-tensor}
is
\[
 [(C,A),(D,B)]
   =\left([C,D]_{\ge0}\oplus D_1(\Hom_{\A}(A,B)),\
                         C_0\pitchfork B\right).
\]
Indeed a map into its disk summand is precisely a linear map from
the source's degree zero. Tensor--Hom adjunction consequently
identifies maps into its three factors with the chain map and the
two scalar-copower maps out of \eqref{eq-lin-raw-square-zero-tensor}.

Enough projectives in $\M$ follows componentwise. The two scalar
adjunctions follow from the descriptions of chain maps to and from
degree-zero complexes. Projection $\Lambda(C,A)=C$ is exact and
has exact right adjoint $G(C)=(C,0)$. It has zero positive homology
on projectives, so Lemma~\ref{lem-lin-raw-realization} identifies it
with $F$; its scalar counits are literal identities. Its identity
counit and the natural map $(C,A)\to(C,0)$ prove the localization
claim by Theorem~\ref{thm-lin-raw-criterion}.

Finally
\[
 J\boxtimes(C,A)=(D_1(k)\otimes C,A),\qquad
 (J/\one)\boxtimes(C,A)=(C[1],0).
\]
The interval map is the identity in the second component and the
degreewise inclusion in the cone of $1_C$ in the first. The same
formula $(x,y)\mapsto(0,x)$ contracts that cone. Both displayed
functors are exact. Preservation of arbitrary coproducts by $F$
is projection onto their first component.
\end{proof}

\begin{proposition}\label{prop-lin-raw-nonabfive}
Over every field there is an example of
Lemma~\ref{lem-lin-raw-square-zero} whose tensor is exact in each
variable, but whose abelian category is neither AB5 nor locally
presentable.
\end{proposition}

\begin{proof}
Take $\A=\Vect_k^{\mathrm{op}}$. It has enough projectives since
all short exact vector-space sequences split. Its scalar copower
is $U\odot A=\Hom_k(U,A)$ regarded oppositely. Consequently the
tensor of the lemma is exact in each variable: chain tensor and
degree-zero evaluation are exact over the field, and both
variances of scalar Hom take split exact sequences to split exact
sequences. The lemma supplies all remaining scalar, interval,
closedness, and localization assertions.

Let $V=k^{(\mathbb N)}$ and for finite $S\subset\mathbb N$ put
$V_S=k^{(\mathbb N\setminus S)}$. The inverse system
\[
 0\longrightarrow V_S\longrightarrow V
                 \longrightarrow k^S\longrightarrow0
\]
has limit sequence $0\to0\to V\to k^{\mathbb N}\to0$, which
is not exact: the constant family with value $1$ is not in the
image of $V$. Taking opposites gives a filtered system of exact
sequences whose colimit is not exact. Thus $\A$, and hence $\M$,
fails AB5.

For local presentability, fix an infinite regular cardinal
$\lambda$, a set $I$ of cardinality $\lambda$, and a nonzero vector
space $A$. The tail spaces $V_S=k^{(I\setminus S)}$, indexed by
the subsets $S\subset I$ of cardinality less than $\lambda$, form
a $\lambda$-filtered diagram in $\Vect_k^{\mathrm{op}}$ with
colimit zero. Choose $0\ne a\in A$. The map $k^{(I)}\to A$
sending every basis vector to $a$ restricts nontrivially to every
tail. Its class in
$\operatorname*{colim}_{S}\Hom_k(V_S,A)$ is therefore nonzero,
although $\Hom_{\Vect_k^{\mathrm{op}}}(A,0)=0$.
Thus no nonzero object in this factor is $\lambda$-presentable.
Using the same diagrams with zero chain component shows that a
$\lambda$-presentable object $(C,A)$ of $\M$ must have $A=0$.
Filtered colimits of such objects still have zero second component
and cannot produce $(0,k)$. This excludes local presentability for
every infinite regular $\lambda$.
\end{proof}

\begin{proposition}\label{prop-lin-raw-nonabfour}
Over every field there is a closed example satisfying all assertions
of Lemma~\ref{lem-lin-raw-square-zero} in which countable coproducts
are not exact. In particular exactness of those coproducts is not
necessary for preservation of all coproducts by $F$, even with a
flat interval and flat quotient interval.
\end{proposition}

\begin{proof}
Take $\A=\N$ from Theorem~\ref{thm-lin-double-dual}, whose abelian
structure, limits, colimits, and enough projectives were proved in
Section~\ref{sec-lin-two-component}. To exhibit the failure in the
new category, retain its notation
\[
 P_0(V)=(V,V,1,0),\qquad P_1(V)=(E(V),V,0,1),\qquad
 E(V)=V^{**}/V.
\]
Since $E(k)=0$, the map $P_1(k)\to P_0(k)$ with components
$(0,1)$ is monic. Both $P_i$ are free functors and preserve
coproducts. For $V=k^{(\mathbb N)}$, the coproduct of those maps
is therefore $P_1(V)\to P_0(V)$, with kernel
$(E(V),0,0,0)\ne0$, the nonvanishing already proved there.
Embed the maps as $(0,P_1(k))\to(0,P_0(k))$ in the product
category. Their coproduct has the same nonzero kernel. The scalar
functor nevertheless preserves all coproducts by
Lemma~\ref{lem-lin-raw-square-zero}. This verifies the asserted
separation without changing any of its interval or tensor properties.
\end{proof}

\subsection{The limits of coefficient tests}

The disk criteria use either a uniform finite coresolution bound or
an additional structural property of the coefficient functor.
The following two examples show why vanishing on injective or
pure-injective coefficients alone cannot replace those arguments.
They are exact functors to complexes, rather than counterexamples
to the interval comparison theorem.

\begin{proposition}[Injective tests without a finite bound]
\label{prop-lin-raw-injective-test-failure}
There is a commutative ring $R$ and an exact $R$-linear functor
$E:\operatorname{Mod}R\to\Ch_{\ge0}(R)$ which takes every
injective module to an acyclic complex but for which $E(R)$
is not acyclic. One may take
\[
 R=\ell[x_1,x_2,\ldots],\qquad
 E(U)=K_\bullet(x_1,x_2,\ldots;R)\otimes_RU
\]
over any nonzero field $\ell$, with the infinite Koszul complex
defined as the filtered union of its finite-variable subcomplexes.
This example does not kill every pure-injective module and does
not provide a counterexample to a normalized resolving adjunction
with an acyclic interval.
\end{proposition}

\begin{proof}
Let $K^{(n)}=K_\bullet(x_1,\ldots,x_n;R)$. Its degree-$j$
term is $\bigwedge^jR^n$, with differential
\[
 d(e_{i_1}\wedge\cdots\wedge e_{i_j})
 =\sum_{a=1}^j(-1)^{a-1}x_{i_a}
   e_{i_1}\wedge\cdots\widehat{e_{i_a}}\cdots\wedge e_{i_j}.
\]
The natural inclusions $R^n\to R^{n+1}$ give inclusions of
complexes. Their union $K$ has a free module in every degree,
with basis the finite subsets of the positive integers of that
degree's cardinality. Hence $E=K\otimes_R-$ is exact as a
functor to the abelian category of complexes.

The sequence $x_1,\ldots,x_n$ is regular, since each successive
quotient is a polynomial ring in the remaining variables. Thus
$K^{(n)}$ resolves $R/(x_1,\ldots,x_n)$ by
\citep[Lemma~15.31.2, Tag~062F]{StacksKoszul}.
The self-duality calculation used below is the Koszul calculation
in \citep[proof of Lemma~48.15.5, Tag~0BQZ]{StacksKoszulDual};
we specify its signs for the present homological convention.

The wedge pairing into
$\bigwedge^nR^n=R$ identifies $K^{(n)}_j$ with
$\Hom_R(K^{(n)}_{n-j},R)$. Multiplying its degree-$j$
identification by $(-1)^{j(j-1)/2}$ makes the differential
the transpose of the Koszul differential. Indeed the
derivation identity for $d(u\wedge v)$, in total degree
$n+1$, gives
\[
 (du)\wedge v=(-1)^{j+1}u\wedge dv
 \quad (u\in K^{(n)}_j, v\in K^{(n)}_{n-j+1}),
\]
which is exactly corrected by those signs. Finite freeness
thus identifies $K^{(n)}\otimes_RI$ with the reversed
cochain complex $\Hom_R(K^{(n)},I)$. If $I$ is injective,
the latter has cohomology only in degree zero: applying
$\Hom_R(-,I)$ to the projective resolution just proved
is exact in positive cohomological degrees. Consequently
\[
 H_j(K^{(n)}\otimes_RI)=0\quad\text{whenever }j\ne n.
\]
For any fixed $j$, every stage with $n>j$ therefore has
zero $j$th homology. Filtered colimits of modules are exact,
so $H_j(E(I))=0$ for every $j$.

On the other hand,
\[
 H_0(E(R))=R/(x_1,x_2,\ldots)=\ell\ne0.
\]
There is no uniform finite injective-dimension bound for
the projective module $R$: the same finite Koszul resolution
gives
\[
 \Ext_R^n(R/(x_1,\ldots,x_n),R)
       =R/(x_1,\ldots,x_n)\ne0
\]
for every $n$. Thus the example is consistent with the
finite injective-coresolution criterion.

Finally the residue module $\ell=R/(x_1,x_2,\ldots)$ is
pure-injective over $R$. For an $R$-pure monomorphism,
tensoring with $\ell$ is injective; every functional to
$\ell$ extends across the resulting inclusion of vector
spaces. The adjunction
$\Hom_R(-,\ell)=\Hom_\ell(\ell\otimes_R-,\ell)$
therefore gives the defining pure-injective extension
property. But all differentials of $E(\ell)$ are zero
and $H_0(E(\ell))=\ell$. This verifies explicitly that
the example does not address the stronger pure-injective
test principle.
\end{proof}

\begin{remark}[The degree-zero endpoint in the Boolean-ring source]
\label{rem-lin-aoki-endpoint}
The final coboundary description in
\cite[Proposition~2.5]{Aoki2026} applies in positive degree.
In degree zero the coboundary group is zero, rather than the
group of almost-constant functions. Its Theorem~2.8 is proved
by the following slightly strengthened induction, which also
makes that endpoint precise. If
$|A_0|<\cdots<|A_m|$ are infinite cardinals and
$A_i=E_i\amalg F_i$ with both parts of full cardinality, the
indicator of $\prod_iE_i$ is not a sum $\sum_i f_i$ with
$f_i$ almost constant in coordinate $i$.
For $m=0$ the indicator is not almost constant.
For $m>0$, discard the finite exceptional sets for $f_m$
as the other coordinates vary. Their union has cardinality
at most $|A_{m-1}|<|A_m|$. Choose $s\in E_m$ and $t\in F_m$
outside it. Taking the difference of the restrictions at
$s$ and $t$ eliminates $f_m$ and contradicts the inductive
assertion. Together with the positive-degree description
in Proposition~2.5, this verifies the nonvanishing needed
below. The Boolean rings and their interpretation remain
Aoki's construction; the upper dimension bound is
Osofsky's.
\end{remark}

\begin{proposition}[Pure-injective tests and countable sums of representables]
\label{prop-lin-pure-test-counterexample}
There are a commutative Boolean ring $R$ of cardinality $\aleph_\omega$
and an exact $R$-linear functor
\[
 E:\operatorname{Mod}R\longrightarrow\operatorname{Ch}_{\geq0}(R)
\]
such that each $E_j$ is a countable direct sum of functors
$\operatorname{Hom}_R(P,-)$ with $P$ projective, $E(I)$ is acyclic
for every pure-injective $R$-module $I$, but
\[
 H_0E(R)\neq0.
\]
Thus the failure occurs already on a free module of rank one.
\end{proposition}

\begin{proof}
For each integer $n\geq2$, choose a Boolean ring $B_n$ with
\[
 |B_n|=\aleph_{n-1},\qquad
 \operatorname{injdim}_{B_n}B_n=n,\qquad
 \operatorname{gldim}B_n=n.
\]
The first two assertions are \cite[Theorem~B]{Aoki2026};
the last follows from its Corollary~3.5, or
\cite[Corollary~1.4]{Osofsky1968}, since every Boolean ring has
weak global dimension zero.
Consequently there is a $B_n$-module $M_n$ with
\[
 T_n:=\operatorname{Ext}_{B_n}^{n}(M_n,B_n)\neq0
\]
and a finite projective resolution
\[
 0\longrightarrow P_{n,n}\longrightarrow P_{n,n-1}
 \longrightarrow\cdots\longrightarrow P_{n,0}
 \longrightarrow M_n\longrightarrow0.
\]
Only finite length is required; the projectives need not be finitely
generated. One explicit choice in Aoki's construction is
\[
 X_n=\prod_{i=0}^{n-1}(\aleph_i)^+,\qquad
 B_n=\mathcal C(X_n;\mathbb F_2),\qquad
 M_n=B_n/J_n,
\]
where $(\aleph_i)^+$ is the one-point compactification of a
discrete set and $J_n$ is the kernel of evaluation at the point
$(\infty,\ldots,\infty)$. Indeed Aoki's Theorem~2.8 and
Proposition~3.6 identify
\[
 T_n\cong
 H^{n-1}\bigl(X_n\setminus\{(\infty,\ldots,\infty)\};
                    \mathbb F_2\bigr)\neq0.
\]
Here $n\geq2$, so the usual positive-degree dimension shift applies.

Inside $\prod_{n\geq2}B_n$, form the unital subring
\[
 R=\mathbb F_2\cdot1+\bigoplus_{n\geq2}B_n.
\]
It is Boolean and has cardinality $\aleph_\omega$.
Let $e_n$ be the central idempotent supported at $n$.
Then $e_nR=B_n$, and projection onto the $n$th factor is a
unital ring homomorphism $R\to B_n$. Regard the displayed
resolution as a sequence of $R$-modules through this map.
It is still exact and every term is $R$-projective: a projective
$B_n$-module is a retract of a sum of copies of $B_n=e_nR$.
Moreover,
\[
 \operatorname{Hom}_R(P_{n,r},R)
 \cong\operatorname{Hom}_{B_n}(P_{n,r},B_n),
\]
because the image of an $R$-linear map from an $e_n$-supported
module lies in $e_nR$.

For an $R$-module $X$, define the nonnegative chain complex
\[
 C_n(X)_j=
 \begin{cases}
 \operatorname{Hom}_R(P_{n,n-j},X),&0\leq j\leq n,\\
 0,&j>n,
 \end{cases}
\]
with differentials induced contravariantly by the projective
resolution. Thus
\[
 H_jC_n(X)\cong
 \operatorname{Ext}_R^{\,n-j}(M_n,X)\quad(0\leq j\leq n).
\]
In particular $H_0C_n(R)=T_n\neq0$. For an injective $I$,
all homology of $C_n(I)$ vanishes except possibly in degree $n$,
where it is $\operatorname{Hom}_R(M_n,I)$.

Let
\[
 u_X:\bigoplus_{n\geq2}C_n(X)\longrightarrow
                 \prod_{n\geq2}C_n(X)
\]
be the natural inclusion, and set $E(X)=\operatorname{Cone}(u_X)$
with the homological convention
$\operatorname{Cone}(u)_j=B_j\oplus A_{j-1}$ for $u:A\to B$.
This is nonnegative. Every component functor is exact, since
projective representables, direct sums and products of modules
are exact. Its required form follows from
\[
 \prod_{n\geq2}\operatorname{Hom}_R(P_{n,n-j},-)
 \cong
 \operatorname{Hom}_R\left(\bigoplus_{n\geq2}P_{n,n-j},-\right),
\]
where an out-of-range $P_{n,r}$ means zero. Explicitly, $E_j$ is
the direct sum of this one projective representable and the
countable family
$\operatorname{Hom}_R(P_{n,n-j+1},-)$.
The construction and its differentials are $R$-linear.

Direct sums and products are exact in $\operatorname{Mod}R$,
so both commute with homology. For an injective $I$, in every
fixed degree $j$ the family $H_jC_n(I)$ has at most one nonzero
term. Therefore $u_I$ induces an isomorphism in every homological
degree and $E(I)$ is acyclic. Every $R$-module is flat, since
$R$ is Boolean \citep[Corollary~3.3]{Aoki2026}, so every short exact sequence is pure.
Consequently pure-injective and injective $R$-modules coincide.
This proves the required pure-injective vanishing.

Finally the degree-zero part of the cone long exact sequence gives
\[
 H_0E(R)\cong
 \left(\prod_{n\geq2}T_n\right)
 \bigg/
 \left(\bigoplus_{n\geq2}T_n\right)\neq0.
\]
A sequence with a nonzero entry in every $T_n$ does not have
finite support, which proves the last assertion.
\end{proof}

\begin{remark}\label{rem-lin-pure-test-scope}
This is a counterexample to a coefficient-testing principle.
It does not identify $E$ with a disk-coefficient functor coming
from an adjunction satisfying the monoidal interval hypotheses.
It therefore leaves the corresponding general ordinary-counit
question untouched.
\end{remark}

\begin{proposition}[Coinduction need not preserve scalar purity]
\label{prop-lin-raw-coinduction-purity-failure}
Let $R=\mathbf Z[t]$. The coinduction functor
$C(U)=\Hom_{\mathbf Z}(R,U)$ need not take a pure
monomorphism of abelian groups to a pure monomorphism
of $R$-modules, although $R$ is free over $\mathbf Z$.
Explicitly, the diagonal inclusion
\[
 \mathbf Z\longrightarrow
 V=\mathbf Z_2\times\mathbf Z[1/2]
\]
is pure over $\mathbf Z$, where $\mathbf Z_2$ denotes
the ring of $2$-adic integers, but its coinduced
monomorphism is not $R$-pure.
\end{proposition}

\begin{proof}
First the diagonal subgroup is saturated in the
torsionfree abelian group $V$. If
$nv=(a,a)$ for $n>0$, write $n=2^rm$ with $m$ odd.
The first coordinate forces $2^r$ to divide $a$ in
$\mathbf Z$, while the second forces $m$ to divide
$a$. Hence $a=nb$ for an integer $b$. Since $V$ is
torsionfree, $v=(b,b)$. Thus $V/\mathbf Z$ is
torsionfree, and therefore flat over $\mathbf Z$
\citep[Lemma~15.22.11(1), Tag~0AUW]{StacksFlat}.
The tensor exact sequence for this flat quotient
shows that $\mathbf Z\to V$ is pure.

The basis $1,t,t^2,\ldots$ identifies $C(U)$ with
$U^{\mathbf N_0}$, and $t$ acts by the shift
$(g_q)_{q\ge0}\mapsto(g_{q+1})_{q\ge0}$.
Put $a_q=1$ for even $q$ and $a_q=0$ for odd $q$.
We claim that the sequence $a$ is not in
$(1-2t)C(\mathbf Z)$. Otherwise there would be
integers $g_q$ satisfying $g_q-2g_{q+1}=a_q$.
Iteration through $2N$ equations gives
\[
 g_0=\frac{4^N-1}{3}+4^Ng_{2N},
 \qquad
 3g_0+1=4^N(1+3g_{2N})
 \quad(N\ge1).
\]
The fixed integer $3g_0+1$ would be divisible by
every $4^N$, hence zero. This is impossible for
an integer $g_0$.

Its image does lie in $(1-2t)C(V)$. In the first
coordinate choose
\[
 x_{2q}=-1/3,\qquad x_{2q+1}=-2/3
 \quad\text{in }\mathbf Z_2.
\]
These elements exist because $3$ is a $2$-adic
unit, and $x_q-2x_{q+1}=a_q$. In the second
coordinate set $y_0=0$ and define
$y_{q+1}=(y_q-a_q)/2$ in $\mathbf Z[1/2]$.
Then $((x_q,y_q))_{q\ge0}\in C(V)$ maps to the
diagonal sequence $a$ under $1-2t$.

Consequently tensoring the coinduced monomorphism
with the left module $R/(1-2t)$ kills the nonzero
class of $a$:
\[
 C(\mathbf Z)/(1-2t)C(\mathbf Z)
 \longrightarrow C(V)/(1-2t)C(V).
\]
This map is not injective, so the coinduced
monomorphism is not $R$-pure.
\end{proof}

This example isolates the purity-preservation step
in Theorem~\ref{thm-lin-raw-finite-hom}. It does not
give a failure of an integrator's ordinary counit.

\subsection{No flat interval embedding and no countable scalar form}
\label{sec-lin-raw-star-boundary}

In this subsection, flatness always means flatness as a module over
the specified small linear category: the balanced tensor with the
module is exact on left modules. In particular every filtered
colimit of finitely generated projective modules is flat in this
sense. This is different from exactness of tensoring with the
object under the internal pointwise monoidal product.

We first record two elementary calculations used in the example.

\begin{lemma}[A pointed simplicial interval]
\label{lem-lin-raw-pointed-simplex}
Let $k$ be a commutative ring and put
$K=k[\Delta[1]]/k[\{1\}]$ in simplicial $k$-modules.
The other endpoint gives a degreewise split monomorphism
$k\to K$. For every simplicial $k$-module $Y$, the normalized
complex of the pointwise tensor $K\otimes_kY$ is contractible.
\end{lemma}

\begin{proof}
In degree $n$, $K_n$ is free on the order-preserving maps
$[n]\to[1]$ other than the constant map with value $1$.
The endpoint $0$ is one of these basis elements, proving the
split monomorphism in each degree.

The order-preserving map
$[1]\times[1]\to[1]$, $(a,t)\mapsto\max(a,t)$, gives a
simplicial homotopy from the identity to the endpoint $1$,
and it preserves that endpoint throughout. Linearizing and
quotienting therefore gives
\[
 K\otimes_k k[\Delta[1]]\longrightarrow K
\]
with endpoints the identity and zero. Tensor it with $Y$
and permute the two last factors. This gives a simplicial
linear homotopy $H$ from the identity to zero on
$Z=K\otimes_kY$.

Here is the chain calculation. Let $\beta_i:[n+1]\to[1]$
have value $0$ on $0,\ldots,i$ and value $1$ afterwards,
and define on the unnormalized chains of $Z$
\[
 P_n(z)=\sum_{i=0}^n(-1)^i
           H_{n+1}(s_i z\otimes\beta_i).
\]
The face--degeneracy identities cancel the interior terms
in $dP+Pd$; the two remaining end faces are respectively
the endpoint $1$ and the endpoint $0$. Thus
$dP+Pd=0-1$. The same identities show that $P$ takes
degenerate chains to degenerate chains. Explicitly, in a
term applied to $s_jz$, rewrite $s_i s_j$ with the repeated
index lying entirely on one side of the cut defining
$\beta_i$; then the pair $(s_i s_jz,\beta_i)$ has that
common degeneracy. This also covers the two adjacent cuts
using $s_js_j=s_{j+1}s_j$. Hence $-P$ descends to a
contraction on the normalized quotient complex.
\end{proof}

\begin{lemma}[Distinguishing two star fibers]
\label{lem-lin-raw-star-fibers}
For $r\ge1$, let $\mathcal V_r$ be the category of diagrams
of vector spaces over a field $\ell$ with one center and
$r$ leaves,
\[
 X_a\longrightarrow X_0\qquad(1\le a\le r).
\]
In $\Ch_{\ge0}(\mathcal V_r)$ there is a unique isomorphism
class of simple projective objects. If $P$ represents it,
there are exactly $r+1$ isomorphism classes of simple objects
$S$ for which $\Ext^1(S,P)\ne0$. Thus the categories
$\Ch_{\ge0}(\mathcal V_r)$ for distinct finite $r$ are not
equivalent as abelian categories.
\end{lemma}

\begin{proof}
Write $S_v$ for the representation with $\ell$ at vertex
$v$ and zero elsewhere. These are all the simple objects
of $\mathcal V_r$. Indeed a nonzero center contains a
one-dimensional center subrepresentation; if the center
is zero, any nonzero leaf contains a one-dimensional
leaf subrepresentation. A simple connective complex must
be $S_v[n]$: choose its lowest nonzero degree and such a
simple subobject there, which gives a stalk subcomplex.

The center representation $S_0$ is projective, since it
represents evaluation at the center. For each leaf $a$,
the representation $Q_a$ with $\ell$ at $a$ and $0$ and
identity arrow is projective, and
\[
 0\longrightarrow S_0\longrightarrow Q_a
      \longrightarrow S_a\longrightarrow0
\]
is a nonsplit projective resolution of $S_a$. In particular
the only simple projective of $\mathcal V_r$ is $S_0$.
For $n\ge1$ the nonsplit disk extension
\[
 0\longrightarrow S_v[n-1]\longrightarrow D_n(S_v)
      \longrightarrow S_v[n]\longrightarrow0
\]
shows that $S_v[n]$ is not projective in the chain category.
It follows that its unique simple projective is $P=S_0[0]$.

An extension of $S_v[0]$ by $S_0[0]$ is concentrated in
degree zero. Applying $\Hom(-,S_0)$ to the displayed leaf
resolution shows that its group is $\ell$ for a leaf and
zero for $v=0$. An extension of $S_v[1]$ by $S_0[0]$
has exactly these two prescribed nonzero terms. Its
differential is an arbitrary map $S_v\to S_0$, and two
such extensions are equivalent exactly when their
differentials agree. Thus its extension group is $\ell$
for $v=0$ and zero for a leaf. If $n\ge2$, the two terms
are separated by a zero degree, so every extension of
$S_v[n]$ by $S_0[0]$ splits. The count is therefore the
$r$ leaves in degree zero and the center in degree one.
This count and the unique simple projective are intrinsic
to the abelian category and are preserved by equivalence.
\end{proof}

\begin{theorem}[A boundary to the flat-stage and descent criteria]
\label{thm-lin-raw-no-flat-no-countable}
There are a commutative ring $k$ and a small $k$-linear
category $R'$ with finitely generated projective scalar
morphism modules such that its right-module category $\M$
has the following properties:
\begin{enumerate}[label=(\roman*)]
\item It has a cocontinuous symmetric $k$-bilinear pointwise
tensor product, exact scalar functor with both adjoints,
canonical normalization on every scalar module, and a
full acyclic interval.
\item Its unit admits no monomorphism into any flat right
$R'$-module.
\item For no countable unital subring $s\subseteq k$ and
small $s$-linear category $S$ is $\M$ $k$-linearly
equivalent to the right-module category of $k\otimes_sS$.
\item Nevertheless, the ordinary counit of every projective
integrator is a quasi-isomorphism on every connective
target.
\end{enumerate}
Thus neither a module-flat interval embedding nor a
countable scalar form, even after changing the module
presentation by a $k$-linear equivalence, follows from
the normalized interval hypotheses.
\end{theorem}

\begin{proof}
Choose an uncountable set $I$ and put
$k=\mathbf F_2^I$. For $i\in I$, write $e_i$ for the
idempotent supported at $i$. Define a small $k$-linear
category $R$ with objects $0,1,2$ and $i$ for every
$i\in I$, all these labels distinct. Its nonzero morphism
modules are
\[
 \begin{gathered}
 R(a,a)=k\quad(a=0,1,2),\qquad R(i,i)=ke_i,\\
 R(0,1)=R(0,2)=k,\qquad R(0,i)=ke_i.
 \end{gathered}
\]
Composition is scalar multiplication, and the identity
at $i$ is $e_i$. The listed scalar modules are finitely
generated projective. A right module $X$ is a family of
$k$-modules $X_0,X_1,X_2$, supported modules
$X_i=e_iX_i$, and maps $X_a\to X_0$ from every leaf.

Let $\mathcal N$ be this module category. Its tensor is
the scalar tensor at every vertex; the leaf maps of a
tensor product are the tensors of the two leaf maps.
Its unit $T$ has $k$ at $0,1,2$, $ke_i$ at each $i$,
identity maps on the two ordinary leaves, and the
inclusions $ke_i\to k$ on the other leaves. The scalar
unit and associativity and symmetry isomorphisms are
compatible with every leaf map. This proves their
coherence pointwise. Tensor preserves colimits in each
variable, since these are computed at the vertices.

The scalar functor is $\kappa_{\mathcal N}(V)=T\otimes_kV$.
Its left adjoint is evaluation at $0$. Indeed a map
$X\to T\otimes_kV$ is uniquely determined by its map
$X_0\to V$: on an ordinary leaf use the composite with
its leaf map, and on a weighted leaf this composite lands
in $e_iV$ automatically. Its right adjoint is
$\Hom_R(T,-)$. The scalar functor is exact, because each
value of $T$ is scalar-projective, and it is strong
monoidal. Evaluation at $0$ of $\kappa_{\mathcal N}V$
is $V$.

Now take simplicial objects
$\M=\operatorname{Fun}(\Delta^{\mathrm{op}},\mathcal N)$.
This is the right-module category of
$R'=R\otimes_k k[\Delta]$. Its scalar morphism modules
are finite direct sums of those of $R$, since each set
of morphisms in $\Delta$ is finite. Thus $\M$ has a
small family of compact projective representables and
locally finitely generated projective scalar morphism
modules. Its monoidal product is pointwise in both
indices, with unit the constant simplicial object $T$.
Its exact scalar functor is the constant simplicial
$\kappa_{\mathcal N}$, its left adjoint is
\[
 \varphi(X)=\operatorname{colim}_{\Delta^{\mathrm{op}}}
                    X_\bullet(0),
\]
and its right adjoint is the simplicial limit of
$\Hom_R(T,-)$. All required limits and colimits exist.

Let $N$ denote normalized chains and put
$\Lambda_0X=N(X_\bullet(0))$. Normalization is an exact
equivalence from simplicial modules to connective
complexes by the Dold--Kan theorem
\citep[Theorem~14.24.3, Tag~019G]{StacksDoldKan}.
Its degree-zero homology is $\varphi$. A representable
of $R'$ evaluates at $0$ as
$R(0,a)\otimes_k k[\Delta[n]]$ for some $a,n$.
Its normalized complex has no positive homology: the
order-preserving homotopy on $[n]\times[1]$ that sends
$(a,0)$ to $a$ and $(a,1)$ to $n$ contracts the simplex
to its last vertex, and the prism calculation above
gives the chain contraction after scalar linearization.
The same holds for sums and retracts of representables.
Lemma~\ref{lem-lin-raw-realization} therefore identifies
$\Lambda_0X$ with $F(X)=\LL\varphi(X)$.
On a scalar object it is $V[0]$, with its canonical
augmentation the identity. This proves normalization
on every scalar module.

To construct the interval, use the simplicial module
$K$ of Lemma~\ref{lem-lin-raw-pointed-simplex} and put
$J_n=T\otimes_kK_n$. Its map from the unit is induced
by the endpoint $0$. Tensoring it with any $X$ gives,
at a vertex and simplicial degree, a split scalar
monomorphism: the endpoint $0$ is a basis element of
$K_n$. At the center its target is
$K\otimes_k X_\bullet(0)$, whose normalization is
contractible by that lemma. Thus the interval is
universally monic and $F(J\otimes X)=0$ for every $X$.
It is objectwise split in the $R'$-module presentation.
The split-evaluation theorem consequently proves (iv)
for every projective integrator. This also completes
the verification of (i).

We next prove (ii), with module-flatness in the stated
sense. In left $R$-modules there is a monomorphism
\begin{equation}\label{eq-lin-raw-star-left-injection}
 R(1,-)\oplus R(2,-)\longrightarrow R(0,-)
\end{equation}
induced by the two ordinary leaf arrows. Objectwise its
two summands have disjoint support, at $1$ and $2$,
and each nonzero map is an identity. Tensoring it with
a flat right module $Y$ shows that
$Y_1\oplus Y_2\to Y_0$ is injective. For a morphism
$T\to Y$, the images of any $a\in k$ from the two
ordinary leaves have the same image in $Y_0$.
Injectivity forces both images, hence the center image,
to be zero. Thus such a morphism cannot be monic.

Evaluation at any fixed simplicial degree takes a flat
right $R'$-module to a flat right $R$-module. One can
verify this directly without any finiteness assertion
about a flat presentation. For a left $R$-module $L$,
the induced left $R'$-module with value
\[
 (a,[m])\longmapsto L(a)\otimes_k
                         k[\Delta([n],[m])]
\]
is an exact functor of $L$, because the displayed scalar
factor is free. Its balanced tensor with $X$ is
$L\otimes_RX_n$, by the co-Yoneda identifications.
Exactness of tensor with $X$ therefore gives flatness
of $X_n$. Equivalently, on the filtered-projective
description of module-flatness, evaluation takes each
representable to a finite sum of representables and
preserves filtered colimits and projective retracts.
If the unit of $\M$ embedded in a flat object, degree
zero evaluation would give the forbidden monomorphism
$T\to Y$ just proved. This establishes (ii).

Finally fix any countable unital subring $s\subseteq k$.
The union of the finite supports of all elements of
$s$ is countable. Choose $i\in I$ outside this union.
Every finite collection of scalar conditions agreeing
with evaluation at $i$ cuts out an infinite subset of
$I$. Indeed their conjunction is the support of an
element of $s$ obtained by multiplying the relevant
elements or their complements; it contains $i$, and
so cannot be finite by the choice of $i$.
These subsets, together with all cofinite subsets,
generate a proper filter. Extend it to an ultrafilter
$\mathcal U$. It is nonprincipal and defines a
character
\[
 \chi_{\mathcal U}:k\longrightarrow\mathbf F_2,
 \qquad \chi_{\mathcal U}(a)=1
       \ \Longleftrightarrow\ \operatorname{supp}(a)
                                      \in\mathcal U.
\]
The Boolean operations show that this is a unital ring
map. By construction it agrees on $s$ with the principal
character $\chi_i$ given by evaluation at $i$, while
$\chi_{\mathcal U}(e_j)=0$ for every $j$.

For a character $\chi:k\to\mathbf F_2$, consider the
full subcategory $\M_\chi$ of objects annihilated by
$\ker\chi$. This description is preserved by every
$k$-linear equivalence. In the present construction,
at a principal character $\chi_i$ exactly one weighted
leaf survives. At $\chi_{\mathcal U}$ none survives.
Consequently these two subcategories are respectively
the categories of simplicial objects in
$\mathcal V_3$ and $\mathcal V_2$ over $\mathbf F_2$.
Dold--Kan identifies them with their connective chain
categories. They are inequivalent by
Lemma~\ref{lem-lin-raw-star-fibers}: the intrinsic counts
there are respectively $4$ and $3$.

Suppose nevertheless that $\M$ were $k$-linearly
equivalent to right modules over $k\otimes_sS$ for a
small $s$-linear category $S$. Its subcategory annihilated
by $\ker\chi$ is the right-module category of
$\mathbf F_2\otimes_{s,\chi|_s}S$, by simply factoring
the scalar action through $k/\ker\chi=\mathbf F_2$.
It depends only on the restricted character $\chi|_s$.
The two characters just constructed have the same
restriction, so their two fiber categories would be
equivalent, contradicting the preceding calculation.
This proves (iii) for every countable $s$, with no
restriction on the size or scalar morphism modules of
the proposed category $S$.
\end{proof}

\subsection{The normalization and the full interval condition}

The following examples distinguish the hypotheses used in the
comparison from weaker vanishing conditions.

Grothendieck also proposes transferring the universally weak
augmentation of an interval along a comparison compatible with both
endpoints, in cote~134-8, scan~081 \citep{Grothendieck}. The prose
and diagram give opposite directions for that comparison. On
connective complexes, even comparisons in both directions do not
suffice without a further restriction on the second interval.

\begin{proposition}[Comparison alone does not transfer an interval]
\label{prop-lin-interval-transfer-failure}
Over $k=\mathbf Q$ there is an augmented commutative differential
graded algebra $I$ in nonnegative homological degrees, with two
sections $e_0,e_1:k[0]\to I$, such that the endpoint map
$k[0]\oplus k[0]\to I$ is monic, $e_0$ is its multiplicative
unit, multiplication by $e_1$ is $e_1p$ for the augmentation $p$,
and $p\otimes1_X:I\otimes_kX\to X$ is a quasi-isomorphism
for every connective complex $X$. There is another augmented
complex $I'$ with monic endpoints and maps
$I\to I'\to I$ preserving both endpoints and augmentations,
whose augmentation is not a quasi-isomorphism.
\end{proposition}

\begin{proof}
Put $I_1=ku$, $I_0=ke_0\oplus ke_1$, $du=e_1-e_0$, and
$I_n=0$ otherwise. Make $e_0$ the unit and set
\[
 e_1^2=e_1,\qquad e_1u=ue_1=0,\qquad u^2=0.
\]
These rules are associative and graded commutative. The only
nontrivial checks of the derivation identity reduce to
$(e_1-e_0)e_1=0$ and
$(e_1-e_0)u-u(e_1-e_0)=0$; the rules give both identities.
Define $p(e_0)=p(e_1)=1$ and $p(u)=0$. This is an algebra
augmentation, its endpoint inclusions are chain sections, and
the endpoint map is an isomorphism in degree zero.
The multiplication rule gives $e_1z=e_1p(z)$ in every degree.

As an augmented complex, $I$ splits as
$ke_0[0]\oplus D_1(k)$, with the disk generated by $u$ and
$e_1-e_0$. The kernel of $p\otimes1_X$ is therefore
$D_1(k)\otimes_kX$, with the contraction from
Section~\ref{sec-lin-chain-interval}. Thus the augmentation
remains a quasi-isomorphism after every tensor.
Now take $I'=I\oplus k[2]$, with its two endpoints in the first
summand and augmentation $p'=p\oplus0$. Inclusion and projection
give both required comparisons. Nevertheless $H_2(I')=k$ and
$H_2(k[0])=0$, so $p'$ is not a quasi-isomorphism.
\end{proof}

\begin{proposition}\label{prop-lin-normalization-necessary}
For every nonzero commutative ring $k$, there is a module category
with the scalar adjunctions, a pointwise symmetric monoidal product,
a full acyclic interval, and an exact integrator with exact right
adjoint, whose ordinary counit is not a quasi-isomorphism.
Thus the interval condition does not imply scalar normalization.
\end{proposition}

\begin{proof}
Take
\[
 \M=\Ch_{\ge0}(k)\times\Ch_{\ge0}(k),\qquad
 \kappa V=(V[0],V[0]),
\]
with componentwise chain tensor and unit $(k[0],k[0])$.
The scalar adjoints are
\[
 \varphi(C,D)=H_0C\oplus H_0D,\qquad
 \psi(C,D)=C_0\times D_0.
\]
The functor $\kappa$ is exact and strong monoidal. The product
category is a module category on the disjoint union of two copies
of the chain-degree projective generators from
Section~\ref{sec-lin-chain-interval}. It is complete and cocomplete
and has enough projectives.
The functor
\[
 \Lambda(C,D)=C\oplus D
\]
is exact, with exact right adjoint $G(E)=(E,E)$. On a projective
chain object it has no positive homology, so
Lemma~\ref{lem-lin-raw-realization} identifies it with
$F=\LL\varphi$. Put $J=(D_1(k),D_1(k))$ and use the inclusions
in degree zero for $\alpha:\one\to J$. In each component,
$D_1(k)\otimes C$ is the cone of $1_C$, with its monic inclusion
of $C$ and the contraction already given in
Section~\ref{sec-lin-chain-interval}. Hence the full acyclic
interval condition holds.

Nevertheless the counit at $E$ is the fold
$E\oplus E\to E$. At $k[0]$ its kernel contains
$\{(a,-a):a\in k\}\cong k$ in degree zero, so it is not a
quasi-isomorphism. The same fold is the canonical normalization
$F(\kappa k)\to k[0]$, which therefore fails as required.
The localization comparison is not full either: between the
objects $(k[0],0)$ and $(0,k[0])$ the localized Hom group is
zero, whereas their scalar images both equal $k[0]$.
Indeed $W$ consists exactly of pairs of quasi-isomorphisms,
so the source localization is the product of the two connective
derived categories. This follows directly by applying the two
componentwise localization functors and their universal properties.
\end{proof}

\begin{proposition}\label{prop-lin-interval-necessary}
In the scalar and interval setting, neither vanishing of only the
positive derived functors on interval objects nor acyclicity
without the monicity condition implies the localization conclusion,
even under scalar normalization. Moreover, requiring all small
inverse limits to be exact forces an abelian category to be zero.
\end{proposition}

\begin{proof}
Let $k\ne0$ and take $\M=\operatorname{Mod}(k)$ with the usual
tensor and identity scalar adjunctions. Then $F(X)=X[0]$ and
scalar normalization holds. Taking $J=k$ and $\alpha=1_k$
makes every interval map monic and makes $L_i\varphi(J\otimes X)=0$
for every $i>0$, but not for $i=0$ when $X\ne0$.
Taking instead $J=0$ makes every $F(J\otimes X)$ zero but
does not make the interval map monic. In either case $W$ is
the class of isomorphisms, and the image of the localization
contains only degree-zero complexes. It misses $k[1]$.

For the assertion about limits, fix an object $X$ of an abelian
category. Let the first parallel-pair diagram be $X\rightrightarrows X$
with arrows $1_X$ and $0$, and the second be $X\rightrightarrows0$
with both arrows zero. The maps $1_X$ and $X\to0$ define an
epimorphism from the first diagram to the second. Its map on equalizers
is $0\to X$. If limits preserved epimorphisms, this would be
epic, forcing $X=0$. Since $X$ was arbitrary, the category
would be zero. Thus exact products and exact arbitrary inverse
limits are distinct conditions here.
\end{proof}

\begin{lemma}\label{lem-lin-copowers-abfour}
Let $\A$ be an abelian category with products and coproducts.
If the functor $X\mapsto X^{(I)}$ preserves monomorphisms for
every set $I$, then all coproducts in $\A$ are exact.
\end{lemma}

\begin{proof}
For a family of monomorphisms $f_i:A_i\to B_i$, the map
$f=\prod_i f_i$ is monic, since products preserve kernels.
By hypothesis $f^{(I)}$ is monic. In the arrow category,
$\bigoplus_i f_i$ is a retract of $f^{(I)}$: in summand $i$
use the coordinate inclusion $A_i\to\prod_j A_j$ and its
coordinate projection, and use the corresponding maps for
$B_i$. The two composites on each original summand are its
identity, and the squares commute with the $f_i$. A retract
of a monomorphism is monic, so $\bigoplus_i f_i$ is monic.
Coproducts already preserve cokernels; they are therefore exact.
\end{proof}

\begin{remark}\label{rem-lin-exact-tensor-abfour}
In a cocontinuous monoidal abelian category with products, tensoring
with the copower $\one^{(I)}$ is naturally $X\mapsto X^{(I)}$.
If tensor is exact in that variable for every such copower, then
Lemma~\ref{lem-lin-copowers-abfour} gives exact coproducts.
This assertion concerns a specified cocontinuous tensor; bilinearity
alone does not identify it with scalar copowers.
\end{remark}

\section{What remains to be decided}

Under the normalization \eqref{eq-lin-scalar-normalization} the assertion
\eqref{eq-lin-question} is proved when countable coproducts in $\M$ are
exact, when $\alpha\otimes1_J$ splits, when $\M$ has enough injectives,
and more generally under condition (ii) of Theorem~\ref{thm-lin-positive};
when $J\otimes-$, or another cone functor with acyclic values, commutes
with colimits of chains of some limit length, in particular when the
tensor product is right exact and $Q\otimes-$ preserves countable
coproducts; and when $\M$ is locally presentable
(Corollary~\ref{cor-lin-chains}). It is also proved under the hypothesis of Theorem~\ref{thm-lin-chains}, and it is open otherwise. By Proposition~\ref{prop-lin-fullness-general} and
Proposition~\ref{prop-lin-fullness-faithfulness} what is open is fullness; by
Theorem~\ref{thm-lin-bounded-all-rings} and
Corollary~\ref{cor-lin-finite-projective-sources} it can only fail for a
target with unbounded scalar homology and a source without bounded projective representative. By
Propositions~\ref{prop-lin-intrinsic-coproducts} and
\ref{prop-lin-intrinsic-products} it is the question whether $\mathcal C$
has countable coproducts, or countable products. A counterexample needs
a category in which countable coproducts are not exact (so without enough
injectives), whose interval does not split off from its square, in which
some countable product of acyclic objects is not acyclic, and which is not locally
presentable. In it, for every limit ordinal $\lambda$, some chain of
length $\lambda$ has cones whose colimit is not acyclic, so that
$J\otimes-$ commutes with colimits of chains of no limit length. The
category of Theorem~\ref{thm-lin-main} has the first and the third of
these properties, but its tensor product commutes with all colimits, and
\eqref{eq-lin-question} holds for it.

For presheaves of $k$-modules on a small category $A$ with the
$k$-homology of a point, what is used is that every presheaf embeds, by
an additive functor, in a presheaf without homology. This fails for a
pseudo-test category for which the conclusion holds (Remark~\ref{rem-lin-pseudo}). We do not know
whether the conclusion holds for all of them, that is, for every $A$ such
that the functor $Y\mapsto A/Y$ makes the presheaves of sets on $A$ model
homotopy types, without a condition on the inverse equivalence.

\begin{question}[The ordinary counit in the general monoidal case]
\label{question-lin-general-ordinary-counit}
Let $R$ be a small $k$-linear category with projective scalar morphism
modules, and let
$\M=\operatorname{Fun}_k(R^{\mathrm{op}},\operatorname{Mod}k)$
satisfy the scalar and interval hypotheses, unit normalization,
and preservation of colimits by tensoring in either variable.
For every projective resolution $B_\bullet\to D$ of
$D(x)=\varphi R(-,x)$, is the ordinary counit
$\Lambda_B G_B C\to C$ a quasi-isomorphism for every connective
complex $C$?
\end{question}

The abstract localization equivalence already holds here, since
coproducts in the module category are exact. The remaining step is
precisely the vanishing in \eqref{eq-lin-raw-residual}, for the
specified right adjoint. The criteria in Section~\ref{sec-lin-raw-ranges}
settle broad classes but do not cover every such monoidal structure.
Proposition~\ref{prop-lin-pure-test-counterexample} shows that testing
an arbitrary exact coefficient functor on pure-injectives alone
cannot close this step. It does not construct an adjunction satisfying
the hypotheses of the question. Likewise,
Theorem~\ref{thm-lin-raw-no-flat-no-countable} rules out two automatic
reductions while satisfying the ordinary-counit conclusion itself.

\section*{Method and records}

\emph{Who found, proved and wrote what.} The mathematics and text are
AI-produced. GPT-6 Astra (OpenAI), ChatGPT Pro mode, developed the defect
constructions and comparison results on 18, 21 and 27 November 2026.
Claude Opus~5.5 (Anthropic), effort max, proved the product-class and
weak-test comparison results on 1 December 2026. GPT-6 Astra (OpenAI),
ChatGPT Pro mode, consolidated the article on 1 December 2026. Claude
Opus~5.5 (Anthropic), effort max, proved Theorem~\ref{thm-lin-chains} and
Corollary~\ref{cor-lin-chains} on 1 December 2026 in a separate note, and
wrote them into this article on 5 December 2026
(Section~\ref{sec-lin-chains} and the passages that refer to it). Claude
Fable~5.2 (Anthropic), effort max, rewrote the abstract, the opening and
the closing remarks on 5 December 2026, without change to any statement
or proof.

\emph{Who checked what.} Claude Opus~5.5 (Anthropic), effort max, checked
the earlier arguments on 1 December 2026, including separate proof
readings and finite algebraic controls, and GPT-6 Astra (OpenAI), ChatGPT
Pro mode, rechecked the consolidated article the same day. The note on
chains was refereed on 1 December 2026 by another instance of Claude
Opus~5.5 at effort max, which proved every step again. The records of the
writing run distinguish proof readings,
statement-only reproofs by separate workers of the same model,
computations, and a separate referee reading; they do not treat these
as formal verification or as checks by a different model family.
Before posting, Claude Opus~5.5 (Anthropic) at effort max compared this text with the earlier text of 1~December~2026 that it absorbs, whose proofs it had followed and whose finite parts it had checked with programs of its own, and found all twelve of that text's main statements here, three of them strengthened; it read Section~\ref{sec-lin-low-degree}, the proof of Theorem~\ref{thm-lin-coherent}, Section~\ref{sec-lin-chains}, and Lemma~\ref{lem-lin-raw-realization} to Theorem~\ref{thm-lin-raw-disk-bound} with their proofs, and read the remaining results of Sections~\ref{sec-lin-raw}, \ref{sec-lin-raw-ranges} and~\ref{sec-lin-raw-boundaries} for their statements, relying there on the writing run's statement-only reproofs and its referee.
No human has checked the mathematics or the text.

\emph{Records.} The mathematical records and reproducible calculations are
prepared for the \href{\workbenchurl}{homotopy-and-categories workbench};
the \href{\recordurl}{permanent record index} identifies the deposited
version when it is registered.
Our text is dedicated to the public domain under CC0~1.0.

\end{document}